\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm,top=22mm,bottom=22mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable,enumitem,graphicx,xcolor,hyperref,tikz}
\definecolor{ink}{RGB}{26,43,62}
\definecolor{accent}{RGB}{28,91,120}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={The Tetranacci Rauzy Tile Is a Closed Three-Ball},
  pdfauthor={Chunqing Liu and Chuyu Liu}}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=1.8em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathcal F}
\newcommand{\Astar}{\mathcal A_*}
\newcommand{\Bstar}{\mathcal B_*}
\newcommand{\Int}{\operatorname{Int}}

\newcommand{\diam}{\operatorname{diam}}

\pdftrailerid{}
\begin{document}
\title{The Tetranacci Rauzy Tile Is a Closed Three-Ball}
\author{Chunqing Liu \and Chuyu Liu}
\date{}
\maketitle

\begin{abstract}
We prove that the original central Rauzy tile of the substitution
$1\mapsto12$, $2\mapsto13$, $3\mapsto14$, $4\mapsto1$ is homeomorphic
to the standard closed three-ball. The central geometric observation is
a two-face principle. Contraction and reflection of actual target
contacts prevent a sufficiently fine whole cell from meeting two
disjoint old whole faces. After a compatible drawing makes the old
faces small, any two points of the entire fine boundary trace can be
compared through a point of intersection of their two old faces. This
comparison point may lie outside the fine cell, and its trace need not
be connected. One relative compression then makes the complete boundary
contacts small while placing a prescribed interior compact set in whole
cells disjoint from the root boundary. The adaptive stage maps converge
uniformly to a map with exact whole-cell target images. A separate
interior localization, with permanent agreement on compact interior sets,
produces a limit whose restriction to the closed source ball is a
homeomorphism onto the auxiliary coloured tile. An explicit affine inverse
returns from that
tile to the original central tile. The finite label calculations, local
PL attachments, and compatible subdivisions are proved in the appendices.
We also identify the normalization of Durand and Messaoudi and deduce
that the boundary in their coordinates is a two-sphere.
\end{abstract}



\section{Introduction}\label{sec:opening}

Consider the substitution
\[
  1\mapsto12,\qquad 2\mapsto13,\qquad
  3\mapsto14,\qquad 4\mapsto1.
\]
Let $K$ be its original central Rauzy tile: the closure of the projected
letter-count vectors of prefixes of its fixed word, with the projection
specified in Section~\ref{sec:original}. Our main result is the following.

\medskip
\noindent\textbf{Main theorem.}
\emph{The original central tile $K$ is homeomorphic to the standard
closed Euclidean three-ball.}
\medskip

The theorem concerns the entire original tile. The finite macro bodies
and the coloured tiles used below are intermediate objects; the final
map onto $K$ and its inverse are given in
\eqref{finish:final-map}--\eqref{finish:final-inverse}. No extension of
that homeomorphism to the surrounding three-space is asserted.

\subsection{The two-face principle}

The main geometric step controls an \emph{entire} boundary trace.
Let $S$ be a finite union of inherited walls and cover it by the whole
closed faces at one old age. Exact target images and reflection of
actual contacts imply that a sufficiently fine whole cell $W$ cannot
meet two disjoint faces in this cover. The threshold is uniform in the
fine name and holds at every later age.

Suppose a single compatible wall drawing $E$ makes each old whole
face have image diameter less than $\gamma$. Given
$x,y\in E(W\cap S)$, choose old faces $F,G$ through their respective
preimages. Since $W$ meets both, $F\cap G\ne\varnothing$. Choose
$z\in F\cap G$. The entire argument is the estimate
\begin{equation}\label{intro:two-face}
 \boxed{\quad
 \|x-y\|\le\|x-E(z)\|+\|E(z)-y\|
 \le\diam E(F)+\diam E(G)<2\gamma.
 \quad}
\end{equation}
The point $z$ may lie outside $W$. Neither a path in $W\cap S$ nor
connectedness of that trace is used. The estimate controls every pair
of points of the whole trace, including points in different components.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.05cm,y=1.05cm,line cap=round,line join=round]
  \fill[black!3] (-3,-1.15) rectangle (0,1.1);
  \fill[black!7] (0,-1.15) rectangle (3,1.1);
  \draw[black!65] (-3,-1.15) rectangle (3,1.1);
  \draw[black!65] (0,-1.15)--(0,1.1);
  \fill[blue!12] (-2.55,-.75) .. controls (-2.65,-.25) and (-1.5,-.1) ..
    (-1.25,-.45) .. controls (-1.0,-.85) and (-2.05,-1.03) .. cycle;
  \fill[blue!12] (1.15,-.75) .. controls (.85,-.3) and (1.95,-.1) ..
    (2.4,-.45) .. controls (2.75,-.9) and (1.45,-1.02) .. cycle;
  \draw[dashed,black!65] (-1.9,-.55)--(0,.55)--(1.75,-.55);
  \fill (-1.9,-.55) circle (1.5pt);
  \fill (1.75,-.55) circle (1.5pt);
  \fill (0,.55) circle (1.5pt);
  \node[above] at (-1.9,-.55) {$x$};
  \node[above] at (1.75,-.55) {$y$};
  \node[above left] at (0,.55) {$E(z)$};
  \node at (-1.65,.7) {$E(F)$};
  \node at (1.65,.7) {$E(G)$};
  \node[below,align=center,font=\small] at (0,-1.3)
    {Shaded parts belong to $E(W\cap S)$;\quad $z\in F\cap G$ may lie outside $W$.};
\end{tikzpicture}
\caption{The two-face comparison, drawn schematically on the old wall.
The two shaded pieces may be different components of the fine trace.
The dashed segments represent distance comparisons; they need not be
paths in the wall.}
\label{fig:two-face}
\end{figure}

Theorem~\ref{tf:two-face} proves this principle in the actual
Tetranacci hierarchy. Its input is more than an abstract incidence
diagram: every old face is the \emph{entire intersection} of its actual
two names. This is what allows a forbidden source contact to be
reflected to a forbidden target contact. The finite-cover separation
lemma in Section~\ref{depth:section} isolates the common compactness
argument used here and in the compatible wall drawing.

\subsection{From small traces to a ball homeomorphism}

The proof has four steps.
\begin{enumerate}
\item \emph{Small entire traces.} A compatible drawing first makes
the old faces small. The two-face principle then makes the whole trace
of every sufficiently fine cell small on the inherited walls.
\item \emph{One relative compression.} A bounded waiting argument
gives a finite stopping family with connected, nonseparating first
traces. Disk windows on these spheres are chosen before the later fine
cells. Their entire frames then fit in those windows, so a compression
fixing each stopped sphere moves the whole boundary-touching cells off
the prescribed interior compact set. This same operation preserves the
small complete boundary contacts.
\item \emph{Permanent interior agreement.} Adaptive ambient
homeomorphisms converge to a map $F$ with exact whole-cell images.
The small contacts prove boundary injectivity, and the protected whole
cells separate interior and boundary images. A second, localized
sequence becomes permanently equal to a single stage on every compact
interior set. Its limit is injective on the interior as well.
\item \emph{The original target.} The exact whole-cell image identities
give $F(B)=K_3=v+Hv+H^2v+H^4K$. The localized limit has the same
closed-ball image. Applying $z\mapsto H^{-4}(z-v-Hv-H^2v)$ gives
the claimed homeomorphism onto $K$.
\end{enumerate}

These maps have different roles. The advancing map $g$ realizes
compatible finite refinements. The adaptive maps $f_n$ are ambient
homeomorphisms. We do not assume that their uniform limit $F$ is
injective in the interior. In cube coordinates the localized stages
$k_n$ agree on the source sphere with the corresponding terms of a
selected subsequence. Their limit $h$ is a homeomorphism on the source
closed ball because of permanent interior agreement. Uniform convergence
alone is never used to infer injectivity. Appendix~\ref{app:collapse}
exhibits an admissible advance whose canonical limit $F_g$ collapses
an open set, explaining why a separate localization argument is needed.

\subsection{Finite geometry and the organization of the proof}

Section~\ref{sec:original} identifies the original prefix-closure tile
with all admissible infinite binary addresses. Section~\ref{pub:geometry}
states the geometric conclusions needed by the main argument and
explains how the finite calculations cover every case. The subsequent
sections prove the whole-trace estimate, relative compression, exact
adaptive limits, and the final homeomorphism in that dependency order.

Appendix~\ref{app:reflection} derives real-contact reflection from the
seven substitution edges, one scalar-series estimate, a common-corner
formula, and two obstruction triples. Appendix~\ref{app:labels} proves
the full label calculation and the compatible PL advance, including
the endpoints and common lower-dimensional skeleton.
Appendix~\ref{app:walls} identifies the whole disk faces, whole triple
arcs, and vertices and proves compatible refinement at every age.
Appendix~\ref{app:waiting} supplies the nonseparation and bounded
waiting arguments. All finite case divisions and their exhaustion arguments
are included. Integer-corner incidence is used only after an explicit
bridge to the relevant continuous macro body or contact.

\subsection{Relation to earlier work and formal verification}

Rauzy~\cite{Rauzy} introduced the geometric construction in the
Tribonacci setting. Durand and Messaoudi ask whether the boundary of
the four-letter tile in $\mathbb R\times\mathbb C$ is homeomorphic to a
sphere: this is question~(2) in their ``Remarks and comments'', on
p.~16 of the 2008 preprint and p.~490 of the 2011 journal
version~\cite{DM}. Corollary~\ref{finish:dm-boundary} gives the explicit
normalization and identifies the ambient boundary. Siegel and
Thuswaldner~\cite[\S7.3, p.~111]{ST} discuss the broader problem of
recognizing spherical boundaries of three-dimensional Rauzy fractals.

The distinction between the boundary and the solid tile matters.
Conner and Thuswaldner~\cite[\S8.2]{CT} construct a self-affine
three-dimensional tile whose boundary is a topological two-sphere
although the tile itself is not a three-ball. The theorem here proves
the closed-ball conclusion by constructing a homeomorphism of the
entire solid tile. The planar PL Schoenflies input is used in the
polygonal form proved by Cairns~\cite[\S2, Theorem~2.1 and its proof]{Cairns}.

A separate fixed Lean~4.33.1 development formalizes the same main
closed-ball theorem by a different proof route~\cite{LLLean}.
The fixed source and theorem declaration are linked in the bibliography.
That development is not a section-by-section formalization of this
paper, and it supplies no premise of the written proof.

\begingroup\small\setlength{\parskip}{0pt}\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*\l@section[2]{\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents\endgroup
\newpage

\section{The original tile and the seven edges}\label{sec:original}

Write $u=\lim_n\sigma^n(1)$, let $\ell$ be the letter-count column, and put
\[
M=\begin{pmatrix}1&1&1&1\\1&0&0&0\\0&1&0&0\\0&0&1&0\end{pmatrix},
\qquad p(X)=X^4-X^3-X^2-X-1.
\]
Let $\beta>1$ be the positive root, $b=\beta^{-1}$, and
\[
v_+=(b,b^2,b^3,b^4)^T,\quad P=I-v_+\mathbf1^T,\quad
E=\ker\mathbf1^T,\quad H=PM|_E,\quad v=Pe_0.
\]
The original central tile is exactly
\begin{equation}\label{eq:original}
K=\overline{\{P\ell(u_0\cdots u_{m-1}):m\ge0\}}\subset E.
\end{equation}
Hereafter the four colours are numbered $0,1,2,3$.

The identities $\mathbf1^Tv_+=1$ and $Mv_+=\beta v_+$ imply
$P^2=P$ and $PM=PMP$. The remaining eigenvalues of $M$ have modulus less than
one. For completeness, $p(X)/X^4=1-\sum_{j=1}^4X^{-j}$ is strictly increasing
for $X>0$, so its positive zero is simple. If $Q(t)=p(-t)$, then
\[
Q'(t)=4t^3+3(t-1/3)^2+2/3>0\quad(t>0).
\]
The unique negative zero is $-s$ with $0<s<1$; since $Q(b)=-2b^2<0$, we have
$\beta s>1$. The other two zeros are a nonreal conjugate pair $z,\bar z$ with
$|z|^2=(\beta s)^{-1}<1$. Hence $H$ is invertible and exponentially contracting.

With this colour numbering,
$\sigma(i)=0(i+1)$ for $i<3$ and $\sigma(3)=0$.
For $m\ge0$ put
\[
 a(m)=\ell(u_0\cdots u_{m-1}),\qquad c(m)=u_m,\qquad
 L(m)=|\sigma(u_0\cdots u_{m-1})|.
\]
Thus $a(0)=0$ and $c(0)=0$. In the decomposition $u=\sigma(u)$
there is a unique $k$ with $L(k)\le m<L(k+1)$. Put $d=m-L(k)$.
The block $\sigma(c(k))$ has length one or two, so $d\in\{0,1\}$,
and the cut $d=1$ is available exactly when $c(k)<3$. Reading the
cut in this block gives
\[
 a(m)=Ma(k)+d e_0,\qquad
 c(m)=\begin{cases}0&d=0,\\c(k)+1&d=1.\end{cases}
\]
For $m>0$ we have $k<m$, since $L(k)\ge k+1$ for $k\ge1$
by the initial letter of $u$. Iterating down to the empty prefix
therefore produces a finite list of digits $d_0,\ldots,d_{r-1}$
in order of extraction. Four consecutive ones would increase the
next-letter state four times when the cuts are read in reverse, which
is impossible. Since $PM=HP$, we obtain
\[
 Pa(m)=\sum_{j=0}^{r-1}d_j H^jv.
\]
Conversely, start with $k=0$ and read any such finite word from
$d_{r-1}$ down to $d_0$, replacing $k$ by $L(k)+d_j$ at each step.
The state is the length of the current run of ones, so avoidance of
$1111$ makes every cut legal. The same recurrence gives the displayed
projected sum for the resulting prefix.

Let $\Omega\subset\{0,1\}^{\mathbb N_0}$ consist of the infinite
words avoiding $1111$. It is closed in the compact product, and the
words obtained by appending zeros to finite admissible words are dense
in $\Omega$, by truncation. Exponential contraction gives the uniform
tail bound $\sum_{j\ge r}\|H^jv\|\to0$. Hence the series defines a
continuous map on $\Omega$ with compact image. The preceding two
directions identify its values on the dense subset exactly with the
projected prefixes. Taking the closure in \eqref{eq:original} gives
\begin{equation}\label{eq:coding}
K=\left\{\sum_{n\ge0}d_nH^nv:
d_n\in\{0,1\},\ d\text{ contains no }1111\right\}.
\end{equation}
Set
\[
K_i=\sum_{k=0}^{i-1}H^kv+H^{i+1}K\quad(0\le i\le3),
\]
where the empty sum is zero. Splitting an address at its first zero gives
\begin{equation}\label{eq:seven}
K=\bigcup_{i=0}^3K_i,\qquad
K_0=\bigcup_{j=0}^3HK_j,\qquad K_i=v+HK_{i-1}\ (i>0).
\end{equation}
In particular $K_3=v+Hv+H^2v+H^4K$; since $H$ is invertible, a closed-ball
theorem for this precise coloured tile would return to \eqref{eq:original}.

The integral inverse of $M$ is
\[
Nq=(q_1,q_2,q_3,q_0-q_1-q_2-q_3),
\quad
N^3q=(q_3,q_0-q_1-q_2-q_3,2q_1-q_0,2q_2-q_1).
\]
For a placed colour $(i,q)$ the corresponding seven edges are
\begin{equation}\label{eq:edges}
(0,q)\longmapsto(j,Nq)\quad(0\le j\le3),\qquad
(i,q)\longmapsto(i-1,Nq+e_3)\quad(i>0).
\end{equation}
A lower unit facet $[a,j]$ consists of the points $a+x$, where
$x\in[0,1]^4$ and $x_j=0$. Let $C_n(i,q)$ be the union of all facets obtained
after $n$ iterations of \eqref{eq:edges}. Its third-macro integer corners are
$N^3q+V_i$, where $V_i$ denotes the corners of $C_3(i,0)$.

Put
\[
\omega=(1,b+b^2+b^3,b+b^2,b),\qquad
\eta(x)=\omega\cdot x,\qquad W=\sum_{k=0}^3\omega_k.
\]
We repeatedly use
\begin{gather}\label{eq:b-identities}
b+b^2+b^3+b^4=1,\qquad
1>\omega_1>\omega_2>b>0,\\
2b-1=b^5,\qquad b-b^2-b^3=b^4+b^5,\qquad
\eta(Nx)=b\eta(x).\nonumber
\end{gather}
The weight differences are $b^4,b^3,b^2$.

\begin{definition}[Common height and candidate adjacency]\label{def:height}
A finite family of roots $(i,q)$ has a common height if some $t$ satisfies
$0\le t+\eta(q)<\omega_i$ for every member. A pair is a candidate pair if it
has a common height and its third-macro corner sets intersect.
\end{definition}

For a finite family the lower inequalities may all be made strict: increase a
given $t$ by a sufficiently small positive amount. The common-height condition
is therefore equivalent to the nonempty intersection of the open intervals
$(-\eta(q),\omega_i-\eta(q))$. Pairwise compatibility of these intervals
implies compatibility of the whole finite family, since the greatest lower
endpoint is less than the least upper endpoint. For $(i,0),(j,q)$ it is
equivalent to $-\omega_i<\eta(q)<\omega_j$.

\section{The finite geometry used by the proof}\label{pub:geometry}

This section records exactly what is needed from the finite geometry.
Its proofs are developed in Appendices~\ref{app:reflection}--\ref{app:walls}.
For a legal root $s=(i,q)$, meaning $0\le\eta(q)<\omega_i$, write
$D_n(s)=PC_n(s)$ for its whole projected macro body. A complete label
at a point is the set of \emph{all} legal roots whose macro contains
that point. Thus an equality of complete labels includes the exclusion
of every additional legal root.
Families of roots in statements about common intersections are understood
to be nonempty. The diameter of an empty trace is zero.

\begin{proposition}[Geometric inputs with their actual names]
\label{pub:geometric-inputs}
The seven substitution edges have the following consequences.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The fourth-macro bodies $D_4(s)$ form a locally finite cover of
the contracting three-space by regular closed PL three-balls with
disjoint interiors. There is a PL ambient homeomorphism $g$ satisfying
$g(D_4(s))=D_5(s)$ for every legal root with its fixed integer name.
\item Each nonempty complete-label locus in this partition is an
open cell. Its closure is the entire intersection of its names:
one name gives a whole three-ball, two names a whole closed disk,
three names a whole closed arc, and at least four names a single point.
The boundaries and intersections of these cells are unions of the
same lower-dimensional cells with their actual inclusions.
\item Under the refinements obtained from this same $g$ and a common
ambient change of coordinates preserving every old whole cell, the
complete old label is precisely the set of parents of the complete
new label. Each inherited face, edge, and vertex therefore has one
common subdivision from all incident sides. Every new two-face is
the entire intersection of its two names at its own age. A new two-face
on an inherited wall is also contained in one old two-face of that wall.
\item For every nonempty finite family of roots at a common legal
height, a common point of their placed original targets $Pq+K_i$
implies a common integer corner of their third macros. The same
implication holds at every later macro depth.
\end{enumerate}
\end{proposition}

\begin{proof}
The stepped-surface projection and unique-parent facet partition are
proved in Section~\ref{sec:continuous}. The product descriptions of
the third macros and the three explicit disk attachments for the
fourth macros prove the individual ball assertions. These arguments
identify continuous bodies, not just their integer corners.

To obtain the advance in (i), Section~\ref{sec:elp} first computes
every complete label. The entire unit-facet star in
Lemma~\ref{elp:lem:star} lists all incident facets; the exact half-open
windows in Proposition~\ref{elp:prop:windows} test all legal parents.
The uniform rank comparison proves that the same full labels occur at
stages three and four, with no additional names at each witness.
Occurrence alone does not prescribe how the loci attach.
Section~\ref{pl:sec:opening} constructs the advance from stage four
to stage five: the eight Boolean cuts give explicit regions, whole pair
contacts, triple arcs, and endpoints. For cuts one through seven, the
shared lower-dimensional skeleton is prescribed once and the relative
local extension fixes it. Cut eight uses its affine map directly.
The resulting fixed-root map is
Theorem~\ref{pl:thm:advance}.

For (ii), the exact product envelopes in
Proposition~\ref{env:identity} and the vertex-induced intersection
lemma~\ref{env:induced} supply the bridge from integer data to whole
continuous contacts. The planar reduction, separation by additional
legal roots, and interval-fibre comparison prove connectedness for
occurring complete labels. The component and Euler arguments of
Section~\ref{et:section}, together with the local pair germs in
Section~\ref{germ:section}, identify the whole pair disks.
Lemma~\ref{wall:pair-boundary} excludes extra names from their relative
interiors and detects them on their boundaries. The local incidence
lemma~\ref{wall:local-incidence} then identifies triple-arc interiors
and endpoint labels. Theorem~\ref{wall:regular} proves the regular
cell decomposition with the actual boundary inclusions.

For (iii), the exact substitution union and the common advancing map
give both directions of the parent-label identity
\eqref{wall:parent-labels}. Corollary~\ref{wall:refinement} also proves
the identity for the intrinsic boundary of each closed cell; containment
in an old closure alone would not suffice. The whole-intersection
identity at each new age is obtained from (ii) at that age.

Finally, Appendix~\ref{app:reflection} proves (iv) without a topology
assumption. The scalar bounds give the five support inequalities for
each real pair. Integer rounding then gives a candidate corner contact.
The common-corner formula and the extremal-coordinate classification
leave only two possible obstruction triples. One substitution excludes
both by the six displayed interval comparisons. This is
Theorem~\ref{thm:reflection}; Lemma~\ref{depth:reflection} propagates
it using the seven edges.
\end{proof}

\subsection{Why the finite calculations are exhaustive}

The finite calculations have different purposes. Their coverage is
specified at the point where each is used and can be tracked as follows.
\begin{center}\small
\begin{tabular}{>{\raggedright\arraybackslash}p{.19\textwidth}
                >{\raggedright\arraybackslash}p{.49\textwidth}
                >{\raggedright\arraybackslash}p{.20\textwidth}}
\toprule
Calculation & Exhaustion argument & Consequence\\
\midrule
Corner obstructions & Every failed extremal inequality is witnessed
by at most three roots. Every failure is a lower-strip
failure or its explicit central dual. & All finite real contacts
reflect to macros.\\[3pt]
Exact labels & The Boolean facet star contains every incident unit
facet. The parent recurrence and half-open height windows test every
candidate name, including equality endpoints. & Presence and absence
of labels at both stages.\\[3pt]
Local PL opening & Ordered Boolean heights give the eight possible
cuts. Every lower-dimensional face uses the same restricted roof;
the exceptional plateau mergers are treated with their endpoints. &
A compatible map of the actual loci, not just their label sets.\\[3pt]
Whole contacts & Product envelopes and planar column reductions
classify the only disconnected alternative; additional legal roots
separate its two points. Local pair germs and Euler characteristic
then determine the cells. & Whole disks, arcs, vertices, and all
boundary attachments.\\[3pt]
Trace waiting & Coordinate bounds leave one possible last integer
coordinate for each of the printed offset tests. The actual parent
marks and seven-edge recurrence give the subsequent transition rows. &
A good descendant on every branch in a bounded depth window.\\
\bottomrule
\end{tabular}
\end{center}

In particular, an arbitrary contact subfamily need not be a cell.
The explicit pair in \eqref{eq:two-points} has two isolated points;
additional roots occur there, so the pair is never the complete label.
Only the whole contacts attached to \emph{occurring complete labels}
are used as faces in the main construction. Nor is the continuous
relaxation of the corner model a formula for a macro body: the
fractional-coordinate example in Section~\ref{sec:continuous} shows
this directly. Both distinctions are retained in the finite proofs.

\section{Exact stages, source states, and whole-contact separation}
\label{depth:section}

Proposition~\ref{pub:geometric-inputs}(i)--(ii) supplies the projected
fixed-root advancing map $g$ and the whole-contact cellulation
at base four. We next prove the exact stage identities and the separation
property used to draw fine cuts on its source walls. No inverse-mesh
decay is assumed.

Write $D_r(s)=P C_r(s)$ for the entire projected $r$-macro of a root
$s=(i,q)$, and suppress the fixed linear coordinate isomorphism from the
stable space to $\mathbb R^3$.  Thus $H$ acts on that stable space and
\[
 A_{r,a}(s)=H^{a+r}D_r(s),\qquad
 T_a(i,q)=H^a(Pq+K_i).
\]
Here is the normalized macro estimate, with its proof included so that
the stage-image argument has no unstated approximation premise.
Choose $0<\theta<1$ and $C_0\ge1$ such that
$\|H^j\|\le C_0\theta^j$ for all $j\ge0$; the strict contracting
spectrum proved in Section~\ref{sec:original} gives such constants.
Put $\theta_a=\theta^a$.

\begin{lemma}[Whole-macro approximation]\label{depth:normal-lemma}
There are constants $L,C>0$ such that, uniformly in every integer root,
colour, and $r,a\ge0$,
\begin{equation}
 \begin{split}
 d_H(A_{r,a}(s),T_a(s))&\le C\theta_a\theta_r,\\
 A_{r,a}(i,q)\cup T_a(i,q)&\subset
        \overline B(H^aPq,L\theta_a).
 \end{split}
 \label{depth:normal-estimate}
\end{equation}
\end{lemma}
\begin{proof}
Let $Q_{r,i}=H^rPC_r(i,0)$, with seed
$Q_{0,i}=P[0,i]$. Translating a root by $q$ translates its $r$-macro
by $N^rq$; hence $H^rPC_r(i,q)=Pq+Q_{r,i}$.
The seven edges give exactly
\[
 Q_{r+1,0}=\bigcup_{j=0}^3H Q_{r,j},\qquad
 Q_{r+1,i}=v+H Q_{r,i-1}\quad(i>0).
\]
These are the same equations as for $K_i$. A legal length-$r$ path
has the same translation on both sides and linear part $H^r$.
Matching the two terminal compact sets along each such path gives
\[
 d_H(Q_{r,i},K_i)\le \|H^r\|E_0,
 \qquad E_0=\max_j d_H(Q_{0,j},K_j)<\infty.
\]
The inequality for finite unions follows by choosing the corresponding
path for each point in either union. All terminal sets are nonempty.
Since the four $K_i$ are bounded and
$\|H^r\|\le C_0$, the sets $Q_{r,i}\cup K_i$ lie in one fixed ball
$\overline B(0,L_0)$. Applying $H^a$ and translating by $H^aPq$
proves \eqref{depth:normal-estimate} with
$C=C_0^2E_0$ and $L=C_0L_0$.
These are estimates for the entire closed sets; no contact or
cell-recognition premise enters the proof.
\end{proof}

\subsection{The exact state and the simultaneous finite operation}

Fix a macro base $m\ge3$.  A state consists of a nonnegative depth $d$ and
an ambient homeomorphism $\rho$, with complete cells
\[
       C_\rho(s)=\rho^{-1}D_m(s).
\]
Its distinguished source ball $B$ satisfies
\begin{equation}
       \rho(B)=D_{d+m}(s_*).
       \label{depth:root-state}
\end{equation}
We will use $m=4$. The following explicit chart constructs the source
ball required for that choice. The state, root names, and closed cells
in the operation are exactly those displayed here.

\begin{lemma}[An explicit ambient source chart at base four]
\label{depth:base-four-chart}
The normalized colour-three fourth macro is a three-dimensional convex
zonotope.  It has an explicit global bi-Lipschitz ambient chart from the
standard closed cube, so a base-four advancing construction needs no
additional ambient-ball recognition theorem.
\end{lemma}

\begin{proof}
The first three edges from $(3,0)$ have roots
$(2,e_3)$, $(1,e_2)$, and $(0,e_1)$; the fourth edge gives all four
facets with common base $a=e_0-e_3$.  Thus
\[
 C_4(3,0)=\bigcup_{j=0}^3[a,j],
\]
the complete lower boundary of the four-cube $a+[0,1]^4$.
Let $v_+$ be the strictly positive kernel direction of $P$.  Every line
parallel to $v_+$ meeting that four-cube has a unique first point in the
cube, which belongs to its lower boundary.  Therefore
\[
 D_4(3,0)=P\bigl(a+[0,1]^4\bigr).
\]
This is a convex three-dimensional zonotope.  The inverse of the
lower-boundary projection is explicit: on the fibre $z+\mathbb R v_+$,
the entry parameter is
\[
       \max_{0\le j\le3}\frac{a_j-z_j}{(v_+)_j},
\]
which is piecewise affine.  Applying the invertible linear map $H^4$
preserves convexity and dimension.

Let $Z=H^4D_4(3,0)$, let $c$ be its centre, and let $\gamma$ be the
Minkowski norm with unit ball $Z-c$.  In fixed coordinates on the stable
space the formula
\[
 p(0)=c,\qquad
 p(x)=c+\frac{\|x\|_\infty}{\gamma(x)}x\quad(x\ne0)
\]
defines a global homeomorphism taking the standard closed cube onto $Z$.
Its inverse is
$p^{-1}(c+y)=\gamma(y)y/\|y\|_\infty$ for $y\ne0$.
Both maps are Lipschitz: their restrictions to the unit sphere are
Lipschitz, since the denominator is a norm bounded away from zero there,
and positive homogeneity extends that bound globally.  This also
preserves the uniform-convergence estimates when the final construction
is conjugated into standard cube coordinates.
\end{proof}

Suppose an exact advancing map $g$ is available as in
Lemma~\ref{depth:advance}.  A step consists of an integer $\ell>0$ and an
ambient homeomorphism $e$ with
\begin{equation}
       e(C_\rho(s))=C_\rho(s)
       \qquad\text{for every legal root }s.
       \label{depth:old-holds}
\end{equation}
Its new cells and coordinates are
\begin{equation}\label{depth:step}
 C'(s)=e\rho^{-1}g^{-\ell}D_m(s),\qquad
 \rho'=g^\ell\rho e^{-1}.
\end{equation}
The root is a finite union of old complete cells, so
\eqref{depth:old-holds} implies $e(B)=B$; consequently
$\rho'(B)=D_{d+\ell+m}(s_*)$.

The required operation has the following quantifiers: for every admissible
state $(d,\rho)$ satisfying \eqref{depth:root-state}, every compact
$K\subset\operatorname{Int}B$, and every $\varepsilon>0$, there exist
$\ell>0$ and $e$ satisfying \eqref{depth:old-holds} such that
\begin{equation}
\begin{split}
 &\quad \forall x\in\partial B\ \exists s,t:
        x\in C'(s)\cap C'(t),\\
 &\qquad C'(s)\subset B,\quad C'(t)\subset E\setminus\operatorname{Int}B,
 \quad \operatorname{diam}(C'(s)\cap C'(t))\le\varepsilon;\\
 &\quad \forall x\in K\ \exists s:
        x\in C'(s)\subset\operatorname{Int}B.
\end{split}
\label{depth:finite-operation}
\end{equation}
The two containment conditions are the actual inside and outside marks
in the boundary clause. Call the two concluding clauses \emph{Faces}
and \emph{Safe}.
Safe protects an entire closed cell containing each point, not merely the
point itself.  A theorem about finitely many representatives, or about one
fixed canonical state, does not establish \eqref{depth:finite-operation}.

\subsection{Reflection at every later macro base}

\begin{lemma}[Propagation of real-contact reflection]
\label{depth:reflection}
Let $\mathcal F$ be a nonempty finite family of roots $(i,q)$ at a common
height: some $t\in\mathbb R$ satisfies
$0\le t+\eta(q)<\omega_i$ for every member.  If their original targets
$Pq+K_i$ have a common point, then, for every $m\ge3$, their entire integer
$m$-macros have a common integer corner.
\end{lemma}

\begin{proof}
At $m=3$ this is Theorem~\ref{thm:reflection} of
Appendix~\ref{app:reflection}.
Assume the assertion at $m$ and choose a common target point $z$.  In every
colour-zero target select one branch containing $z$; its child is
$(j,Nq)$.  A positive-colour root has the unique child
$(i-1,Nq+e_3)$.  The point $H^{-1}z$ belongs to all these child targets,
using $HP e_3=Pe_0$.  Their common height parameter is $bt$: a colour-zero
child has height
\[
       b(t+\eta(q))\in[0,b)\subset[0,\omega_j),
\]
and a positive-colour child has height
\[
       b(t+\eta(q))+b\in[b,b+b\omega_i)=[b,\omega_{i-1}).
\]
Apply the induction hypothesis to the child family.  Each selected child's
$m$-macro is contained in its parent's $(m+1)$-macro by the seven-edge union
identity, so its common corner is a common corner of all the parent macros.
\end{proof}

A later macro base therefore requires no new contact catalogue.  It still
requires its own exact advancing realization and geometric refinement.

\subsection{One advancing map gives every exact stage identity}

\begin{lemma}[Exact iteration and original target images]
\label{depth:advance}
Suppose an ambient homeomorphism $g$ satisfies, with fixed integer root names,
\begin{equation}
       g(D_m(s))=D_{m+1}(s)
       \qquad\text{for every legal }s.
       \label{depth:advance-input}
\end{equation}
Then for all $r,k\ge0$,
\begin{equation}
       g^k(D_{m+r}(s))=D_{m+r+k}(s).
       \label{depth:iterate}
\end{equation}
Define
\begin{equation}
 C_a(s)=H^m g^{-a}D_m(s),\qquad
 f_n=H^{n+m}\circ g^n\circ H^{-m}.
 \label{depth:canonical-stages}
\end{equation}
Every parent source cell is exactly the union of its substitution
descendants, and for $n\ge a$,
\begin{equation}
       f_n(C_a(s))=A_{m+n-a,a}(s).
       \label{depth:coherence}
\end{equation}
The maps $f_n$ converge uniformly on the whole stable space to a continuous
map $F$, have a common global displacement bound, and satisfy
\begin{equation}
       F(C_a(s))=T_a(s).
       \label{depth:whole-image}
\end{equation}
\end{lemma}

\begin{proof}
The body $D_{m+r}(s)$ is the finite union of the $m$-macros rooted at the
depth-$r$ descendants of $s$.  Apply \eqref{depth:advance-input} to this
entire union.  Its image is exactly $D_{m+r+1}(s)$, proving
\eqref{depth:iterate} by induction.  Cancelling $g^{-a}$ against $g^n$
gives \eqref{depth:coherence}.  Applying the same union identity backwards
proves the exact source-cell descendant identity.

The cells at each level cover the whole space.  Given $x$ and $n,n'\ge a$,
choose any complete cell $C_a(i,q)$ containing $x$.  Equations
\eqref{depth:coherence} and \eqref{depth:normal-estimate} put both stage
images within $L\theta_a$ of the same anchor $H^aPq$.  Hence
\[
        \sup_x\|f_n(x)-f_{n'}(x)\|\le2L\theta_a\longrightarrow0.
\]
Completeness gives a global uniform limit $F$, and uniform convergence
preserves continuity.  Taking $a=0$, with $f_0=\mathrm{id}$, also gives
$\sup_x\|f_n(x)-x\|\le2L\theta_0$ for all $n$.

For a fixed compact cell, \eqref{depth:coherence} and the first estimate in
\eqref{depth:normal-estimate} make its stage images converge in Hausdorff
distance to $T_a(s)$.  Uniform convergence on that compact cell makes the
same images converge to $F(C_a(s))$.  Compact Hausdorff limits are unique,
which proves \eqref{depth:whole-image}.
\end{proof}

The same proof applies to an adaptive sequence with depths $d_a\to\infty$
and exact identities
$f_n(C_a(s))=A_{m+d_n-d_a,d_a}(s)$: replace each anchor index $a$ by $d_a$.
Thus whole-cell coherence, rather than a new finite check at every level,
is the essential inductive invariant.

\begin{corollary}[Exact equivalence of finite contact nonemptiness]
\label{depth:contact-equivalence}
For every nonempty finite family of legal roots $s_1,\ldots,s_k$, with
their original fixed integer placements, and every $n\ge4$,
\[
       \bigcap_{j=1}^k D_n(s_j)\ne\varnothing
       \quad\Longleftrightarrow\quad
       \bigcap_{j=1}^k T_0(s_j)\ne\varnothing.
\]
\end{corollary}

\begin{proof}
First take $n=4$.  A common point $x$ of the fourth macros gives the
common source point $H^4x\in\bigcap_j C_0(s_j)$ in the base-four
construction of Lemma~\ref{depth:advance}.  Its single image under $F$
belongs to every $T_0(s_j)$ by \eqref{depth:whole-image}.  Conversely,
a common original target point reflects to a common fourth-macro corner
by Lemma~\ref{depth:reflection}, since all the roots are legal at common
height zero.  For $n>4$, the exact advancing homeomorphism takes the
whole intersection at depth four onto the whole intersection at depth
$n$, so nonemptiness is equivalent at those depths.
\end{proof}

This proves only equivalence of nonemptiness.  It does not identify a
whole target intersection with the image of a specified source
intersection, match their connected components, or exclude extra target
labels at the limiting image of a point.  Those stronger statements
must not be substituted for this corollary.

\subsection{A uniform part of the stopping argument}

\begin{lemma}[The full-sphere trace is impossible after four steps]
\label{depth:full-trace}
Assume an exact advancing realization whose base cells are regular closed
PL three-balls with disjoint interiors.  For a root source cell $R$ and
any descendant $V$ at relative depth at least four,
\[
        V\subsetneq R,\qquad \partial V\not\subset\partial R.
\]
\end{lemma}

\begin{proof}
Every colour path reaches colour zero in at most three steps.  The next
step has four distinct children with nonempty disjoint interiors, each
therefore a proper subset of its parent.  Every depth-four descendant, and
every later descendant, is consequently a proper subset of the root.
The advancing map and the exact union identities make all the cells in
question three-balls.

If regular closed three-balls $V\subset R$ had
$\partial V\subset\partial R$, then $\operatorname{Int}V$ would be a
nonempty open-and-closed subset of the connected set
$\operatorname{Int}R$: its relative closure is
$V\cap\operatorname{Int}R=\operatorname{Int}V$.  Thus their interiors and
their closures would coincide, contradicting proper containment.
\end{proof}

This proper-containment assertion does not prove that the proper trace $V\cap\partial R$ is connected or
that its complement in $\partial V$ is connected.  Even two nested PL
three-balls need not have these properties: a slab inside a cube can have
an annular trace on the cube boundary.  For the actual four-letter
hierarchy, Theorem~\ref{depth:uniform-nonseparation} proves the
connected-complement assertion by a separate four-row arithmetic argument.

\subsection{Simultaneous separation of whole contacts}

\begin{lemma}[A common point for all old contacts met by a fine cluster]
\label{depth:cluster}
In the setting of Lemma~\ref{depth:advance}, let $h$ be one ambient
homeomorphism and write $Y_j(s)=h(C_j(s))$ at every age $j$.
Fix an age $a$, finitely many nonempty finite sets $L_i$ of legal roots
and an integer $r\ge1$. Put
\[
 Z_i=\bigcap_{s\in L_i}Y_a(s),\qquad
 Q_i=\bigcap_{s\in L_i}T_a(s).
\]
For all sufficiently large $n$, if a connected union $W$ of at most
$r$ whole age-$n$ cells meets any of the $Z_i$, all the $Z_i$ it meets
have a common point. The threshold is independent of the fine names.
\end{lemma}

\begin{proof}
Put $\Psi=F\circ h^{-1}$. By \eqref{depth:whole-image},
$\Psi(Y_j(s))=T_j(s)$, so $\Psi(Z_i)\subseteq Q_i$.
Conversely, for any nonempty set $J$ of indices, a point of
$\bigcap_{i\in J}Q_i$, after applying $H^{-a}$, belongs to the
original targets of all names in $\bigcup_{i\in J}L_i$.
Lemma~\ref{depth:reflection} gives a common point of the corresponding
$D_m(s)$. Its image under $h\circ H^m\circ g^{-a}$ belongs to
$\bigcap_{i\in J}Z_i$. In particular
\[
  \bigcap_{i\in J}Z_i\ne\varnothing
   \quad\Longleftrightarrow\quad
  \bigcap_{i\in J}Q_i\ne\varnothing .
\]
Discard indices with $Q_i=\varnothing$, for which $Z_i=\varnothing$
as well.

For each nonempty set $J$ of remaining indices with
$\bigcap_{i\in J}Z_i=\varnothing$, compactness gives
\begin{equation}\label{tf:clearance}
 \delta_J=\min_{(y_i)\in\prod_{i\in J}Q_i}
                 \max_{i,j\in J}\|y_i-y_j\|>0.
\end{equation}
Indeed a zero minimum would give a common point of the $Q_i$.
Choose $n_0\ge a$ so that $2rL\theta^{n_0}<\delta_J$ for all
these finitely many $J$, taking $n_0=a$ if there are none.
Each constituent $Y_n(t)$ of $W$ has image $T_n(t)$ of diameter
at most $2L\theta^n$ by \eqref{depth:normal-estimate}. The intersection
graph of the constituents is connected, since otherwise two disjoint
closed subunions would separate $W$. Their images still intersect along
each edge. A simple path uses at most $r$ constituents, whence
$\diam\Psi(W)\le 2rL\theta^n$.
If $W$ met every $Z_i$ for such a $J$, choosing $x_i\in W\cap Z_i$
would give $y_i=\Psi(x_i)\in Q_i$ and
$\delta_J\le\diam\Psi(W)$, impossible for $n\ge n_0$.
\end{proof}

\subsection{Entire wall traces and the two-face principle}
\label{tf:section}

Fix a current depth $d$ and use the common source hierarchy
\begin{equation}
 X_n(s)=g^{d-n}D_4(s),\qquad
 \Phi=F_g\circ H^4\circ g^{-d},
 \label{tf:hierarchy}
\end{equation}
where $F_g$ denotes the canonical limit constructed in
Lemma~\ref{depth:advance} at base four. That lemma gives
\begin{equation}
 \Phi(X_n(s))=T_n(s),\qquad
              \operatorname{diam}T_n(s)\le2L\theta^n,
 \label{tf:carrier}
\end{equation}
with the constant $L$ of Lemma~\ref{depth:normal-lemma}.
The map $\Phi$ is not assumed injective. Only its whole-cell image
identity, already proved before any relative finite operation, is used.

\begin{lemma}[Whole faces on inherited walls, with their actual names]
\label{final:whole-face-seam}
Fix a current depth $d$ and put $X_n(s)=g^{d-n}D_4(s)$.
Let $V_1,\ldots,V_k$ be whole macros, at possibly different ages
$a_i$, and let $a\ge\max_i a_i$. Write
$S=\bigcup_i\partial V_i$. For every $N\ge a$ the following assertions
hold.
\begin{enumerate}
\item The spheres $\partial V_i$ are finite subcomplexes of the
age-$N$ cellulation. Their whole closed two-cells form a finite cover
$\mathcal F_N(S)$ of $S$, including all its edges and vertices.
\item Every $F\in\mathcal F_N(S)$ has an occurring complete label
consisting of exactly two actual age-$N$ roots, say $s_F,t_F$, on
its relative interior, and
\[
             F=X_N(s_F)\cap X_N(t_F).
\]
This equality concerns the entire intersection. In particular the
fine faces are not merely components or clipped portions of older
named intersections.
\item Every such $F$ is contained in one whole age-$a$ two-face of
$S$. This containment uses the complete-parent refinement; its
whole-intersection identity in the preceding assertion is obtained
independently from the age-$N$ cellulation.
\item If $F,G\in\mathcal F_N(S)$ are disjoint, then
\[
 \bigcap_{s\in\{s_F,t_F,s_G,t_G\}}T_N(s)=\varnothing.
\]
Thus they are legitimate inputs to whole-contact separation with
their literal age-$N$ labels.
\end{enumerate}
All statements are preserved by one common ambient state chart.
\end{lemma}
\begin{proof}
For every $n$, the map $g^{d-n}$ transports the fourth-macro partition
onto the age-$n$ partition. It preserves simultaneous membership in
all macros in both directions. Consequently it transports each exact
complete-label locus and its closure with the same actual root names.
Theorem~\ref{wall:regular} applies anew in this common chart: a
one-name locus closes to its whole macro, a two-name locus to its
whole pair disk, a three-name locus to its whole triple arc, and an
occurring label with at least four names to its singleton whole
intersection. This also excludes nonoccurring point-only pairs from
the list of two-faces. A pair with two isolated contact points is not
an occurring complete two-name locus and is never selected as a face.

At age $a_i$ the sphere $\partial V_i$ is the union of its closed
boundary cells. Corollary~\ref{wall:refinement} makes each of these
cells, and its intrinsic boundary, an exact union of closed cells at
every later age. Thus $\partial V_i$ is a subcomplex at ages $a$ and
$N$. Local finiteness on these compact spheres makes the restrictions
finite. In any whole age-$a$ face $D\subset\partial V_i$, the union
of its contained age-$N$ two-cells is closed. Its complement in $D$
would be relatively open and contained in a finite union of edges and
vertices, which has empty interior in a disk. Hence this complement is
empty. The whole two-cells therefore cover every sphere, including
their lower-dimensional strata.

For an age-$N$ two-cell $F$ in $S$, its relatively open locus is in
one old open cell by the literal complete-parent identity. This old
cell is in the age-$a$ wall subcomplex. It has dimension at most two;
it cannot have dimension less than two, since it contains the open
two-cell. It is therefore an old open two-cell. Taking closures proves
$F\subset D$ for the corresponding whole old face $D$. The equality
$F=X_N(s_F)\cap X_N(t_F)$ follows instead from the preceding
application of Theorem~\ref{wall:regular} at age $N$. Containment in an
older face alone would not prove that equality.

Finally, if the displayed target intersection in the last assertion
were nonempty, multiplying by $H^{-N}$ and applying
Lemma~\ref{depth:reflection} would give a common point of the fourth
macros with those exact four names (or fewer after repetitions).
Applying $g^{d-N}$ would give a point of $F\cap G$, a contradiction.
All names at this age are legal in the same original zero-layer
partition. Common state conjugation changes the placements by the
same homeomorphism and leaves this simultaneous-membership argument
unchanged.
\end{proof}

\begin{remark}[Objects to which reflection is applied]
\label{final:whole-face-scope}
The separation test is applied to the whole age-$N$ faces before the
wall drawing $E$. The map $E$ need not preserve each such fine face;
only its image diameter is prescribed. Injectivity still gives
$E(F)=E(X_N(s_F))\cap E(X_N(t_F))$.
The disk windows and the polygonal regions used to draw cuts are not
asserted to be whole named intersections and are not fed to contact
reflection. In the cut construction, the disjoint boundary arcs used
as separation inputs are finite unions of genuine same-age edges and
vertices. Apply whole-contact separation to each disjoint pair of
their constituent closed cells and take one finite maximum of the
thresholds. This is the precise finite-union extension needed there.
\end{remark}

\begin{theorem}[The two-face principle for an entire inherited-wall trace]
\label{tf:two-face}
Let $S$ be a finite union of ancestor spheres in \eqref{tf:hierarchy}
with the whole two-face cover $\mathcal F_N(S)$ of
Lemma~\ref{final:whole-face-seam}. Suppose one ambient homeomorphism
$E$ satisfies $\diam E(D)<\gamma$ for every $D\in\mathcal F_N(S)$,
where $\gamma>0$. There is $n_0\ge N$ such that for every $n\ge n_0$
and every whole age-$n$ macro $W$,
\begin{equation}\label{tf:whole-trace}
                 \diam E(W\cap S)<2\gamma .
\end{equation}
\end{theorem}
\begin{proof}
Apply Lemma~\ref{depth:cluster} with $m=4$, $h=g^d\circ H^{-4}$,
$a=N$ and $r=1$. Then $Y_j(s)=X_j(s)$ at every age and each old
face is the entire intersection of its two named cells by
Lemma~\ref{final:whole-face-seam}. A whole $W$ is connected.
In particular, $W$ cannot meet two disjoint old faces. If its trace
is nonempty, take any $x,y\in E(W\cap S)$ and choose respective
faces $D,D'$ containing $E^{-1}x,E^{-1}y$. They meet, so choose
$z\in D\cap D'$. Then
\[
 \|x-y\|\le\|x-E(z)\|+\|E(z)-y\|
 \le\diam E(D)+\diam E(D')
 \le 2\max_{G\in\mathcal F_N(S)}\diam E(G)<2\gamma .
\]
The point $z$ may lie outside $W$ and the trace may be disconnected.
An empty trace has diameter zero.
\end{proof}

\begin{remark}[The scope of contraction and reflection]
\label{tf:scope}
The proof uses the image of each whole macro, not an equality between
the image of an intersection and the intersection of images. It needs
neither shrinking source three-cells nor inverse-stage convergence.
A persistent nested-box construction meeting two fixed disjoint old
whole faces would violate the positive clearance \eqref{tf:clearance}.
Local incidence and connected trace complements alone do not supply
that clearance. The actual disconnected trace of
Lemma~\ref{depth:bad-trace} is fully permitted by the argument.
\end{remark}

\subsection{Pointwise hosts and exact stopping covers}

\begin{lemma}[A genuine opposite-mark face through every wall point]
\label{depth:point-host}
Let a locally finite regular PL cellulation of a three-manifold have its
three-cells marked inside or outside, and let $R$ be the inside union.
Assume every occurring complete label determines a unique closed cell
equal to the entire intersection of its three-cell names.  Every
$x\in\partial R$ lies in a genuine closed two-cell separating an inside
and an outside three-cell, and the entire intersection of those two
three-cells is that face.
\end{lemma}

\begin{proof}
Let $Q$ be the cell whose relative interior contains $x$.  Both marks occur
among the three-cells incident with $Q$; otherwise local finiteness would
make $x$ an interior or exterior point.  The dual adjacency graph of these
incident three-cells, through two-cells containing $Q$, is connected.
For a vertex use an arc in its two-sphere link avoiding the finitely many
link vertices; for an edge use its circle link; for a two-cell use its
two sides.  A chain from an inside to an outside cell crosses an
opposite-mark two-face $F\supset Q$.  Its relative interior has precisely
the two incident names.  The whole-intersection hypothesis identifies
their entire intersection with $F$.
\end{proof}

Consequently small genuine whole faces suffice for Faces.  A single
genuine host for every possible degenerate pair contact is stronger than
this requirement.  Control of an entire later wall trace is supplied by
Theorem~\ref{tf:two-face}, without a connectedness or host-count condition.

\begin{lemma}[Earliest good ancestors give an exact stopping cover]
\label{depth:stopping-cover}
Consider a finitely branching substitution tree of nonempty compact
regular closed cells. Suppose each parent is the exact union of its
children and distinct children have disjoint interiors. Fix integers
$m\ge0$ and $0\le a\le b$. Measure all depths from the same root and
test goodness relative to that root. Suppose each node at depth $m+b$
has a good ancestor, possibly itself, at a depth in $[m+a,m+b]$.
Then the earliest such ancestors form a finite prefix-free family.
Every depth-$(m+b)$ node lies below a unique selected ancestor.
The selected cells cover the root, and each node at depth at most $m$
is the exact union of the selected descendants below it, allowing the
node itself. Distinct selected cells meet only on their boundaries.
\end{lemma}

\begin{proof}
Select the first good node in the prescribed interval on each path
to depth $m+b$. Any path through a selected node has the same initial
segment up to that node, hence the same first selection. Finiteness
and the prefix-free assertion follow. Each node of depth at most $m$
is the union of its descendants at depth $m+b$. Grouping those
descendants by their selected ancestor and applying the same union
identity within each group proves the claimed equalities.
Distinct selected nodes lie in different children of their last
common ancestor, so their interiors are disjoint. If a point of one
cell lay in the interior of the other, regular closedness of the
first would force their interiors to meet. Thus every common point
lies on both boundaries.
\end{proof}

Theorem~\ref{cw:thm} supplies the actual good-ancestor assertion
with $a=4,b=20$. The geometric input includes connectedness of the
entire trace and connectedness of its complement; these are proved
separately. The stopping lemma then gives the exact covers with no
additional list of marked states.

\section{Stopping and relative compression}
\label{fo:section}

We use the first bounded-waiting family, the whole wall cells of
Theorem~\ref{wall:regular}, and the two-face principle
(Theorem~\ref{tf:two-face}). We give the drawing and
engulfing arguments since the size of a limiting target alone gives
no upper bound for the required source diameters.

\subsection{The stopping input}

For the hierarchy rooted at a fixed whole ball $R$, call a descendant
\emph{good} when its trace on $\partial R$ is empty or path connected.
Theorem~\ref{cw:thm}, proved in Appendix~\ref{app:waiting}, gives a good
descendant on every branch at a relative depth in $[m+4,m+20]$, for
every integer $m\ge0$. Its trace has nonempty path-connected complement
in its own sphere. The root remains $R$ throughout this assertion;
the trace is not replaced by a trace on an intermediate parent.

The arithmetic has two parts. Seven consecutive zero selections give
an interior node. After a positive selection at depth at least four,
the next selection is good when it is $0$, $2$, or $3$; after colour
$1$, a further $1$ is good as well. The half-open height windows,
offset bounds, and complete transition calculations are printed in
Section~\ref{cw:section}. The separate nonseparation argument in
Section~\ref{depth:nonseparation-section} proves connectedness of the
trace complement. These statements concern the actual marked
ancestors. They do not assume that an arbitrary later trace is connected.

Lemma~\ref{depth:stopping-cover} turns the earliest good ancestors into
a finite prefix-free exact cover. The remainder of this section uses
that cover once. Later fine cells are controlled by the two-face
estimate, so no second search for connected traces is needed.

\subsection{The common refinement on actual walls}

Fix an integer $d\ge0$. Use coordinates in which the old balls are
$D_4(s)$ and the distinguished ball is $R=D_{4+d}(s_*)$.
At absolute age $n$ put
\[
             X_n(s)=g^{d-n}D_4(s)\qquad(n\ge0).
\]
Thus $X_0(s_*)=R$ and every whole ball is exactly the union of
its children at the next age. These are common PL copies of the
fourth-macro partition. The single fixed homeomorphism between these
coordinates and the normalized source of \eqref{depth:canonical-stages} is
$H^4g^{-d}$. It is the same map at all ages. Only its topological
properties will be used here; no global uniform-continuity assertion
is being made.

Write $\mathcal C_n$ for the decomposition supplied by
Theorem~\ref{wall:regular} in this chart. The complete label of a
point at a coarser age is exactly the set of ancestors of all its
current names. Thus an open fine cell is in a single open coarse
cell. In fact each closed coarse cell is a union of closed fine
cells: it is an entire intersection of its names, and each of those
is a union of whole fine balls. Likewise its relative boundary is
a union of fine cells. For an open two-cell of a coarse face the
fine two-cells are dense, since the fine edges and vertices form a
locally finite graph. Taking closures proves that the entire coarse
disk is tiled by closed fine disks meeting along subcomplexes of their
boundaries. The corresponding one-dimensional assertion holds for
every coarse edge. All these subdivisions of a fixed compact complex
are finite.

We will use the following precise consequence of separation.
If two disjoint compact sets are finite unions of closed cells of a
fixed $\mathcal C_a$, then, for all sufficiently large $n$, no single
closed cell of $\mathcal C_n$ meets both. Indeed apply Lemma~\ref{depth:cluster} with one fine ball to all pairs of the finitely
many constituent whole intersections. Any fine cell is contained in
a fine ball. This use is invariant under the common change of
coordinates above. In particular every nondegenerate coarse edge
eventually subdivides into at least two edges, since its two endpoints
are disjoint whole vertex intersections. Repeating on each of finitely
many current edges gives as many ordered vertices as desired.

\begin{lemma}[A cut with free ends in two prescribed intervals]
\label{fo:cut}
Let $Q$ be a PL disk tiled by faces at some age, with boundary in
that age's graph. Let its boundary be split cyclically into four
nondegenerate closed arcs $U,W,V,Z$, meeting just at consecutive
endpoints, all made of graph edges. At a sufficiently fine later age
there is a simple proper edge path in $Q$ with one endpoint in the
relative interior of $U$ and the other in the relative interior of
$V$.
\end{lemma}

\begin{proof}
Take the later age so no fine face meets both $W$ and $Z$.
Colour all closed faces of $Q$ meeting $W$ red and the others blue.
All incident faces at points of $W$ are red and at points of $Z$ blue.
Keep the interior edges between red and blue, including their endpoints.
At an interior vertex this graph has even degree, by the cyclic list
of incident colours. At a boundary vertex the degree is odd exactly
when the incident colours on its two boundary edges differ, by
the linear list of incident faces. Along $U$ the colours start with
one colour and end with the other, giving an odd number of odd-degree
vertices in its relative interior. The same holds along $V$, with
none elsewhere. Some component therefore meets both open arcs.
Take a simple path between the two, and truncate at consecutive
boundary visits of different types. No retained edge or vertex
meets $W$ or $Z$. The resulting edge path has its interior in the
open disk as required. By planar PL Schoenflies it divides the disk
into two disks, each a union of whole faces. Indeed an open fine
face is connected and avoids the path.
\end{proof}

\begin{lemma}[Simultaneous drawing on finitely many whole faces]
\label{fo:mesh}
Fix a finite collection $\mathcal D$ of closed faces of $\mathcal C_a$
and $\gamma>0$. There are an ambient homeomorphism $E$ preserving
every closed cell of $\mathcal C_a$ setwise and an age $N\ge a$ such
that, for every $n\ge N$, every closed two-cell of $\mathcal C_n$
contained in a member of $\mathcal D$ has $E$-image of diameter
less than $\gamma$.
\end{lemma}

\begin{proof}
We give the construction including the choices along common edges.
Choose enough vertices of a common later subdivision on the finitely
many boundary edges that every disk has at least four boundary
vertices. Mark these vertices and the original ones as anchors.
For each disk $D$ choose four of its anchors as corners of a PL
square chart $u_D:D\to[0,1]^2$ in cyclic order. Such a chart is
obtained by extending a polygonal boundary homeomorphism across
the disk. Values of the sought map at all anchors will be fixed.

Take $m\ge2$ so large that in each chart every set of coordinate
diameter at most $4/m$ has inverse image of diameter less than
$\gamma$. This follows by uniform continuity on finitely many
squares. In each disk plan $m-1$ bottom-to-top cuts near the lines
$x=i/m$. In each of the resulting strips plan $m-1$ left-to-right
cuts near $y=j/m$. On each of the four original sides prescribe
a target for each needed endpoint, in the open coordinate interval
of radius $1/(10m)$ about its ideal position. The targets can be
chosen off all anchors and pairwise different on every shared
physical edge, since there are finitely many choices and every
permitted interval is open. Each such target specifies an open
interval between consecutive anchors on an actual old edge,
as well as its order among the targets there.

In each such anchor interval choose disjoint nondegenerate closed
source subarcs, one for each target in that order, strictly between
the anchors and separated by nondegenerate gaps. These are chosen
as unions of edges at a common finer age, possible by the iterated
edge subdivision just proved. We need no metric density of the
subdivision vertices in the original coordinates. The subarcs serve
as the two available endpoint arcs in Lemma~\ref{fo:cut}. Distinct
disks have disjoint assigned subarcs even on shared physical edges.

In each disk make the bottom-to-top paths in order from left to right.
After one path use the remaining right-hand disk, which contains
both subarcs for each later path. The two complementary boundary
arcs at each step are nondegenerate and disjoint. Thus the lemma
applies each time after taking a common refinement for everything
already drawn. In the target square join the chosen bottom and
top targets by straight segments. They are disjoint and ordered,
and the strip between consecutive segments is a convex quadrilateral,
allowing the two outer sides as segments as well.

On each new vertical path choose, for each of its two sides,
ordered targets at heights within $1/(10m)$ of $j/m$ on the
corresponding straight segment. Make them pairwise distinct on
that segment. Choose source subarcs on the entire path in their
combined order as before, using further edge subdivisions.
The outermost sides already have their assignments. In each strip
make the horizontal paths from bottom to top by Lemma~\ref{fo:cut}
on the remaining top disk. Their targets are the straight segments
joining the prescribed points in the convex strip. The segments
are disjoint since the endpoints are ordered on both sides. A
target endpoint for a cut from the other side of a shared path
merely subdivides the boundary of a region. No coincidence of
endpoints from the two sides is required.

After these finitely many cuts take a common age $N$ containing
the entire drawn graph. Map the old boundary edges monotonically
to themselves fixing their anchors and sending all actual endpoints
to their targets. There is one compatible PL map on each such edge
by the order of the assigned subarcs. Map the vertical paths to their
segments in the same way, respecting endpoints from both sides.
Map the horizontal paths onto their segments. All these prescriptions
agree on the graph. In each remaining region the specified boundary
map is a homeomorphism onto the boundary of the corresponding
polygon by the order of the successive proper cuts. Extend it across
the disk, for example by conjugating to two standard disks and
coning. This gives a homeomorphism on each whole $D$ compatible
on every shared boundary. In the square each target region has
both coordinate ranges of length at most $1.2/m$, including the
outermost regions, hence has diameter less than $4/m$.

Every later open fine face inside $D$ avoids this graph and is
connected. It lies in one region, and its entire closed face lies
in that region's closure. This gives the asserted diameter bound
including the boundary of the face.

Finally keep the remaining old edges fixed, extend the already
common boundary map across each unassigned old face, and then
extend the sphere map of each age-$a$ ball across that ball by
coning in a ball chart. At every step the map on each cell boundary
was already prescribed just once. They preserve the respective
closed cells. Local finiteness gives continuity of the pasted maps
and of their pasted inverses. This yields a single ambient $E$.
\end{proof}

\subsection{A window chosen before the fine cells}

\begin{lemma}[Compression relative to the entire sphere]\label{fo:cap}
Let $V$ be a PL three-ball, $A\subset\partial V$ a nonempty connected
compact subpolyhedron with nonempty connected complement in the
sphere, and $K_0\subset V$ compact and disjoint from $A$.
There is an open neighbourhood $O$ of $A$ in $\partial V$ such
that every compact $Y\subset V$ with $Y\cap\partial V\subset O$
can be sent off $K_0$ by a homeomorphism of $V$ fixing its whole
sphere pointwise.
\end{lemma}

\begin{proof}
First take a compact connected subset $L$ of $\partial V\setminus A$
containing $K_0\cap\partial V$. One can cover that compact set by
finitely many small closed disks in the open complement and join
them by finitely many paths there. Use a single point if the set
is empty. Choose a sufficiently small connected polygonal surface
neighbourhood of $A$ in $\partial V$ disjoint from $L$. For example
triangulate with $A$ a subcomplex, subdivide finely, and take a
regular neighbourhood. Explicitly after barycentric subdivision
$A$ is a full subcomplex. Interpolate the values zero at its vertices
and one at all others linearly on the small triangles, and use
the sublevel set at $1/2$. Its boundary is a finite union of
disjoint polygonal circles, and each point of the sublevel set
joins $A$ within its simplex. The construction can be made in any
prescribed neighbourhood of $A$.

The connected surface neighbourhood on the sphere has a disk on
the complementary side of each boundary circle by polygonal
Schoenflies and connectedness. Only one complementary component
contains $L$. Filling all the other components gives a closed
polygonal disk $D$ with $A\subset\operatorname{int}_{\partial V}D$
and $D\cap K_0=\varnothing$. Take $O=\operatorname{int}_{\partial V}D$.

Map $(V,D)$ to the unit cube with its top face. This is obtained
by mapping the two disks of the sphere compatibly to the top face
and the closure of its complement and coning the sphere map in
a ball chart. In cube coordinates $Y$ misses the bottom and sides,
and $K_0$ misses the top. For nonempty $Y$ choose $0<a<1$ below
all its heights and $a<c<1$ above all the heights of $K_0$.
Take an increasing piecewise linear interval homeomorphism $l$
fixing $0,1$ and sending $a$ to $c$. Let $\chi$ on the horizontal
square take values in $[0,1]$, be continuous, equal to one on the compact
projection of $Y$, and zero on the boundary. For example, if $S_0$ is
that square and $Y_0$ the projection, use
$\chi(v)=\operatorname{dist}(v,\partial S_0)/
(\operatorname{dist}(v,\partial S_0)+\operatorname{dist}(v,Y_0))$;
the denominator is positive because $Y_0$ misses $\partial S_0$. The map
\[
         (v,z)\longmapsto
    (v,(1-\chi(v))z+\chi(v)l(z))
\]
is a continuous bijection of the cube by strict increase in every
vertical fibre. It fixes the entire boundary, and takes all of
$Y$ above $K_0$. Conjugate back to $V$. For empty $Y$ take the
identity. No pointwise fixing of $K_0$ is asserted.
\end{proof}

\subsection{The operation}

\begin{theorem}[A persistent inner collar from one stopping family]
\label{fo:main}
For every legal state \eqref{depth:root-state} at base four, every compact
$K_{\rm int}\subset\Int B$, and every $\varepsilon>0$, there are
$\ell>0$ and $e$ as in \eqref{depth:step} with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every $x\in\partial B$ there are names $s,t$ with
\[
 x\in C'(s)\cap C'(t),\quad C'(s)\subset B,\quad
 C'(t)\subset{E}\setminus\Int B,\quad
             \diam\bigl(C'(s)\cap C'(t)\bigr)\le\varepsilon.
\]
The intersection in this inequality is the entire closed intersection.
\item Every new inside whole cell meeting $\partial B$ is disjoint
from $K_{\rm int}$. In particular every point of $K_{\rm int}$ lies
in a whole new closed cell contained in $\Int B$.
\end{enumerate}
The same $e$ works with every larger integer in place of $\ell$.
The construction uses only one good stopping family and its windows.
\end{theorem}

\begin{proof}
\textit{First stops and windows.}
Work in $\rho$-coordinates. Set
$R=\rho(B)=X_0(s_*)$ and $K_0=\rho(K_{\rm int})\subset\Int R$.
Apply Theorem~\ref{cw:thm} to the age-zero root $R=X_0(s_*)$
with $m=d$. Goodness is tested against $\partial R$ throughout,
including after a branch passes its age-$d$ ancestor. Take the earliest good stops
$V_i$ at ages $a_i\in[d+4,d+20]$. They are a finite prefix-free
cover of $R$ with disjoint interiors; every old inside macro is
exactly a union of the stops below it. These are the exact stopping
cover assertions of~Lemma~\ref{depth:stopping-cover}.

Put $S_i=\partial V_i$ and $A_i=V_i\cap\partial R\subset S_i$.
For every nonempty $A_i$, Theorems~\ref{cw:thm} and \ref{depth:uniform-nonseparation} give
a connected compact subpolyhedron with nonempty connected complement
in $S_i$. Apply Lemma~\ref{fo:cap} with the fixed compact set
$K_0\cap V_i$ to obtain $O_i$. Choose $r>0$ so that, for every
nonempty $A_i$, its relative $r$-neighbourhood in $S_i$ lies in $O_i$.
These choices precede the future cells and the wall drawing.

\textit{One wall drawing and one common fine age.}
Let $a=d+20$ and $S=\bigcup_iS_i$. Each stop and each old inside
macro is a union of age-$a$ macros. The spheres and their traces are
finite subcomplexes at age $a$. Fix $\varepsilon_0>0$, to be chosen
at the end, and choose
\begin{equation}
                   0<2\gamma<\min(\varepsilon_0,r).
 \label{fo:gamma}
\end{equation}
Use Lemma~\ref{fo:mesh} on the age-$a$ two-faces of $S$.
It gives one $E$ and $N\ge a$. The map $E$ preserves each $V_i$,
$R$, $S_i$, $A_i$, and every old named macro as a set, since each is
a union or an intersection of age-$a$ cells. The sets $K_0$ and $O_i$
remain the prescribed subsets of these coordinates; they need not be
preserved by $E$.

Lemma~\ref{final:whole-face-seam} supplies the finite cover of $S$
by whole age-$N$ faces, with their actual complete pair labels. It also
proves, separately, that each is contained in one designated age-$a$ face. They all have
$E$-diameter below $\gamma$. Theorem~\ref{tf:two-face} gives a single
$L\ge N$ such that
\begin{equation}
       \diam E(W\cap S)<2\gamma
       \quad\hbox{for every whole macro $W$ at every age $n\ge L$.}
 \label{fo:all-traces}
\end{equation}
There is no second search for connected or otherwise good descendants.

\textit{The entire frame fits its first window.}
Let $W$ be a whole inside age-$L$ macro in its unique first-stop
ancestor $V_i$, and suppose $W\cap\partial R\ne\varnothing$.
Then $W$ meets $A_i$, and
\[
             E(W)\cap S_i=E(W\cap S_i)
\]
meets $A_i=E(A_i)$. By \eqref{fo:all-traces}, its entire diameter is
below $2\gamma<r$. Thus its entire frame lies in $O_i$, however many
components that frame has.

Let $Y_i$ be the union of the \emph{whole} sets $E(W)$ for all such
age-$L$ macros in $V_i$ meeting $\partial R$. It is a finite compact
union with $Y_i\cap S_i\subset O_i$. If $A_i$ is empty, $Y_i$ is empty.
Lemma~\ref{fo:cap} supplies $Q_i:V_i\to V_i$ with
\[
 Q_i|_{S_i}=\mathrm{id},\qquad
                  Q_i(Y_i)\cap(K_0\cap V_i)=\varnothing.
\]
Use the identity in the empty case. The $Q_i$ and their inverses agree
on all overlaps, because each fixes its entire sphere. Paste them and
extend by the identity outside $R$ to obtain one ambient homeomorphism
$Q$. It fixes $S$ pointwise. It preserves every old inside macro,
each a union of first stops, and fixes each old outside macro pointwise.
It therefore preserves all their entire named intersections as well.

\textit{The same correction proves both conclusions.}
Put $e_0=QE$. Every root-boundary point lies in a genuine age-$L$
two-face between an inside and an outside macro. This pointwise fact
follows from the regular cellulation and the connected incidence link;
it is~Lemma~\ref{depth:point-host}. Their entire intersection is that face.
It lies in $S$ and in the trace of either incident macro, so its
$E$-diameter is below $2\gamma<\varepsilon_0$. Its $E$-image lies in
$\partial R$, fixed pointwise by $Q$. Since $e_0$ is injective,
\[
                     e_0(W\cap Z)=e_0(W)\cap e_0(Z).
\]
The diameter bound thus concerns the entire transported intersection.
This proves the boundary conclusion in $\rho$-coordinates.

If an inside new macro $e_0W$ meets $\partial R$, then $W$ also met
that sphere. Its whole $E$-image was included in the corresponding
$Y_i$, so its whole $e_0$-image avoids $K_0$. Every point of $K_0$ is
covered by an inside new macro, and any such macro must therefore miss
$\partial R$. Being contained in $R$, it lies wholly in $\Int R$.
This proves the stronger interior assertion and Safe.

\textit{Persistence and return to the original state.}
The same $e_0$ works for all ages $n\ge L$. The whole-trace estimate
already holds for every such age, and $Q$ fixes $S$. An inside age-$n$
macro meeting $\partial R$ is contained in an age-$L$ ancestor meeting
$\partial R$. Its whole $E$-image is consequently already in the same
$Y_i$, so it is sent off $K_0$ by the same $Q_i$.

Choose $\varepsilon_0$ using uniform continuity of $\rho^{-1}$ on
the compact sphere $\partial R$, so that subsets of that sphere of
diameter below $\varepsilon_0$ have inverse images of diameter at most
$\varepsilon$. Set
\[
                         \ell=L-d>0,\qquad e=\rho^{-1}QE\rho.
\]
Then $e\rho^{-1}g^{-\ell}D_4(s)=\rho^{-1}e_0X_L(s)$, as required.
All old-cell equalities, marks, whole intersections, and interior
containments transport exactly. The same calculation at each $n\ge L$
gives the persistence assertion.
\end{proof}

\begin{corollary}[Whole inside boundary layers enter arbitrary inner collars]
\label{fo:collar}
Let $U$ be any relatively open neighbourhood of $\partial B$ in $B$.
The same finite operation can satisfy the prescribed Faces accuracy and
\begin{equation}
 \bigcup\{C'(s):C'(s)\subset B,\ C'(s)\cap\partial B\ne\varnothing\}
                         \ \subset U.
 \label{fo:inner-collar}
\end{equation}
The inclusion holds for all subsequent ages with the same correction.
\end{corollary}
\begin{proof}
Take $K_{\rm int}=B\setminus U$, a compact subset of $\Int B$,
in Theorem~\ref{fo:main}.
\end{proof}

Equation~\eqref{fo:inner-collar} controls whole three-cells in the normal
direction, while \eqref{fo:all-traces} controls entire contact traces
in the tangential directions. Their shared input is that one fine
cell cannot bridge disjoint old whole faces. The relative compression
turns that trace constraint into a constraint on the entire body.
All shared boundaries have one correspondence throughout: $E$ is
defined compatibly on them, and the subsequent $Q_i$ fix them pointwise.
This proves an inner collar statement; no assertion that the whole
outside boundary layer is in a two-sided collar is needed.

\section{Adaptive stages and their exact original target}
\label{finish:adaptive-section}

The relative operation has now been proved for every state.  We apply it
repeatedly, then carry out the interior localization needed for a closed
ball homeomorphism.  The uniform limit of the first stage sequence need
not be injective in the interior; the second sequence is designed to
become permanently fixed on each compact interior set.

\paragraph{The inputs carried forward.}
Only three conclusions of Theorem~\ref{fo:main} are used below:
preservation of every old whole cell, Faces for the entire intersection
of an inside and an outside cell, and Safe for an entire closed cell
through each requested interior point.  The theorem provides these for
every legal state with the same step and the same ambient correction.
Its stronger persistent inner-collar conclusion is available, but is not
needed for the subsequent induction.  In particular, the induction does
not require connected fine traces or decay of the source three-cell mesh.

Put $s_*=(3,0)$ and fix the actual source ball
\begin{equation}\label{finish:initial-source}
 B=H^4D_4(s_*),\qquad d_0=0,\qquad \rho_0=H^{-4}.
\end{equation}
Lemma~\ref{depth:base-four-chart} supplies its explicit global
bi-Lipschitz chart from the standard cube.  In particular $B$ is a
compact PL three-ball and $\rho_0(B)=D_4(s_*)$.
Choose an increasing compact exhaustion $Q_n$ of $\operatorname{Int}B$,
for example
\[
 Q_n=\{x\in B:\operatorname{dist}(x,\partial B)\ge1/n\}
 \qquad(n\ge1).
\]
Empty early terms cause no problem.

At state $(d_n,\rho_n)$ apply Theorem~\ref{fo:main} with compact request
$Q_{n+1}$ and accuracy $2^{-(n+1)}$.  Let the resulting length be
$\ell_n>0$ and the ambient correction be $e_n$.  Define
\begin{equation}\label{finish:adaptive-update}
 d_{n+1}=d_n+\ell_n,
 \qquad \rho_{n+1}=g^{\ell_n}\rho_n e_n^{-1},
 \qquad C_n(s)=\rho_n^{-1}D_4(s),
 \qquad f_n=H^{d_n+4}\rho_n.
\end{equation}
Every $f_n$ is an ambient homeomorphism, $f_0=\operatorname{id}$, and
$d_n\ge n$.

\begin{proposition}[Exact adaptive coherence]\label{finish:coherence}
Every state satisfies $\rho_n(B)=D_{d_n+4}(s_*)$.
For $n\ge a$ and every legal root $s$,
\begin{equation}\label{finish:stage-identity}
 \rho_n(C_a(s))=D_{4+d_n-d_a}(s),\qquad
 f_n(C_a(s))=A_{4+d_n-d_a,d_a}(s).
\end{equation}
Every earlier whole cell is the exact finite union of its current
substitution descendants.  The source cells at each stage form the
whole ambient cover and are nonempty compact balls.  For $a\ge1$ the
following two conclusions hold:
\begin{align}
 x\in\partial B\quad&\Longrightarrow\quad
 \begin{gathered}
 \exists s,t:\ x\in C_a(s)\cap C_a(t),\qquad
 C_a(s)\subset B,\qquad
 C_a(t)\subset E\setminus\operatorname{Int}B,\\
 \operatorname{diam}(C_a(s)\cap C_a(t))\le2^{-a};
 \end{gathered}
 \label{finish:small-faces}\\
 x\in Q_a\quad&\Longrightarrow\quad
 \exists s:\ x\in C_a(s)\subset\operatorname{Int}B.
 \label{finish:safe}
\end{align}
\end{proposition}
\begin{proof}
The state update is exactly the one in the finite operation.  It
preserves the source root because $e_n$ preserves all current whole
cells and the root is their exact finite inside union.

We prove the cell identities simultaneously by induction.  At $n=a$ the
first identity is the definition of $C_a(s)$.  If it holds at $n$, the
seven-rule union identity expresses $D_{4+d_n-d_a}(s)$ as the finite
union of the fourth macros rooted at its actual depth-$(d_n-d_a)$
descendants.  Pulling back by $\rho_n$ makes $C_a(s)$ the exact union
of those current whole cells.  The correction $e_n$, preserving each
current whole cell, therefore preserves $C_a(s)$ itself.  Consequently
\[
 \rho_{n+1}(C_a(s))
 =g^{\ell_n}\rho_n e_n^{-1}(C_a(s))
 =g^{\ell_n}D_{4+d_n-d_a}(s)
 =D_{4+d_{n+1}-d_a}(s),
\]
where the last equality is the proved exact advancement identity.
The second identity in \eqref{finish:stage-identity} follows from
$d_a+(4+d_n-d_a)=d_n+4$.  The same finite unions prove the descendant
assertion at every stage.  Covering, compactness and the ball property
transport from the fourth-macro partition by the single ambient chart.
Finally \eqref{finish:small-faces} and \eqref{finish:safe} are exactly
the two conclusions of the operation used to construct stage $a$.
\end{proof}

\begin{theorem}[One global limit and whole target images]
\label{finish:uniform-limit}
The maps $f_n$ converge uniformly on the whole stable space to a continuous
map $F$.  They have one common global displacement bound.  For every
$a$ and every legal root $s$,
\begin{equation}\label{finish:whole-images}
 F(C_a(s))=T_{d_a}(s).
\end{equation}
In particular,
\begin{equation}\label{finish:original-colour-image}
 F(B)=K_3=v+Hv+H^2v+H^4K.
\end{equation}
\end{theorem}
\begin{proof}
Fix $a$ and any $x\in E$.  Choose a complete cell $C_a(i,q)$ containing
$x$.  By \eqref{finish:stage-identity} and the whole-macro estimate
\eqref{depth:normal-estimate}, every $f_n(x)$ with $n\ge a$ lies within
$L\theta^{d_a}$ of the same anchor $H^{d_a}Pq$.  Thus
\begin{equation}\label{finish:uniform-cauchy}
 \sup_{x\in E}\|f_n(x)-f_m(x)\|
 \le2L\theta^{d_a}\qquad(m,n\ge a).
\end{equation}
The bound is independent of $x$ and tends to zero.  Completeness of $E$
gives a global uniform limit, and the limit is continuous.  At $a=0$ the
same estimate and $f_0=\operatorname{id}$ give
\[
 \sup_{x\in E}\|f_n(x)-x\|\le2L\qquad(n\ge0).
\]

For a fixed compact $C_a(s)$, its entire image at stage $n$ is
$A_{4+d_n-d_a,d_a}(s)$.  The first estimate in
\eqref{depth:normal-estimate} makes these compact images converge in
Hausdorff distance to $T_{d_a}(s)$.  Uniform convergence on $C_a(s)$
makes the same images converge to $F(C_a(s))$.  Uniqueness of compact
Hausdorff limits proves \eqref{finish:whole-images}.  Taking $a=0$ and
$s=s_*$ gives \eqref{finish:original-colour-image}, by the original
seven-edge identity \eqref{eq:seven}.
\end{proof}

\begin{lemma}[Reflection in the adaptive source]\label{finish:reflection}
If finitely many normalized targets $T_{d_a}(s_j)$ have a common point,
then their whole source cells $C_a(s_j)$ have a common point.
\end{lemma}
\begin{proof}
Apply the inverse linear map $H^{-d_a}$ to their common target point.
It is common to the original placed targets $Pq_j+K_{i_j}$.
Lemma~\ref{depth:reflection} at macro base four gives a single point in
all $D_4(s_j)$.  Apply the same map $\rho_a^{-1}$ to that point.
The root names remain unchanged throughout.  Repetitions of names are
allowed and require no separate argument.
\end{proof}

\begin{theorem}[Boundary injectivity and interior--boundary separation]
\label{finish:separation}
The map $F$ is injective on $\partial B$, and
\begin{equation}\label{finish:mixed-separation}
 F(\operatorname{Int}B)\cap F(\partial B)=\varnothing.
\end{equation}
\end{theorem}
\begin{proof}
Suppose $x,y\in\partial B$ and $F(x)=F(y)$.  At any $a\ge1$ choose
the two whole pair contacts in \eqref{finish:small-faces}, one containing
$x$ and the other $y$.  Their four targets have the common point
$F(x)$ by \eqref{finish:whole-images}.  Lemma~\ref{finish:reflection}
gives a point $z$ in all four source cells.  It belongs to both entire
pair contacts, so
\[
 \|x-y\|\le\|x-z\|+\|z-y\|\le2^{1-a}.
\]
Let $a$ tend to infinity to obtain $x=y$.

Now suppose $x\in\operatorname{Int}B$, $y\in\partial B$, and
$F(x)=F(y)$.  Choose $a\ge1$ with $x\in Q_a$, and use
\eqref{finish:safe} to find a whole cell $C_a(s)\subset\operatorname{Int}B$
containing $x$.  At the same stage \eqref{finish:small-faces} supplies
an outside cell $C_a(t)\subset E\setminus\operatorname{Int}B$ containing
$y$.  Their two targets have the common point $F(x)$.  Reflection gives
a point in $C_a(s)\cap C_a(t)$, contradicting these two containments.
\end{proof}

\section{Interior localization with permanent fixing}
\label{finish:localization-section}

We give the complete localization argument used at the endpoint.  It
does not assert that the first limit is injective in the interior, and
does not require inverse stages to converge.  The construction works in
any finite-dimensional normed space; at the final application the norm
is the maximum norm in the fixed cube coordinates.

Write
\[
 U=\{x:\|x\|<1\},\qquad
 \overline U=\{x:\|x\|\le1\},\qquad S=\partial U.
\]
Let $v_n:E\to E$ be ambient homeomorphisms converging uniformly on $E$
to $G$, with each $v_n$ of bounded displacement.  Assume
\begin{equation}\label{finish:terminal-inputs}
 G(U)\cap G(S)=\varnothing,\qquad G|_S\text{ is injective}.
\end{equation}
No common displacement bound is needed for this general construction.
Put $I=G(U)$.

\begin{lemma}[The original interior image is open]\label{finish:open-image}
The set $I$ is open.
\end{lemma}
\begin{proof}
Take $x\in U$ and $y_0=G(x)$.  The compact set $G(S)$ omits $y_0$,
so choose $d>0$ with $B(y_0,d)\cap G(S)=\varnothing$.
For all sufficiently large $n$, the global error of $v_n$ from $G$ is
less than $d/3$.  We first claim that $B(y_0,d/3)\subset v_n(U)$.
If $y$ belongs to this smaller ball but $\|v_n^{-1}(y)\|\ge1$, the
continuous function $z\mapsto\|v_n^{-1}(z)\|$ along the segment from
$v_n(x)$ to $y$ takes the value one.  The segment lies in
$B(y_0,d/3)$ by convexity.  Thus some $u\in S$ has its image on that
segment, giving
\[
 \|G(u)-y_0\|
 \le\|G(u)-v_n(u)\|+\|v_n(u)-y_0\|<2d/3,
\]
a contradiction.

Fix $y\in B(y_0,d/3)$.  For all sufficiently large $n$ take
$x_n\in U$ with $v_n(x_n)=y$.  Compactness of $\overline U$ gives a
convergent subsequence with limit $x_*\in\overline U$.  Uniform
convergence and continuity of $G$ imply $G(x_*)=y$.  Since the smaller
ball avoids $G(S)$, the point $x_*$ is in $U$.  Hence the smaller ball
is contained in $I$.
\end{proof}

\subsection{A fixed support chart and its localization modulus}

Fix $0<s<r$.  Define
\[
 a(x)=\max\{\|x\|+r-s,r\},\qquad P(x)=\frac r{a(x)}x.
\]
Its radial function is $t$ for $t\le s$ and $rt/(t+r-s)$ for $t>s$.
Consequently $P:E\to B(0,r)$ is a homeomorphism fixing
$\overline B(0,s)$ pointwise.  For $\|y\|<r$ its inverse is
\[
 P^{-1}(y)=\frac{y}{\tau(y)},\qquad
 \tau(y)=\min\left\{1,\frac{r-\|y\|}{r-s}\right\}>0.
\]
The function $a$ is one-Lipschitz and $a(x)P(x)=rx$, so
\begin{equation}\label{finish:packing-estimate}
 a(x)\|P(y)-P(x)\|
 \le r\|y-x\|+|a(y)-a(x)|\,\|P(y)\|
 \le2r\|y-x\|.
\end{equation}
In particular $P$ is globally two-Lipschitz.

For a bounded-displacement ambient homeomorphism $w$, set
\[
 \ell_w(y)=
 \begin{cases}
 P wP^{-1}(y),&\|y\|<r,\\
 y,&\|y\|\ge r.
 \end{cases}
\]
This is an ambient homeomorphism.  To check the only joining issue,
if $\|w(x)-x\|\le M$, then \eqref{finish:packing-estimate} gives
\[
 \|P(w(x))-P(x)\|\le\frac{2rM}{a(x)}\longrightarrow0
 \quad\text{as }\|x\|\longrightarrow\infty.
\]
Approaching the boundary sphere of $B(0,r)$ under $P$ forces this
divergence of $\|x\|$, so the inner formula joins continuously to the
identity.  The inverse $w^{-1}$ has the same displacement bound, and
$\ell_{w^{-1}}$ is the continuous inverse.

Now fix another bounded-displacement ambient homeomorphism $q$ and put
\[
 \mathcal K=q(\overline B(0,s)),\qquad
 \mathcal D=q(\overline B(0,r)),\qquad
 C=qPq^{-1}:E\longrightarrow\operatorname{Int}\mathcal D.
\]
The map $C$ fixes $\mathcal K$.  For a bounded-displacement $w$ define
\begin{equation}\label{finish:localizer}
 L_w(y)=
 \begin{cases}
 CwC^{-1}(y),&y\in\operatorname{Int}\mathcal D,\\
 y,&y\notin\operatorname{Int}\mathcal D.
 \end{cases}
\end{equation}
The conjugate $q^{-1}wq$ has bounded displacement: if the displacement
bounds of $q,w$ are $M_q,M_w$, that of $q^{-1}$ is $M_q$, and
\[
 \|q^{-1}wq(x)-x\|\le2M_q+M_w\qquad(x\in E).
\]
Thus \eqref{finish:localizer} is $q\ell_{q^{-1}wq}q^{-1}$, an ambient
homeomorphism fixing the whole complement of $\mathcal D$.  It agrees
exactly with $w$ whenever both $y$ and $w(y)$ lie in $\mathcal K$.

\begin{lemma}[A modulus fixed before the correction]
\label{finish:localizer-modulus}
For fixed $q,s,r$ and every $\varepsilon>0$, there is $\delta>0$ such
that every ambient homeomorphism $w$ with
$\sup_x\|w(x)-x\|<\delta$ satisfies
$\sup_y\|L_w(y)-y\|<\varepsilon$.
\end{lemma}
\begin{proof}
The map $C$ is uniformly continuous on all of $E$, although $q$ need
not be.  Indeed
\[
 T(y)=q(\ell_{q^{-1}}(y))
\]
is uniformly continuous on the compact set $\overline B(0,r)$, and
$C=T\circ P$.  Use the global Lipschitz bound for $P$.
For $y=C(x)$, formula \eqref{finish:localizer} gives
$\|L_w(y)-y\|=\|C(w(x))-C(x)\|$.
Choose a uniform-continuity modulus for $C$ with target error
$\varepsilon/2$.  Then the supremum is at most
$\varepsilon/2<\varepsilon$ on the support, and is zero outside it.
The chosen $\delta$ depends only on the already fixed support chart
and the requested error, not on the future correction $w$.
\end{proof}

\subsection{Choosing all buffered support regions first}

\begin{lemma}[Capture of a compact subset of the original interior image]
\label{finish:capture}
For every compact $Q\subset I$ there exist $0<s<r<1$ such that, for all
sufficiently large $m$,
\[
 Q\subset v_m(B(0,s)),\qquad
 v_m(\overline B(0,r))\subset I.
\]
\end{lemma}
\begin{proof}
The set $M=\overline U\cap G^{-1}(Q)$ is compact and contained in $U$,
by \eqref{finish:terminal-inputs}.  Choose $0<s<r<1$ with
$M\subset B(0,s)$.  Then $Q$ and $G(S(0,s))$ are disjoint compact
sets and have positive distance.  Also $G(\overline B(0,r))$ is compact
in the open set $I$.  Uniform convergence immediately gives the second
inclusion.

For the first, choose $y\in Q$ and $x\in M$ with $G(x)=y$.
If $\|v_m^{-1}(y)\|\ge s$, the segment from $v_m(x)$ to $y$ has a
point $v_m(u)$ with $\|u\|=s$.  Its distance to $Q$, and the error
between $G(u)$ and $v_m(u)$, are both bounded by the global error of
$v_m$ from $G$.  For large $m$ this contradicts the fixed positive
distance from $Q$ to $G(S(0,s))$.  The same threshold works for every
$y\in Q$.  For empty $Q$ take any radii for which the second inclusion
holds.
\end{proof}

Choose a compact exhaustion $J_n$ of the open set $I$, cofinal for its
compact subsets.  Starting with $\mathcal D_0=\varnothing$, apply
Lemma~\ref{finish:capture} recursively to $\mathcal D_n\cup J_n$.
Choose an original stage $q_n=v_{m_n}$ and radii $0<s_n<r_n<1$ so that
\[
 \mathcal K_n=q_n(\overline B(0,s_n)),\qquad
 \mathcal D_{n+1}=q_n(\overline B(0,r_n))
\]
satisfy
\begin{equation}\label{finish:rooms}
 \mathcal D_n\cup J_n\subset\operatorname{Int}\mathcal K_n
 \subset\mathcal K_n\subset\operatorname{Int}\mathcal D_{n+1}
 \subset\mathcal D_{n+1}\subset I.
\end{equation}
The core and support sequences are increasing, and every compact subset
of $I$ lies in the interior of some core.  All these regions and support
charts are chosen before the following fast subsequence.

For each $n$ choose $\alpha_n>0$ with
\begin{equation}\label{finish:buffer}
 \{y:\operatorname{dist}(y,\mathcal D_n)<2\alpha_n\}
       \subset\mathcal K_n,
 \qquad 2\alpha_n\le2^{-n}.
\end{equation}
The first condition is vacuous for $n=0$.  Compactness of
$\mathcal D_n$ inside the core supplies such a buffer for all other
$n$.  Lemma~\ref{finish:localizer-modulus} supplies
$0<\delta_n\le\alpha_n$ such that a correction of global displacement
less than $\delta_n$, localized in the chart $(q_n,s_n,r_n)$, has
displacement less than $\alpha_n$.

Choose strictly increasing indices $t_n$ and set $u_n=v_{t_n}$ so that
\begin{equation}\label{finish:fast-sequence}
 \sup_x\|u_{n+1}(x)-u_n(x)\|<\delta_n,
 \qquad u_n(S)\cap\mathcal D_n=\varnothing.
\end{equation}
Here is the precise selection order.  For each $n$, uniform convergence
gives an eventual threshold for error $\delta_n/3$, and also for avoiding
the compact set $\mathcal D_n$ on $S$, since
$G(S)\cap\mathcal D_n=\varnothing$.  Take $t_n$ above that threshold
and larger than $t_{n-1}$.  Both $t_n,t_{n+1}$ then exceed the threshold
for $\delta_n/3$, proving the first inequality in
\eqref{finish:fast-sequence} as well.

\subsection{The buffered estimate and permanent fixing}

Define the raw corrections $w_n=u_nu_{n+1}^{-1}$ and localize them in the
fixed charts to obtain $L_n$.  Then
\begin{gather}
 \sup_y\|L_n(y)-y\|<\alpha_n,\qquad
 L_n=\operatorname{id}\text{ on }E\setminus\mathcal D_{n+1},
 \label{finish:localized-bounds}\\
 u_n(x),u_{n+1}(x)\in\mathcal K_n
 \quad\Longrightarrow\quad L_n(u_{n+1}(x))=u_n(x).
 \label{finish:core-equality}
\end{gather}
The raw displacement is less than $\delta_n$ because
$\|w_n(u_{n+1}(x))-u_{n+1}(x)\|=\|u_n(x)-u_{n+1}(x)\|$.
Set
\[
 A_0=\operatorname{id},\qquad A_{n+1}=A_nL_n,\qquad k_n=A_nu_n.
\]
These are ambient homeomorphisms.  The nesting in
\eqref{finish:rooms} makes $A_n$ the identity outside $\mathcal D_n$.
Each $L_n$ preserves $I$ setwise, since its support is contained in the
compact subset $\mathcal D_{n+1}$ of $I$; hence $A_n(I)=I$.

For any $x$ put $a=u_n(x)$, $b=u_{n+1}(x)$ and $c=L_n(b)$.
Then $\|a-b\|<\alpha_n$, $\|c-b\|<\alpha_n$, and
$\|c-a\|<2\alpha_n$.  If $a\in\mathcal D_n$, the buffer puts both
$a,b$ in $\mathcal K_n$, so \eqref{finish:core-equality} gives $c=a$.
If $c\in\mathcal D_n$, the same buffer, applied to the distances from
$a,b$ to $c$, again puts $a,b$ in $\mathcal K_n$ and gives $c=a$.
In the remaining case $a,c\notin\mathcal D_n$, where $A_n$ is the
identity.  Consequently, in every case,
\begin{equation}\label{finish:geometric-step}
 \|k_{n+1}(x)-k_n(x)\|
 =\|A_n(c)-A_n(a)\|\le2^{-n}.
\end{equation}
No modulus of the accumulated map $A_n$ is used in this estimate.

The summable global bound makes $k_n$ converge uniformly on $E$ to a
continuous map $h$, with tail bound $2^{1-n}$.  On the source sphere,
\eqref{finish:fast-sequence} and the support statement give
\begin{equation}\label{finish:sphere-agreement}
 k_n|_S=u_n|_S,\qquad h|_S=G|_S.
\end{equation}

\begin{proposition}[Permanent fixing on every compact interior set]
\label{finish:permanent}
For every compact $Q\subset U$, there exists $N$ such that
\begin{equation}\label{finish:permanent-equality}
 h|_Q=k_N|_Q=k_n|_Q\qquad(n\ge N),\qquad h(Q)\subset I.
\end{equation}
\end{proposition}
\begin{proof}
The compact set $G(Q)\subset I$ lies in
$\operatorname{Int}\mathcal K_j$ for some $j$.  Uniform convergence
of $u_n$ gives $N\ge j$ such that $u_n(Q)$ and $u_{n+1}(Q)$ lie in
$\mathcal K_j\subset\mathcal K_n$ whenever $n\ge N$.
Equation~\eqref{finish:core-equality} then gives
$k_{n+1}|_Q=k_n|_Q$.  Passing to the uniform limit proves permanent
equality.  Also $u_N(Q)\subset\mathcal K_N\subset I$ and $A_N(I)=I$,
so $h(Q)\subset I$.
\end{proof}

\subsection{The short closed-ball endpoint}

\begin{lemma}[The sphere fixes the closed-ball image]\label{lem:sphere}
If an ambient homeomorphism $q$ satisfies $q(S)\subset S$, then
$q(\overline U)\subset\overline U$.  Consequently two ambient
homeomorphisms agreeing on $S$ have the same image of $\overline U$.
\end{lemma}
\begin{proof}
Suppose $x\in U$ and $\|q(x)\|>1$.  By compactness choose $T>1$ with
$Tq(x)\notin q(\overline U)$.  The radial segment from $q(x)$ to
$Tq(x)$ lies outside $\overline U$.  The norm of its continuous inverse
image under $q$ begins below one and ends above one, so equals one
somewhere.  That point of the segment would belong to $q(S)\subset S$,
a contradiction.  Points of $S$ already satisfy the required inclusion.
For two maps $f,g$ agreeing on $S$, apply the first assertion to
$g^{-1}f$ and its inverse.
\end{proof}

\begin{lemma}[Compact stage-image equality passes to the limit]
\label{lem:image-limit}
Let $C$ be compact.  If $a_n,b_n$ converge uniformly on $C$ to continuous
maps $a,b$ into a metric space, and $a_n(C)=b_n(C)$ for every $n$, then
$a(C)=b(C)$.
\end{lemma}
\begin{proof}
For $x\in C$, choose a stage with both errors below $\varepsilon/2$,
and choose $z\in C$ with $b_n(z)=a_n(x)$.  Then
$d(a(x),b(z))<\varepsilon$.  The compact set $b(C)$ is closed, giving
$a(x)\in b(C)$.  Reverse the two roles for the other inclusion.
\end{proof}

\begin{theorem}[The localization endpoint]\label{finish:terminal}
Let $E$ be a finite-dimensional normed space, let
$U=\{x:\|x\|<1\}$, and let $S=\partial U$.
Let $v_n:E\to E$ be ambient homeomorphisms, each of bounded
displacement, which converge uniformly on $E$ to a map $G$.
Suppose $G|_S$ is injective and
$G(U)\cap G(S)=\varnothing$.
Then the construction above gives a continuous global map $h$ whose
restriction
\[
                 h|_{\overline U}:\overline U\longrightarrow
                         G(\overline U)
\]
is a homeomorphism, with $h|_S=G|_S$ and $h(U)=G(U)$.
For every compact $Q\subset U$, the restriction $h|_Q$ equals the
restriction of one common late ambient stage of the localized sequence.
\end{theorem}
\begin{proof}
Equation~\eqref{finish:sphere-agreement} gives exact sphere agreement
between the two ambient stage sequences.  Lemma~\ref{lem:sphere}
therefore gives $k_n(\overline U)=u_n(\overline U)$ at every stage.
Lemma~\ref{lem:image-limit} gives
\begin{equation}\label{finish:terminal-image}
 h(\overline U)=G(\overline U).
\end{equation}
Two interior points with the same $h$-image lie in one compact two-point
set, on which Proposition~\ref{finish:permanent} makes $h$ equal to one
common late ambient homeomorphism $k_N$.  They are equal.  Boundary
points are separated by $G|_S$, and mixed pairs are separated because
$h(U)\subset I=G(U)$ is disjoint from $G(S)$.
Thus the restriction is a continuous bijection from a compact space to a
Hausdorff space, hence a homeomorphism.  Finally
\eqref{finish:terminal-image}, sphere agreement, and the same separation
give $h(U)=G(U)$.  No open-and-closed surjectivity argument for $h(U)$
is needed.
\end{proof}

\section{The original central Rauzy tile is a closed three-ball}
\label{finish:main-section}

\begin{theorem}[The original tetranacci closed-ball theorem]
\label{finish:main}
For the substitution $1\mapsto12$, $2\mapsto13$, $3\mapsto14$,
$4\mapsto1$, the original central Rauzy tile $K$ of
\eqref{eq:original} is homeomorphic to the standard closed Euclidean
three-ball.
\end{theorem}
\begin{proof}
The adaptive construction starts at precisely
$B=H^4D_4(3,0)$ and proves
\[
 F(B)=K_3,\qquad F|_{\partial B}\text{ injective},\qquad
 F(\operatorname{Int}B)\cap F(\partial B)=\varnothing.
\]
Let $p$ be the explicit global bi-Lipschitz chart of
Lemma~\ref{depth:base-four-chart} from the maximum-norm unit cube onto
$B$.  Conjugate the ambient stages by $p$:
\[
 \widetilde f_n=p^{-1}f_np,\qquad \widetilde F=p^{-1}Fp.
\]
Since $p^{-1}$ is Lipschitz, global uniform convergence and bounded
displacement are preserved.  The chart sends the cube's interior and
sphere exactly to those of $B$, so the separation and injectivity
conditions are preserved as well.  Apply Theorem~\ref{finish:terminal}
to obtain a homeomorphism
\[
 \widetilde h:\overline{\mathbb B}_\infty
       \longrightarrow p^{-1}(K_3).
\]

The radial map
\[
 R(0)=0,\qquad
 R(x)=\frac{\|x\|_2}{\|x\|_\infty}x\quad(x\ne0)
\]
sends the standard closed Euclidean ball homeomorphically onto the
maximum-norm cube.  Its inverse at nonzero $y$ is
$\|y\|_\infty y/\|y\|_2$, and both maps are continuous at the origin.
Finally put $a_3=v+Hv+H^2v$.  The seven-edge identity gives the exact
affine relation $K_3=a_3+H^4K$, with invertible $H$.
Thus
\begin{equation}\label{finish:final-map}
 \boxed{\quad
 x\longmapsto H^{-4}\bigl(p(\widetilde h(R(x)))-a_3\bigr)
 :\overline{\mathbb B}_2\longrightarrow K
 \quad}
\end{equation}
is a homeomorphism.
Denote the homeomorphism in \eqref{finish:final-map} by $\mathcal H$.
Its inverse is
\begin{equation}\label{finish:final-inverse}
 \mathcal H^{-1}(y)
 =R^{-1}\!\left(
   \widetilde h^{-1}\!\left(p^{-1}(a_3+H^4y)\right)
            \right),\qquad y\in K.
\end{equation}
Indeed $a_3+H^4y\in K_3$, so every inverse factor has its stated
domain.  This explicitly returns from the colour-three target to the
original prefix-closure central tile; it adds no assertion about an
ambient straightening of that tile.

The target of $\mathcal H$ is the original prefix-closure central
tile fixed in \eqref{eq:original}; the intermediate colour-three tile
was returned by its explicit affine inverse.  All inputs used in this
construction have been proved from the seven rules, the printed finite
local models, and the stated topological lemmas.
\end{proof}

\begin{corollary}[Durand--Messaoudi boundary]
\label{finish:dm-boundary}
The tile $\mathcal E_{1,1,1}$ of Durand and Messaoudi~\cite{DM} is
homeomorphic to the closed three-ball, and its boundary in
$\mathbb R\times\mathbb C$ is homeomorphic to $S^2$.
\end{corollary}
\begin{proof}
Let $r<0$ and $z\notin\mathbb R$ be the real and one of the nonreal
contracting conjugates of $\beta$, respectively. For either
$\lambda=r,z$, the row
\[
 L_\lambda=(1,\lambda-1,\lambda^2-\lambda-1,
                  \lambda^3-\lambda^2-\lambda-1)
\]
satisfies $L_\lambda M=\lambda L_\lambda$ and $L_\lambda e_0=1$.
It vanishes on the Perron line, so $L_\lambda P=L_\lambda$.
The real-linear map $x\mapsto(L_r x,L_z x)$ is an isomorphism
$E\to\mathbb R\times\mathbb C$: vanishing in both coordinates on
a real vector also gives vanishing at $\bar z$, hence places the
vector in the Perron line, which meets $E$ only at zero.

The address formula in Section~\ref{sec:original} therefore sends $K$
to the binary expansions in the two contracting conjugates with no
four consecutive ones. More explicitly, the invertible real-linear map
\[
 \mathcal L:E\longrightarrow\mathbb R\times\mathbb C,
 \qquad \mathcal L(x)=(r^4L_rx,z^4L_zx)
\]
satisfies $\mathcal L(K)=\mathcal E_{1,1,1}$: in the definition of
Durand and Messaoudi~\cite[pp.~473--475]{DM}, the admissible exponents
start at four. Their lexicographic digit condition is exactly avoidance
of $1111$ in this case.

Let $h=\mathcal L\circ\mathcal H$ be the resulting homeomorphism
of the standard closed three-ball onto this tile. Invariance of
domain~\cite[Theorem~2B.3]{Hatcher}, applied first to $h$ on the
open ball, gives $h(\mathbb B_2)\subset\operatorname{Int}\mathcal E_{1,1,1}$.
Apply it also to $h^{-1}$ on the ambient-open set
$\operatorname{Int}\mathcal E_{1,1,1}$, viewing that inverse as a map
into $\mathbb R^3$. Its image is open in $\mathbb R^3$ and lies in
the closed ball, hence is contained in the open ball. Therefore
\[
 h(\mathbb B_2)=\operatorname{Int}\mathcal E_{1,1,1}.
\]
The closed ball and $\mathcal E_{1,1,1}$ are compact and therefore
closed in their ambient spaces. Taking complements of their interiors
within these closed sets gives
$h(S^2)=\partial\mathcal E_{1,1,1}$.
No ambient straightening is asserted.
\end{proof}

\clearpage
\appendix

\section{Real contacts and the finite corner model}\label{app:reflection}

\subsection{Four symbolic prototypes and one height cap}\label{sec:prototypes}

For $0\le k\le3$, write
\[
L_k(a)=\{a+\varepsilon:\varepsilon\in\{0,1\}^4,
\text{ some }\varepsilon_j=0\text{ with }j\le k\}.
\]
Three direct applications of \eqref{eq:edges} give
\begin{equation}\label{eq:prototypes}
\begin{aligned}
V_0&=L_3(0)\cup L_2(e_3)\cup L_3(e_2-e_3)\cup L_1(e_2),\\
V_1&=L_3(a_1)\cup L_2(a_1+e_3),&a_1&=(0,1,-1,0),\\
V_2&=L_3(a_2),&a_2&=(0,1,0,-1),\\
V_3&=L_0(a_3),&a_3&=(0,1,0,0).
\end{aligned}
\end{equation}
For example, the second descendants of colour zero are all four colours at
$0$ and colours $0,1,2$ at $e_3$. Their next descendants give the first line,
using $Ne_3=e_2-e_3$. The other lines follow their unique initial colour
chains. These four identities are the entire finite prototype input.

Let $B_i=[\ell^i,u^i]\cap\Z^4$, with coordinate bounds
\begin{center}
\begin{tabular}{c cc}
\toprule
$i$&$\ell^i$&$u^i$\\\midrule
0&$(0,0,0,-1)$&$(1,1,2,2)$\\
1&$(0,1,-1,0)$&$(1,2,0,2)$\\
2&$(0,1,0,-1)$&$(1,2,1,0)$\\
3&$(0,1,0,0)$&$(0,2,1,1)$\\\bottomrule
\end{tabular}
\end{center}
Define the relaxed integer sets
\begin{equation}\label{eq:relaxed}
R_0=B_0\cap\{0\le x_2+x_3\le3\},\qquad R_i=B_i\quad(i=1,2,3).
\end{equation}

\begin{lemma}[The common height cap]\label{lem:cap}
For every colour,
\[
V_i=R_i\cap\{\eta(x)<W\},\qquad R_i\cap\{x_0=0\}\subset V_i.
\]
\end{lemma}
\begin{proof}
For colour three, \eqref{eq:prototypes} gives the whole box, whose maximum
height is $2\omega_1+\omega_2+b=W-b^4<W$.

For colour two the only excluded cube corner has height $W+b^2+b^3$.
Every other corner loses at least the smallest weight $b$, and
$b-b^2-b^3=b^4+b^5>0$.

For colour one write $x=a_1+\varepsilon$, where the first three increments
are zero or one and the last is $0,1,2$. Exactly the points
$(1,1,1,1)$ and $(1,1,1,2)$ in these increment coordinates are absent.
Their heights are $W+b^3$ and $W+b^3+b$. Every included point loses at
least $\omega_2=b+b^2$ from the latter height: it either loses one of the
first three coordinates or loses $2b>\omega_2$ in the last. Its height is
therefore at most $W+b^3-b^2<W$.

For colour zero, if $x_0=0$ or $x_1=0$, the four terms in
\eqref{eq:prototypes} cover exactly the strip rows
\[
\begin{array}{c|ccc}
x_2&0&1&2\\\hline
x_3&\{0,1,2\}&\{-1,0,1,2\}&\{-1,0,1\}.
\end{array}
\]
The respective maximum heights on those two slices are
$\omega_1+2\omega_2+b<W$ and $1+2\omega_2+b=W-b^3<W$.
If $x_0=x_1=1$, the cap becomes
$(1+b)x_2+x_3<2+b$. In the three displayed rows it retains, respectively,
$\{0,1,2\}$, $\{-1,0\}$, and $\{-1\}$. Those are exactly the remaining
corners in \eqref{eq:prototypes}. The claimed lower facet is included in
all four descriptions.
\end{proof}

\begin{lemma}[A corner transfers its height bound]\label{lem:transfer}
Let $\F$ be a finite family at a common height, and set $r=N^3q$ for each
member. If $w\in r+V_i$ for one member, then
$\eta(w-r')<W$ for every member $(i',q')$.
\end{lemma}
\begin{proof}
The identities $b\omega_0=b\le\omega_j$ and
$b(\omega_i+1)=\omega_{i-1}$ for $i>0$ show that a legal edge changes
the common layer parameter from $t$ to $bt$. Thus a third descendant
$(j,a)$ satisfies $0\le b^3t+\eta(a)<\omega_j$.
For any of its corners $w=a+\varepsilon$, with $\varepsilon_j=0$, we get
\[
b^3t+\eta(w)<\omega_j+\sum_{k\ne j}\omega_k=W.
\]
For any other root, $b^3t+\eta(r')=b^3(t+\eta(q'))\ge0$.
Subtracting this nonnegative number proves the assertion.
\end{proof}

\begin{theorem}[A single extremal coordinate removes all caps]\label{thm:relaxation}
For every nonempty finite family at a common height,
\[
\bigcap_{(i,q)\in\F}(N^3q+V_i)\ne\varnothing
\quad\Longleftrightarrow\quad
\bigcap_{(i,q)\in\F}(N^3q+R_i)\ne\varnothing.
\]
Given an integer point in the intersection on the right, replacing its first
coordinate by $\max_{\F}(N^3q)_0$ produces a common corner on the left.
\end{theorem}
\begin{proof}
Only the reverse implication needs proof. Every first-coordinate lower bound
is $r_0$, and the strip involves only coordinates two and three. Lowering the
first coordinate to its greatest lower bound preserves every relaxed set.
For a member attaining that bound the new local first coordinate is zero;
Lemma~\ref{lem:cap} makes the point a corner of that member.
Lemma~\ref{lem:transfer} now supplies the cap for every other member, and
Lemma~\ref{lem:cap} finishes the proof.
\end{proof}

\subsection{One corner formula and a three-member Helly theorem}\label{sec:helly}

For a family as above, define
\[
L_k=\max_{\F}(r_k+\ell^i_k),\quad
U_k=\min_{\F}(r_k+u^i_k)\quad(0\le k\le3).
\]
If a colour-zero member occurs, also define
\[
R=\max_{(0,q)\in\F}(r_2+r_3),\qquad
S=\min_{(0,q)\in\F}(r_2+r_3+3).
\]
There is a common relaxed integer point exactly when
\begin{equation}\label{eq:feasible}
L_k\le U_k\ (0\le k\le3),\qquad
R\le S,\qquad L_2+L_3\le S,\qquad R\le U_2+U_3.
\end{equation}
With no colour-zero member the last three inequalities are omitted.
Indeed set $T=\max(L_2+L_3,R)$ (or $T=L_2+L_3$ if there is no strip).
Then the uniform witness is
\begin{equation}\label{eq:witness}
\boxed{\quad
w=\bigl(L_0,L_1,\max(L_2,T-U_3),\ T-\max(L_2,T-U_3)\bigr).
\quad}
\end{equation}
The inequalities give $L_2\le w_2\le U_2$,
$L_3\le w_3\le U_3$ and $R\le w_2+w_3\le S$.
Conversely, a common point implies every inequality in \eqref{eq:feasible}.
Theorem~\ref{thm:relaxation} makes \eqref{eq:witness} an actual macro corner.

There are only three possible forms of this witness. For each colour-zero
member, $L_2\ge r_2$ and $L_3\ge r_3-1$, so $R\le L_2+L_3+1$.
Consequently
\begin{equation}\label{eq:three-witnesses}
w=\begin{cases}
L,&R\le L_2+L_3,\\
L+e_3,&R=L_2+L_3+1\text{ and }L_3<U_3,\\
L+e_2,&R=L_2+L_3+1\text{ and }L_3=U_3.
\end{cases}
\end{equation}
In the last case feasibility forces $L_2<U_2$. The first case also applies
when no strip is present. Thus no list of positive contact families is needed.

\begin{corollary}[No higher minimal obstruction]\label{cor:helly}
For a finite family at a common height, if every subfamily of at most three
members has a common third-macro corner, then the whole family does.
\end{corollary}
\begin{proof}
A failed coordinate inequality $L_k\le U_k$ has two supporting members.
A failed $R\le S$ has two colour-zero supporting members.
A failed $L_2+L_3\le S$ is supported by a member attaining each of $L_2,L_3,S$.
A failed $R\le U_2+U_3$ is supported by a member attaining each of $R,U_2,U_3$.
Every failure therefore occurs already in at most three members.
Theorem~\ref{thm:relaxation} applies to each subfamily.
\end{proof}

\subsection{Why the only bad triangles are \texorpdfstring{$\Astar$ and $\Bstar$}{A* and B*}}\label{sec:classification}

Write $\delta_i=b^3\omega_i$. In the macro translation coordinates $r=N^3q$,
compatibility with a colour-zero root at the origin implies
\begin{equation}\label{eq:small-height}
-\delta_0<\eta(r)<\delta_i.
\end{equation}
We first classify a lower-strip failure, and then derive the upper one by
duality. Repeated colours are allowed throughout; identical placements can
simply be deleted.

\begin{lemma}[Two lower extremal bounds are rigid]\label{lem:rigidity}
Assume $R_0\cap(r+R_i)\ne\varnothing$ and \eqref{eq:small-height}.
\begin{enumerate}
\item If $r_2+u^i_2=0$ and $r_3+\ell^i_3\le-1$, then
$i=1$ and $r=(1,0,0,-2)$.
\item If $r_3+u^i_3=-1$ and $r_2+\ell^i_2\le0$, then
$i=3$ and $r=(1,0,0,-2)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Intersection of the first two coordinate intervals forces $r_0\le1$ and
$r_1\le1-\ell^i_1$. Their maximal pair is $(1,1)$ for $i=0$ and $(1,0)$
otherwise. Any other integral pair loses at least $\omega_1$ in height.

In the first assertion, an intersection point has $x_2=0$; the strip of
$R_0$ forces $x_3\ge0$. In the second it has $x_3=-1$; that strip forces
$x_2\ge1$. Consequently the forced intervals are, respectively,
\[
r_2=-u^i_2,\quad -u^i_3\le r_3\le-1-\ell^i_3;
\qquad
r_3=-1-u^i_3,\quad 1-u^i_2\le r_2\le-\ell^i_2.
\]
Substituting the four prototype intervals gives exactly the
following short list. When $i=0$, also use its translated strip; that reduces
the first list to $r_3\in\{-1,0\}$ and the second to $r_2=0$.
Here $h$ is the height at the maximal first-coordinate pair.
\begin{center}\small
\begin{tabular}{cccrl}
\toprule
Bound & $i$ & $(r_2,r_3)$ & $h$ & Position of $h$\\\midrule
$U_2=0$&0&$(-2,-1)$&$2b^3+b^4-b$&$< -\delta_0$\\
&0&$(-2,0)$&$2b^3+b^4$&$>\delta_0$\\
&1&$(0,-2)$&$-b^5$&inside $(-\delta_0,\delta_1)$\\
&1&$(0,-1)$&$1-b$&$>\delta_1$\\
&2&$(-1,0)$&$1-\omega_2$&$>\delta_2$\\
&3&$(-1,-1)$&$-b^2-b^5$&$< -\delta_0$\\\midrule
$U_3=-1$&0&$(0,-3)$&$b^2+b^3-b^5$&$>\delta_0$\\
&1&$(1,-3)$&$b^2-b^5$&$>\delta_1$\\
&2&$(0,-1)$&$1-b$&$>\delta_2$\\
&3&$(0,-2)$&$-b^5$&inside $(-\delta_0,\delta_3)$\\\bottomrule
\end{tabular}
\end{center}
All entries satisfy $h\le1-b$. Hence every nonmaximal first-coordinate pair
has height at most
\[
1-b-\omega_1=-b^5-b^2-b^3<-\delta_0.
\]
The positions in the last column follow directly from
$\delta_1=b^2-b^3$, $\delta_2=b^4+b^5$, $\delta_3=b^4$ and
\eqref{eq:b-identities}. For example,
\[
2b^3+b^4-b=-b^3-b^5(1-b^2),\quad
1-\omega_2-\delta_2=b^3-b^5,\quad
b^2-b^5-\delta_1=b^3-b^5.
\]
Only the two indicated rows survive, and in both the first-coordinate pair
must be maximal. This proves the lemma using just four colour cases and
their forced endpoints.
\end{proof}

\begin{lemma}[Central duality of intersection patterns]\label{lem:duality}
Suppose a common-height family contains $(0,r=0)$. Let
$c_i=\ell^i+u^i$. Replacing each $(i,r)$ by
\[
(i,r'),\qquad r'=c_0-c_i-r
\]
preserves common-height feasibility and all nonempty corner-intersection
patterns. It exchanges an upper-strip failure for a lower-strip failure.
\end{lemma}
\begin{proof}
Each $R_i$ is centrally symmetric about $c_i/2$, including $R_0$, whose
diagonal interval is $[0,3]$. Thus $x\mapsto c_0-x$ sends $r+R_i$ exactly
onto $r'+R_i$. The four explicit centres are
\[
c_0=(1,1,2,1),\ c_1=(1,3,-1,2),\
c_2=(1,3,1,-1),\ c_3=(0,3,1,1).
\]
Their heights satisfy the common identity
\[
\eta(c_i)=W+\omega_1-\delta_i.
\]
Choose a strict common scaled layer $\tau$ so that
$0<\tau+\eta(r)<\delta_i$ for all members; in particular
$0<\tau<\delta_0$. Then $\tau'=\delta_0-\tau$ satisfies
\[
\tau'+\eta(r')=\delta_i-(\tau+\eta(r))\in(0,\delta_i).
\]
Every $r'$ is integral and corresponds to a root $q'=M^3r'$.
Theorem~\ref{thm:relaxation} transfers the relaxed-set intersection equivalence
to corners for every subfamily. No assertion that $V_i$ itself is centrally
symmetric is required. In the last two coordinates the reflection changes
$R$ and $S$ into $R'=3-S$ and $S'=3-R$, while
$U'_2+U'_3=3-(L_2+L_3)$. Thus $L_2+L_3>S$ becomes
$R'>U'_2+U'_3$. For a distinguished upper-strip supporter normalized to
zero, this is $U'_2+U'_3<0$.
\end{proof}

\begin{theorem}[Complete obstruction classification]\label{thm:classification}
Let $\F$ be any nonempty finite family whose members are pairwise candidate
adjacent. It has no common third-macro corner if and only if it contains,
up to a common integral root translation, one of
\begin{align*}
\Astar&=\{(1,0),(3,0),(0,(0,0,1,-1))\},\\
\Bstar&=\{(3,0),(1,(0,1,0,-1)),(0,(1,0,-1,0))\}.
\end{align*}
Otherwise \eqref{eq:witness} is a common corner.
\end{theorem}
\begin{proof}
The height intervals have a common point by Definition~\ref{def:height} and
its subsequent interval argument. Replace corners by relaxed sets using
Theorem~\ref{thm:relaxation}. Pairwise intersection rules out failed coordinate
inequalities and $R>S$. If there is no common point, one of the two remaining
inequalities in \eqref{eq:feasible} fails.

For a lower failure, select a colour-zero member attaining $R$ and translate
its macro root to zero. Now $R=0$ and $U_2+U_3<0$. Pairwise intersection with
$R_0$ gives $U_2\ge0$, $U_3\ge-1$; integrality forces $U_2=0$, $U_3=-1$.
Choose a member $X$ attaining $U_2$ and a member $Y$ attaining $U_3$.
Their pairwise intersection implies that the lower third-coordinate bound of
$X$ is at most $-1$, and the lower second-coordinate bound of $Y$ is at most
$0$. Lemma~\ref{lem:rigidity} therefore forces
\[
\{(0,0),(1,s),(3,s)\},\qquad s=(1,0,0,-2),
\label{eq:A-normal}
\]
in macro translation coordinates. These are three distinct members.

For an upper failure, select the colour-zero member attaining $S$ and
normalize it to zero. Then $S=3$ and $L_2+L_3>3$. Apply
Lemma~\ref{lem:duality} to reduce to the lower case. Reflecting
\eqref{eq:A-normal} back gives
\[
\{(0,0),(1,(-1,-2,3,1)),(3,(0,-2,1,2))\}.
\label{eq:B-normal}
\]
Since
\[
M^3r=(4r_0+4r_1+3r_2+2r_3,\
2r_0+2r_1+2r_2+r_3,\ r_0+r_1+r_2+r_3,\ r_0),
\]
\eqref{eq:A-normal} and \eqref{eq:B-normal} are precisely the stated root
triples after common translations.

Conversely, in \eqref{eq:A-normal} all three boxes force $x_2=0,x_3=-1$,
violating the colour-zero strip. Its pairs intersect at
$(1,1,0,0)$, $(1,1,1,-1)$, and $(1,1,0,-1)$, respectively.
A common scaled height exists because $\eta(s)=-b^5$:
take $\tau=b^5+\varepsilon$ with
$0<\varepsilon<\min(\delta_3,\delta_0-b^5)$.
Thus Theorem~\ref{thm:relaxation} verifies all pairwise corner intersections
and the empty triple intersection. Duality gives the same facts for
\eqref{eq:B-normal}. Any larger family containing either triple has empty
common intersection. The witness formula covers all remaining cases.
\end{proof}

\subsection{Actual pair contacts: five supports and integer rounding}\label{sec:pair}

We now prove the bridge from original infinite attractors to the finite corner
model. The proof bounds a single scalar series; it does not classify integer
carries or inspect a finite-state elimination rank.

Let $\mu=\omega v_+$ and define the true stable projection
\[
Q=I-v_+\omega/\mu.
\]
It commutes with $M$. Since $QP=Q$ and $PQ=P$, the restrictions of $Q$ and
$P$ give inverse linear isomorphisms between $E$ and $\ker\eta$.
Thus $Z_i=QK_i$ is just the original coloured tile in another linear chart.
Every $z\in Z_i$ has the expansion
\begin{equation}\label{eq:stable-coding}
z=\sum_{n\ge0}d_nM^nQe_0,\qquad
d_0=\cdots=d_{i-1}=1,\quad d_i=0.
\end{equation}
Its tail is admissible, but the estimates below permit \emph{every} binary
tail following the specified initial word. No tail-language enumeration is used.

\subsubsection{One scalar absolute sum}

Put
\[
\alpha=\frac b\mu=\frac1{1+b^2+2b^3+3b^4},\qquad
\kappa_k=\alpha b^k,\qquad h_n=e_0^TM^nQe_0\quad(n\in\Z).
\]
For $n\ge0$,
\begin{equation}\label{eq:scalar-sequence}
h_n=T_n-\alpha b^{-n},\quad
(T_0,T_1,T_2,T_3)=(1,1,2,4),\quad
T_{n+4}=T_{n+3}+T_{n+2}+T_{n+1}+T_n.
\end{equation}
The needed negative terms are
\begin{equation}\label{eq:negative-terms}
(h_{-6},h_{-5},h_{-4},h_{-3},h_{-2},h_{-1})
=(-\kappa_6,-1-\kappa_5,1-\kappa_4,-\kappa_3,-\kappa_2,-\kappa_1).
\end{equation}
They follow by applying $N$ successively to $e_0$.

\begin{lemma}[An explicit scalar bound]\label{lem:absolute-sum}
The series $A=\sum_{n\ge0}|h_n|$ satisfies $A<1324/1000<4/3$.
\end{lemma}
\begin{proof}
All finite scalar inequalities needed in the proof are displayed here.
\begin{center}\small
\begin{tabular}{rrc@{\qquad}rrc}
\toprule
$n$&$T_n$&interval for $1000h_n$&$n$&$T_n$&interval for $1000h_n$\\\midrule
0&1&$(433,434)$&10&401&$(-18,-17)$\\
1&1&$(-92,-91)$&11&773&$(14,15)$\\
2&2&$(-105,-104)$&12&1490&$(22,23)$\\
3&4&$(-57,-56)$&13&2872&$(-24,-23)$\\
4&8&$(181,182)$&14&5536&$(-4,-3)$\\
5&15&$(-71,-70)$&15&10671&$(10,11)$\\
6&29&$(-49,-48)$&16&20569&$(5,6)$\\
7&56&$(6,7)$&17&39648&$(-12,-11)$\\
8&108&$(68,69)$&18&76424&$(0,1)$\\
9&208&$(-44,-43)$&&&\\\bottomrule
\end{tabular}
\end{center}
For an explicit rational verification, use
\begin{equation}\label{eq:root-bracket}
\frac{518790063675}{10^{12}}<b<\frac{518790063676}{10^{12}}.
\end{equation}
The polynomial $x+x^2+x^3+x^4-1$ is strictly increasing on the positive
axis and has opposite signs at these endpoints. The expression
$T_n-\alpha(b)b^{-n}$ is increasing in $b$: both positive factors
$\alpha(b)$ and $b^{-n}$ are nonincreasing, the first strictly decreasing.
Substituting the two displayed rational endpoints in
\eqref{eq:scalar-sequence} proves every interval by rational arithmetic.
The integer recurrence in that equation supplies the middle columns.

To control the infinite tail, dividing the characteristic polynomial by
$X-b^{-1}$ gives
\[
h_{n+3}=-\omega_1h_{n+2}-\omega_2h_{n+1}-bh_n.
\]
For $z_n=(h_n,h_{n+1},h_{n+2})^T$ let
\[
\mathsf C=\begin{pmatrix}0&1&0\\0&0&1\\-b&-\omega_2&-\omega_1\end{pmatrix}.
\]
Four matrix multiplications, reduced using \eqref{eq:b-identities}, give
the following entrywise absolute value:
\begin{equation}\label{eq:tail-matrix}
|\mathsf C^4|=
\begin{pmatrix}
1-b&1-b-b^2&b^4\\
b^5&2(1-b-b^2)&2b^4\\
2b^5&3b^5+2b^6&4b^4
\end{pmatrix}=\mathsf B.
\end{equation}
For the row vectors
\[
\mathbf w=(5,7,5),\qquad
\mathbf c=(1+b,1+b+b^2,1+b+b^2+b^3),
\]
one has $\mathbf w\mathsf B+\mathbf c<\mathbf w$ coordinatewise.
For a particularly short rational check, $0.51<b<0.52$ bounds the left
side above by
\[
(4.617,\ 6.927,\ 4.783)<(5,7,5).
\]
Use $1-b<0.49$, $1-b-b^2<0.2299$ and $b^k<0.52^k$ in
\eqref{eq:tail-matrix}; all displayed decimals are exact terminating rationals.
The four-term block beginning at $n$ has absolute sum at most
$\mathbf c|z_n|$, and $|z_{n+4}|\le\mathsf B|z_n|$. Therefore
\[
\sum_{r=0}^3|h_{n+r}|
\le\mathbf w|z_n|-\mathbf w|z_{n+4}|.
\]
Telescoping, and discarding the final nonnegative term, gives
\begin{equation}\label{eq:scalar-tail}
\sum_{n\ge N}|h_n|\le5|h_N|+7|h_{N+1}|+5|h_{N+2}|.
\end{equation}
The first sixteen terms in the table contribute less than $1205/1000$.
Using $N=16$ for the tail gives
\[
A<\frac{1205+5\cdot6+7\cdot12+5\cdot1}{1000}
=\frac{1324}{1000}<\frac43.
\]
This argument proves absolute convergence at the same time as the bound.
\end{proof}

\subsubsection{Uniform coordinate bounds from the initial word}

Let $P_- =\sum_{n\ge0}\min(h_n,0)$ and
$P_+ =\sum_{n\ge0}\max(h_n,0)$, so that $P_+-P_-=A$.
For $z\in Z_i$ and $0\le t<\omega_i$ define
\[
Y_k(z,t)=e_k^TN^3z-\kappa_{k+3}t\quad(0\le k\le3).
\]
Because $e_k^T=e_0^TN^k$, putting $s=k+3$ gives
\begin{equation}\label{eq:Y-series}
Y_k(z,t)=\sum_{n\ge0}d_nh_{n-s}-\kappa_st.
\end{equation}
Write $\ell_{ik},u_{ik}$ for the box endpoints in
Section~\ref{sec:prototypes}, and put $D_c=\alpha+\kappa_5+\kappa_6$.
We claim
\begin{equation}\label{eq:Y-coordinate-bounds}
\ell_{ik}+P_- -D_c\ \le Y_k(z,t)\le
u_{ik}+P_+-1+\kappa_4
\qquad(0\le i,k\le3).
\end{equation}

Give negative-index digits value zero. The integer part of the negative terms
in \eqref{eq:Y-series}, by \eqref{eq:negative-terms}, is
$I_s=d_{s-4}-d_{s-5}$. In coordinate order these four expressions are
\[
0,\qquad d_0,\qquad d_1-d_0,\qquad d_2-d_1.
\]
The four initial words $0,10,110,1110$ imply
$\ell_{ik}\le I_s\le u_{ik}-1$, except for the upper bound when
$(i,k)=(3,0)$, where $I_s=0$.
The rest of the negative terms is
$-\sum_{0\le n<s}\kappa_{s-n}d_n$. If $i<s$, the zero $d_i$ removes
$\kappa_{s-i}\ge \kappa_s\omega_i$, enough to pay the height term $\kappa_st$.
The total loss is at most
\[
\sum_{r=1}^s\kappa_r\le\sum_{r=1}^6\kappa_r=\alpha+\kappa_5+\kappa_6=D_c.
\]
The only case $i=s$ is $(3,0)$; its loss is at most
$\kappa_1+\kappa_2+\kappa_3+\kappa_3\omega_3=\alpha$.
The remaining tail lies in $[P_-,P_+]$, proving the lower bound and all
nonexceptional upper bounds in \eqref{eq:Y-coordinate-bounds}.
In the exception the zero $d_3$ removes $h_0=1-\alpha>0$, and the first
three ones contribute $-(\kappa_1+\kappa_2+\kappa_3)=-\alpha+\kappa_4$. The same upper bound
follows.

Thus a difference of two $Y_k$ values exceeds its integer support interval
by less than
\begin{equation}\label{eq:coordinate-excess}
\varepsilon_c=A+D_c-1+\kappa_4<1.
\end{equation}
Indeed \eqref{eq:root-bracket} gives $\alpha<0.57$, $b<0.52$, whence
\[
\alpha(1+b^4+b^5+b^6)
<0.57(1+0.52^4+0.52^5+0.52^6)<\frac{13}{20}.
\]
Together with $A<4/3$ this gives $\varepsilon_c<59/60$.
This single calculation handles every colour and all four coordinate directions.

\subsubsection{The one diagonal direction}

Let
\[
g_n=h_n+h_{n-1},\quad
G_- =\sum_{n\ge0}\min(g_n,0),\quad
G_+ =\sum_{n\ge0}\max(g_n,0),\quad A_g=G_+-G_-.
\]
Three sign cancellations sharpen the triangle bound: the pairs
$(h_{-1},h_0)$, $(h_0,h_1)$ and $(h_3,h_4)$ have opposite signs, and the
positive term is larger in absolute value in each pair. The displayed rational
bounds give $\kappa_1>0.29$, $-h_1>0.09$, $-h_3>0.055$.
Consequently
\begin{equation}\label{eq:diagonal-sum}
A_g\le2A-\kappa_1-2(-h_1)-2(-h_3)
<\frac83-0.29-0.18-0.11
=\frac{313}{150}<\frac{21}{10}.
\end{equation}
The true extrema of $x_2+x_3$ on the four relaxed sets are
\[
(\ell_{i\Sigma})_{i=0}^3=(0,-1,-1,0),\qquad
(u_{i\Sigma})_{i=0}^3=(3,2,1,2).
\]
For $Y_\Sigma=Y_2+Y_3$, the height coefficient is $\lambda=\kappa_5+\kappa_6$.
The first five digit coefficients are
\[
-1-\kappa_5-\kappa_6,\quad-\kappa_4-\kappa_5,\quad1-\kappa_3-\kappa_4,\quad
-\kappa_2-\kappa_3,\quad-\kappa_1-\kappa_2,
\]
followed by $g_0,g_1,\ldots$. Their integer part is $d_2-d_0$, and the
initial words imply
$\ell_{i\Sigma}\le d_2-d_0\le u_{i\Sigma}-2$.
Each of the five positive losses just subtracted is at least $\lambda$.
The prescribed zero therefore removes at least $\lambda\omega_i$, paying
the height term. The total loss is at most
\[
D_\Sigma=\kappa_1+2\kappa_2+2\kappa_3+2\kappa_4+2\kappa_5+\kappa_6
=\alpha(2-b+2b^5+b^6)<\frac9{10}.
\]
The last comparison is the explicit rational inequality
$0.57(2-0.518+2\cdot0.52^5+0.52^6)<0.9$.
We obtain
\begin{equation}\label{eq:Y-diagonal-bounds}
\ell_{i\Sigma}+G_- -D_\Sigma\le Y_\Sigma(z,t)
\le u_{i\Sigma}+G_+-2.
\end{equation}
The excess in a difference is therefore
\begin{equation}\label{eq:diagonal-excess}
\varepsilon_\Sigma=A_g+D_\Sigma-2
<\frac{21}{10}+\frac9{10}-2=1.
\end{equation}

\subsubsection{Five overlapping projections give an integer model point}

\begin{lemma}[Five projections suffice for a pair]\label{lem:five-projections}
For integral $r$, $R_i\cap(r+R_j)$ is nonempty if and only if its two sets
have overlapping projection intervals in each direction
$x_0,x_1,x_2,x_3,x_2+x_3$.
\end{lemma}
\begin{proof}
Only sufficiency needs proof. The first two coordinates are independent integer
intervals. In the last two coordinates each set is a rectangle restricted by
a diagonal interval; for the unrestricted rectangles use their true diagonal
extrema. Let the combined coordinate bounds be $L_2,L_3,U_2,U_3$ and the
combined diagonal bounds be $D,E$. Projection overlap gives
$L_k\le U_k$ and $D\le E$.

It also gives $L_2+L_3\le E$. Let polygon $A$ supply $E$. If both lower
coordinate bounds come from $A$, its nonemptiness proves this. If both come
from the other polygon $B$, their sum is at most its true minimum diagonal
value, which is at most $E$ by diagonal overlap. In the mixed case, say
$L_2$ comes from $A$ and $L_3$ from $B$, coordinate overlap gives
$L_3\le U_3^A$. Since the maximum third coordinate is actually attained
in $A$, $L_2+U_3^A\le E$. The other mixed case is the same.
Reversing lower and upper bounds proves $U_2+U_3\ge D$.

Choose an integer
\[
\max(L_2,D-U_3)\le x_2\le\min(U_2,E-L_3),
\]
and let $x_3=\max(L_3,D-x_2)$. The inequalities just proved make this interval
nonempty with integer endpoints, and make the chosen point satisfy both
coordinate bounds and both diagonal bounds.
\end{proof}

\begin{theorem}[Actual pair contact enters the corner model]\label{thm:binary}
For $q\in\Z^4$, if
\[
K_i\cap(Pq+K_j)\ne\varnothing,\qquad
-\omega_i<\eta(q)<\omega_j,
\]
then $V_i\cap(N^3q+V_j)\ne\varnothing$.
\end{theorem}
\begin{proof}
In the stable chart choose $z_i\in Z_i$, $z_j\in Z_j$ with
$z_i=Qq+z_j$. Choose $t$ satisfying
$0\le t<\omega_i$ and $0\le t+\eta(q)<\omega_j$.
Since $N^3v_+=b^3v_+$ and $b^3(v_+)_k/\mu=\kappa_{k+3}$,
\begin{equation}\label{eq:Y-exact-difference}
\boxed{\ Y_k(z_i,t)-Y_k(z_j,t+\eta(q))=(N^3q)_k.\ }
\end{equation}
Indeed the removed Perron component in $N^3Qq$ is exactly cancelled by the
height terms. The analogous diagonal identity is obtained by addition.

Every right side is an integer. Equations
\eqref{eq:Y-coordinate-bounds}--\eqref{eq:coordinate-excess} and
\eqref{eq:Y-diagonal-bounds}--\eqref{eq:diagonal-excess} therefore imply,
for each of the five directions $f$,
\[
\ell_{if}-u_{jf}\le f(N^3q)\le u_{if}-\ell_{jf}.
\]
For example, before using integrality the upper bound is strictly below
$u_{if}-\ell_{jf}+1$; no integer larger than $u_{if}-\ell_{jf}$ can satisfy
it. These inequalities are exactly the five projection overlaps.
Lemma~\ref{lem:five-projections} supplies a common relaxed integer point,
and Theorem~\ref{thm:relaxation} turns it into a common actual macro corner.
\end{proof}

\subsection{One substitution excludes the two real obstructions}\label{sec:reflection}

Set
\[
\alpha_*=(0,1,-1,-1),\qquad
\xi=(-1,-1,1,1),\qquad \gamma=(0,-1,0,1).
\]
If the three original targets in $\Astar$ had a common point, the seven
equations \eqref{eq:seven} would give, after applying $H^{-1}$ and subtracting
the common placement $e_3$, a common point of one of the four families
\[
\{(0,0),(2,0),(j,\alpha_*)\},\qquad j=0,1,2,3.
\]
For $\Bstar$ the four families are
\[
\{(2,0),(0,(1,0,-1,0)),(j,\gamma)\},\qquad j=0,1,2,3.
\]
Every selected child family has a common height: the original common parameter
$t$ becomes $bt$ along the edges, then $bt+b$ after subtracting $e_3$.
Each selected pair below inherits it, including after further normalizing its
left placement to zero.

The three explicit matrix products are
\[
N^3\alpha_*=(-1,1,2,-3),\qquad
N^3\xi=(1,-2,-1,3),\qquad N^3\gamma=(1,0,-2,1).
\]
Each child branch contains a pair whose macro boxes are separated by one
coordinate. In the table, $(i,q,k)$ means $K_i\cap(Pq+K_k)$, and the two
intervals enclose that coordinate of $V_i$ and $N^3q+V_k$.
\begin{center}\small
\begin{tabular}{ccccc c}
\toprule
Parent&branch $j$&pair $(i,q,k)$&coordinate&left interval&right interval\\\midrule
$\Astar$&0&$(2,\alpha_*,0)$&2&$[0,1]$&$[2,4]$\\
$\Astar$&1,2,3&$(0,\alpha_*,j)$&1&$[0,1]$&$[2,3]$\\
$\Bstar$&0&$(0,\xi,0)$&1&$[0,1]$&$[-2,-1]$\\
$\Bstar$&1&$(0,\xi,1)$&2&$[0,2]$&$[-2,-1]$\\
$\Bstar$&2&$(2,\gamma,2)$&2&$[0,1]$&$[-2,-1]$\\
$\Bstar$&3&$(0,\xi,3)$&3&$[-1,2]$&$[3,4]$\\\bottomrule
\end{tabular}
\end{center}
All entries are obtained by adding the three displayed integral vectors to the
four explicit prototype bounds. Separation contradicts
Theorem~\ref{thm:binary} whenever the corresponding real pair meets.
Thus neither bad triangle has a real common target point. This is one
substitution followed by six displayed interval comparisons, not an appeal to
a stored transition graph.

\begin{theorem}[All finite real contacts reflect to third macros]\label{thm:reflection}
For any nonempty finite family of roots at a common height,
\[
\bigcap_{(i,q)\in\F}(Pq+K_i)\ne\varnothing
\quad\Longrightarrow\quad
\bigcap_{(i,q)\in\F}(N^3q+V_i)\ne\varnothing.
\]
The common corner is given by \eqref{eq:witness}.
\end{theorem}
\begin{proof}
A real common point supplies every pair contact, so
Theorem~\ref{thm:binary} makes the family pairwise candidate adjacent.
It cannot contain a translate of $\Astar$ or $\Bstar$, because that would
give a common point of a real triple just proved empty. The classification
theorem and its uniform witness now apply.
\end{proof}

The implication is deliberately one-way. The proof does not claim that every
model corner represents a real common target point, and it does not claim
that the continuous intersections are balls.

\section{Complete labels and the compatible PL advance}\label{app:labels}

\subsection{What the continuous macro geometry does, and does not, give}\label{sec:continuous}

The corner theorem can be supplemented by a short proof that each individual
third macro body is a PL three-ball. It cannot simply be promoted to a theorem
about all continuous intersections.

\subsubsection{The stepped surface and its facet partition}

For a real layer parameter $t$ put
\[
\Sigma_t=\bigcup_{0\le t+\eta(a)<\omega_j}[a,j].
\]
Projection along the positive vector $v_+$ maps $\Sigma_t$ homeomorphically
onto $E$. One elementary description is the boundary of the union of unit
four-cubes with bases $a$ satisfying $t+\eta(a)<0$. This union is downward
closed in every coordinate; its boundary facets are exactly those displayed
above. More explicitly, just before a boundary point $x$ in a strictly
positive direction, the cube base is $\lceil x\rceil-\mathbf1$ and its height
plus $t$ is negative; just after it, the base is $\lfloor x\rfloor$ and that
height is nonnegative. Coordinate monotonicity precludes another crossing.
On the boundary $0\le t+\eta(x)<W$, so every line parallel to $v_+$ crosses and
bounded projected sets have bounded inverse images. Thus the projection is a
proper continuous bijection, hence a homeomorphism. On every finite facet
complex it is PL, after triangulating its faces.

At height zero the seven-edge substitution partitions the legal facets again.
Indeed let $(j,a)$ be a legal child. If $\eta(a)<b$, its unique parent is
$(0,Ma)$, whose height is $\eta(a)/b\in[0,1)$. If $\eta(a)\ge b$, necessarily
$j<3$, and the unique parent is $(j+1,Ma-e_0)$, with height
$\eta(a)/b-1\in[0,\omega_{j+1})$. The identities used in
Lemma~\ref{lem:transfer} verify the upper endpoint. Consequently every macro
level covers the whole stepped surface, with no unit facet assigned to two
different roots. This alone says nothing about the topology of lower-dimensional
complete-label intersections.

\subsubsection{A product construction for the four individual third macros}

Let $F_k(a)=\bigcup_{j=0}^k[a,j]$. The continuous analogues of
\eqref{eq:prototypes} are obtained by replacing $L_k$ with $F_k$.
In coordinates $(x_0,x_1)$ put
\[
A=[0,1]^2,\qquad A^-=(\{0\}\times[0,1])\cup([0,1]\times\{0\}).
\]
In coordinates $(x_2,x_3)$ put
\[
D=([0,1]\times[0,2])\cup([1,2]\times[-1,1]),
\]
and let $D^-$ be the boundary arc with successive vertices
\[
(0,2),\ (0,0),\ (1,0),\ (1,-1),\ (2,-1).
\]
Directly grouping the thirteen facets by their orientations gives
\begin{equation}\label{eq:product-body}
\boxed{\ C_3(0,0)=(A^-\times D)\cup(A\times D^-).\ }
\end{equation}
Orientations zero and one give $A^-\times D$; orientations two and three
give the vertical and horizontal portions of $A\times D^-$.

Each marked pair $(A,A^-)$ and $(D,D^-)$ is PL-homeomorphic to a square with
one chosen boundary edge. This can be constructed without a recognition
algorithm. For $A$, subdivide a polygonal boundary homeomorphism mapping the
selected arc onto a bottom edge, and extend it by coning from interior points.
For $D$, its two rectangles meet along $\{1\}\times[0,1]$.
Map them to two adjacent rectangles, agreeing on that segment and taking their
portions of $D^-$ to consecutive bottom edges. Extend each boundary map by
coning inside its convex rectangle. They glue to the required map of marked
disks. The product of the two maps takes \eqref{eq:product-body}, after
reordering coordinates, to
\[
[0,1]^2\times\bigl((\{0\}\times[0,1])\cup([0,1]\times\{0\})\bigr).
\]
The final factor is a polygonal interval, so this is a PL three-ball.

The colour-one body is the lower boundary of
$a_1+([0,1]^3\times[0,2])$; the colour-two body is the lower boundary of a
unit four-cube translated by $a_2$. After affine rescaling they have the same
product construction with $D=A$. Colour three is a single three-facet.
Thus all four third-stage macro bodies, and their projected images, are PL
three-balls. This proof gives no automatic chart for their lower-dimensional
complete labelled intersections.

\subsubsection{Four fourth-stage balls by three explicit disk attachments}

Write $B_i=C_3(i,0)$ and $I=[0,1]$. The seven edges give
$C_4(0,0)=B_0\cup B_1\cup B_2\cup B_3$.
Attach the four known balls in that order. The three entire attaching sets are
\begin{align*}
B_1\cap B_0&=I\times\{1\}\times\{0\}\times[0,2],\\
B_2\cap(B_0\cup B_1)&=I\times\Gamma,\\
B_3\cap(B_0\cup B_1\cup B_2)
&=B_3\cap\bigl(\{x_1=1\}\cup\{x_2=0\}\cup\{x_3=0\}\bigr),
\end{align*}
where $\Gamma$, in coordinates $(x_1,x_2,x_3)$, is the polygonal arc
\[
(2,0,0)\longrightarrow(1,0,0)\longrightarrow(1,1,0)
\longrightarrow(1,1,-1).
\]
These are a rectangle, an interval times an arc, and three adjacent faces of
the cube $B_3=\{0\}\times[1,2]\times I^2$, respectively.

Here is a direct verification that these are \emph{entire} intersections.
The first-coordinate-pair bounds force every $B_0\cap B_i$ with $i>0$ to
have $x_1=1$. The last-coordinate rectangles for $B_1,B_2,B_3$ are
$[-1,0]\times[0,2]$, $I\times[-1,0]$, and $I^2$.
Intersecting these with \eqref{eq:product-body} gives respectively the first
rectangle above,
$I\times\{1\}\times((I\times\{0\})\cup(\{1\}\times[-1,0]))$,
and $\{0\}\times\{1\}\times I^2$.
The other three pair intersections are
\[
\begin{aligned}
B_1\cap B_2&=I\times[1,2]\times\{0\}^2,\\
B_1\cap B_3&=\{0\}\times[1,2]\times\{0\}\times I,\\
B_2\cap B_3&=\{0\}\times[1,2]\times I\times\{0\}.
\end{aligned}
\]
Every point in these sets lies on a displayed lower facet of each body,
which verifies the reverse inclusions as well.

All three attaching sets are PL two-disks. For the last, projection along
$(1,1,1)$ in cube coordinates $(x_1-1,x_2,x_3)$ gives the convex hexagon
\[
\{y:y_0+y_1+y_2=0,\ \max_k y_k-\min_k y_k\le1\};
\]
its inverse is the piecewise affine map
$y\mapsto y-\min_k(y_k)(1,1,1)$.
They lie in both intrinsic boundaries. Indeed the unique-parent facet
partition gives pairwise disjoint three-dimensional interiors of the $B_i$.
Each ball is the closure of its interior. Thus the interior of a newly added
ball misses every old closed ball, and the new closed ball misses the interior
of their union. The entire intersection is therefore in both boundaries.

Two PL three-balls glued along a PL two-disk in both boundaries form a PL
three-ball. To recall the elementary justification, the planar polygonal
Schoenflies theorem straightens each attaching disk in its boundary
two-sphere; coning the boundary charts reduces the union to two standard
half-balls along their common disk. The planar PL input is the polygon
case in \cite[\S2, Theorem 2.1]{Cairns}; no three-dimensional Schoenflies
theorem is used. Applying this fact three times proves that $C_4(0,0)$ is a
PL three-ball. For $i>0$,
\[
C_4(i,0)=N^3e_3+C_3(i-1,0),\qquad N^3e_3=(1,-1,0,0),
\]
so all four fourth-stage macro bodies are also PL three-balls.

The singleton-label part of the cell description follows as well. At either
stage the macro bodies form a locally finite closed cover, have disjoint
interiors, and are closures of those interiors. A point belonging to only one
macro has a neighbourhood in that macro by local finiteness and closedness of
the others. Conversely an interior point cannot belong to another macro,
whose dense interior would then meet the first. Thus each singleton complete
label occurs, its exact layer is the macro's intrinsic interior, and its whole
boundary consists exactly of the points with additional labels. The exact occurrence correspondence is proved in Section~\ref{sec:elp}, and a compatible base-four advance in Section~\ref{pl:sec:opening}. A global regular cellulation by whole complete-label intersections is not asserted by these individual-ball arguments.

\subsubsection{Two explicit tests of the limits of the new description}

First, the discrete relaxation is not a continuous formula for a macro body.
Let $\overline R_0$ denote the continuous box and strip in
\eqref{eq:relaxed}, and take
\[
x=(1,\tfrac12,\tfrac34,-\tfrac14),\qquad a=(1,0,0,-1).
\]
Then $x\in\overline R_0$ and $x\in[a,0]\subset\Sigma_0$, since
$\eta(a)=1-b\in(0,1)$. Moreover
\[
W-\eta(x)=\frac{2\omega_1+\omega_2+5b}{4}>0.
\]
Yet $x\notin C_3(0,0)$: all its orientation-zero facets have first
coordinate zero, whereas a facet of any other orientation would require one
of $x_1,x_2,x_3$ to be integral. Thus even intersecting the relaxed continuous
set with the stepped surface and the height cap is insufficient.

Second, a same-height two-body intersection need not be one PL cell. With
\[
q=(-1,0,1,-1),\qquad r=N^3q=(-1,-1,1,2),
\]
formula \eqref{eq:product-body} gives exactly
\begin{equation}\label{eq:two-points}
C_3(0,0)\cap(r+C_3(0,0))
=\{(0,0,1,2),(0,0,2,1)\}.
\end{equation}
Indeed $A\cap((-1,-1)+A)=\{(0,0)\}$ and
$D\cap((1,2)+D)=\{(1,2),(2,1)\}$. Both resulting points belong to the
two bodies by the marked arcs in \eqref{eq:product-body}. The two roots have
common height because $\eta(q)=b^2-1$. Adding $e_1$ to both roots makes them
legal at literal height zero: their heights become $\omega_1$ and
$\omega_1+b^2-1=b^2-b^4$, both in $(0,1)$.

This example concerns a whole pair intersection. The regular-cell
conclusion proved in Theorem~\ref{wall:regular} applies to labels that
actually occur as the \emph{complete} name of a point. In \eqref{eq:two-points}, both points also
belong to the colour-two body at the second root. Relative to $r+a_2$ their
offsets are $(1,0,0,1)$ and $(1,0,1,0)$, each on a lower cube facet.
That additional root is legal after the same translation because
$0<b^2-b^4<\omega_2$. Hence the two-element family never occurs as the
complete name at either point. Arbitrary contact subfamilies and occurring
complete labels must not be conflated.

\subsection{Exact complete labels from Boolean stars and terrain plateaus}
\label{sec:elp}

The integer-corner theorem does not determine complete labels. A point can
belong to all the named macros and also to additional macros, and an exact
label at a fine grid vertex can occur only in the interior of a coarser edge.
We now prove exact occurrence of the same \emph{fixed integer root labels}
at stages three and four. The proof supplies all height windows and excludes
all extra labels. Its conclusion is occurrence, not yet a compatible PL
correspondence of the labelled strata.

\subsubsection{Coordinates, layers, and the parent map}
\label{subsec:elp-coordinates}

Let $b$ be the positive solution of
\[
b+b^2+b^3+b^4=1,
\]
and write
\[
\omega=(1,w_1,w_2,w_3)=(1,b+b^2+b^3,b+b^2,b),\qquad
\eta(a)=\omega\cdot a.
\]
The standard basis of $\mathbb Z^4$ is $e_0,e_1,e_2,e_3$. Put
\[
M(a_0,a_1,a_2,a_3)
=(a_0+a_1+a_2+a_3,a_0,a_1,a_2),\qquad N=M^{-1}.
\]
A lower unit facet $[a,j]$ is the set of $a+x$, where
$x\in[0,1]^4$ and $x_j=0$. It is legal in layer $t$ when
$0\le t+\eta(a)<\omega_j$. Their union is denoted by $\Sigma_t$.
The seven forward edges are
\begin{equation}\label{elp:eq:seven}
(0,q)\longmapsto(j,Nq)\quad(0\le j\le3),\qquad
(i,q)\longmapsto(i-1,Nq+e_3)\quad(i>0).
\end{equation}
Let $C_n(i,q)$ be the union of the facets obtained after $n$ applications
of these edges, starting at $[q,i]$.

Every legal facet has a unique legal parent in layer $t/b$:
\begin{equation}\label{elp:eq:parent}
\pi_t(j,a)=
\begin{cases}
(0,Ma),&t+\eta(a)<b,\\
(j+1,Ma-e_0),&t+\eta(a)\ge b.
\end{cases}
\end{equation}
The second case implies $j<3$. Indeed a legal orientation-three facet has
height below $b$. The displayed parent is legal because
$\eta(Ma)=b^{-1}\eta(a)$ and
$b(1+\omega_{j+1})=\omega_j$ for $j<3$. Conversely each of the seven
forward edges reverses its indicated parent case. This proves uniqueness.

Write $\Pi_t^n$ for the iterated parent, dividing the layer by $b$ at each
step. Thus a stage-$n$ macro in root layer $T$ lies on
$\Sigma_{b^nT}$. For $x\in\Sigma_{b^nT}$ let
\[
\Lambda_{n,T}(x)=
\{(i,q):0\le T+\eta(q)<\omega_i,\ x\in C_n(i,q)\}.
\]
This is its complete root label. All comparisons below retain these actual
integer addresses; there is no quotient by translations.

\subsubsection{Exact half-open windows for every elementary open face}
\label{subsec:elp-windows}

For $a\in\mathbb Z^4$ and $I\subset\{0,1,2,3\}$ with $|I|\le3$, put
\[
\sigma(a,I)=\{a+x:x_i\in(0,1)\ (i\in I),\ x_i=0\ (i\notin I)\},
\qquad F=I^c.
\]
Write $\mathbf1_J=\sum_{k\in J}e_k$ and
$\omega(J)=\sum_{k\in J}\omega_k$.

\begin{lemma}[The entire unit-facet star]\label{elp:lem:star}
The geometric unit facets containing $\sigma(a,I)$ are exactly
\begin{equation}\label{elp:eq:star}
\{[a-\mathbf1_J,j]:j\in F,\ J\subset F\setminus\{j\}\}.
\end{equation}
With $H=t+\eta(a)$, the facet indexed by $(j,J)$ is legal exactly when
\begin{equation}\label{elp:eq:facet-window}
H\in[\omega(J),\omega(J)+\omega_j).
\end{equation}
\end{lemma}
\begin{proof}
The fixed orientation must be an integer coordinate of the open face. In
every other integer coordinate a containing unit cube starts either at that
coordinate or one below it. In a noninteger coordinate its lower endpoint
is forced. These choices give precisely \eqref{elp:eq:star}.
The legality inequality for its base $a-\mathbf1_J$ is exactly
\eqref{elp:eq:facet-window}.
\end{proof}

A word $d=(d_0,\ldots,d_{n-1})\in\{0,1\}^n$ is \emph{colour-legal from
$j$} if the successive updates $c\mapsto0$ for digit zero and
$c\mapsto c+1$ for digit one never pass colour three. Let $c(j,d)$ be its
terminal colour and put
\[
B(d)=\sum_{r=0}^{n-1}d_rb^{r+1},\qquad
D_n(d)=\sum_{r=0}^{n-1}d_rM^{n-1-r}e_0.
\]

\begin{proposition}[All ancestor windows, including extra-label exclusion]
\label{elp:prop:windows}
For the facet $(j,a-\mathbf1_J)$ and a colour-legal word $d$, its indicated
root is
\begin{equation}\label{elp:eq:word-root}
s(j,J,d)=
\bigl(c(j,d),M^n(a-\mathbf1_J)-D_n(d)\bigr).
\end{equation}
It has this parent word exactly on the half-open interval
\begin{equation}\label{elp:eq:word-window}
H\in
[\omega(J)+B(d),\ \omega(J)+B(d)+b^n\omega_{c(j,d)}).
\end{equation}
Let $\mathcal U_n(a,I)$ be the finite set of roots
\eqref{elp:eq:word-root}, and, for $s\in\mathcal U_n(a,I)$, let $W_s$ be
the union of its intervals \eqref{elp:eq:word-window}. A nonempty finite set
$A\subset\mathcal U_n(a,I)$ is the \emph{exact} complete label precisely on
\begin{equation}\label{elp:eq:exact-window}
\boxed{\quad
\left(\bigcap_{s\in A}W_s\right)
\setminus
\left(\bigcup_{s\in\mathcal U_n(a,I)\setminus A}W_s\right).
\quad}
\end{equation}
A required root outside $\mathcal U_n(a,I)$ makes its occurrence window
empty. For the root-layer parameter $T$, substitute
$H=b^nT+\eta(a)$.
\end{proposition}
\begin{proof}
The total facet height changes by $h\mapsto b^{-1}h-d_r$. After $n$ steps
it is $b^{-n}(H-\omega(J)-B(d))$, and the root position is obtained by
iterating $a\mapsto Ma-d_re_0$. The terminal legality condition gives
\eqref{elp:eq:word-window}.

Conversely, start with that legal terminal root and reverse the
colour-legal word. A zero gives child height in $[0,b)$; a one uses
$b(1+\omega_{j+1})=\omega_j$. All intermediate facets are therefore legal.
Uniqueness in \eqref{elp:eq:parent} proves necessity and sufficiency,
including the interval endpoints.

Lemma~\ref{elp:lem:star} excludes all roots outside $\mathcal U_n(a,I)$.
The first part of \eqref{elp:eq:exact-window} requires every named root;
the second explicitly excludes every additional candidate root. Thus it
describes the complete label, not merely a common intersection. Finite
unions, intersections, and differences of half-open intervals give a finite
union of half-open intervals.
\end{proof}

\subsubsection{Three steps forget orientation; four steps forget flat adjacency}
\label{subsec:elp-synchronization}

\begin{lemma}[Cube-base synchronization]\label{elp:lem:orientation}
For every layer $t$, integer cube base $a$, and $n\ge3$, the root
$\Pi_t^n(j,a)$ is independent of $j$ among the legal facets with that base.
Denote this root by $\rho_{n,t}(a)$.
\end{lemma}
\begin{proof}
Every legal base has $f=t+\eta(a)\in[0,1)$, and its parent digits depend
only on $f$. A zero among the first three digits resets all possible initial
colours to zero. If the first three digits are all one, then
$f\ge b+b^2+b^3=w_1$. Legality then excludes every initial orientation
except zero. Three steps therefore suffice; later parent steps preserve the
equality. At $f=w_1$ the strict upper endpoint in the legality condition
still excludes orientation one.
\end{proof}

\begin{lemma}[Exact synchronization across a zero height jump]
\label{elp:lem:zero-jump}
Let $j\in\{1,2,3\}$ and suppose that both $a$ and $a-e_j$ are legal cube
bases in layer $t$, or equivalently
$f=t+\eta(a)\in[w_j,1)$. Their three-step roots have the same integer
position. If $f<w_1$, their complete three-step roots agree. If
$f\in[w_1,1)$, put
\[
p=M^3a-(M^2+M+I)e_0.
\]
Then
\begin{equation}\label{elp:eq:exception}
\rho_{3,t}(a)=(3,p),\qquad
\rho_{3,t}(a-e_j)=(j-1,p).
\end{equation}
For every $n\ge4$ one therefore has
\begin{equation}\label{elp:eq:four-synchronization}
\boxed{\rho_{n,t}(a)=\rho_{n,t}(a-e_j).}
\end{equation}
\end{lemma}
\begin{proof}
Initially the higher base chooses digit one, whereas the lower chooses
zero: $f\ge w_j\ge b$ and $0\le f-w_j<1-b<b$. For $j<3$, the parent-base
difference is
\[
Me_j-e_0=e_{j+1},\qquad b^{-1}w_j-1=w_{j+1};
\]
for $j=3$, the difference is zero. Repeating this argument coalesces the
positions after $4-j$ steps. The high path has that many initial ones and
the low path that many initial zeros. Their later height digits are then
identical. Any later zero resets both colours. The only way to retain a
colour difference after step three is an initial word $111$, equivalently
$f\ge w_1$, which gives \eqref{elp:eq:exception}.

At the common root position in \eqref{elp:eq:exception}, the total root
height is
\[
b^{-3}(f-w_1)\in[0,b),
\]
because $1-w_1=b^4$. Its next parent is consequently $(0,Mp)$ for every
colour. This proves \eqref{elp:eq:four-synchronization}; later steps retain
the equality.
\end{proof}

\subsubsection{One labelled Boolean-roof model for both stages}
\label{subsec:elp-roof}

Let $z=(z_1,z_2,z_3)\in\mathbb R^3$ be horizontal coordinates,
$m=\lfloor z\rfloor$, and let $F\subset\{1,2,3\}$ be the coordinates
where $z_j$ is an integer. Put
\[
c=w_1m_1+w_2m_2+w_3m_3,\qquad
r=\sum_{j=1}^3(z_j-m_j).
\]
The incident horizontal cubes have indices $m-\mathbf1_J$, $J\subset F$.
Their lifts to $\Sigma_t$ have heights and cube bases
\begin{equation}\label{elp:eq:roof-heights}
h_J=-\lfloor t+c-\omega(J)\rfloor,
\qquad a_J=(h_J,m-\mathbf1_J).
\end{equation}
Neighbouring heights differ by zero or one. For $n\ge3$ put
$\Gamma_J=\rho_{n,t}(a_J)$ and define
\begin{equation}\label{elp:eq:old-intervals}
I_J=
\left[h_J,
\max\bigl(\{h_J\}\cup
\{h_{J\cup\{j\}}:j\in F\setminus J\}\bigr)\right].
\end{equation}

\begin{lemma}[Exact old and new fibre labels]\label{elp:lem:roof}
The complete stage-$n$ root label at $(x_0,z)\in\Sigma_t$ is
\begin{equation}\label{elp:eq:old-label}
\{\Gamma_J:x_0\in I_J\}.
\end{equation}
Apply $M$ to the next-layer surface $\Sigma_{bt}$, so that its horizontal
coordinates are again $z$. Put
\begin{equation}\label{elp:eq:new-intervals}
\begin{split}
H_J&=h_J+|J|,\\
I'_J&=
\left[H_J,
\max\bigl(\{H_J\}\cup
\{H_{J\cup\{j\}}:j\in F\setminus J\}\bigr)\right].
\end{split}
\end{equation}
The complete stage-$(n+1)$ root label at $(x'_0,z)\in M\Sigma_{bt}$ is
\begin{equation}\label{elp:eq:new-label}
\boxed{\{\Gamma_J:x'_0-r\in I'_J\}.}
\end{equation}
The roots $\Gamma_J$ in the two formulas are literally the same integer
roots, in the same root layer $t/b^n$.
\end{lemma}
\begin{proof}
The old horizontal facet at $a_J$ occurs at height $h_J$. A vertical facet
in direction $j\notin J$ occurs precisely when $h_{J+j}=h_J+1$, and then
fills the interval $[h_J,h_J+1]$. These are all facets over $z$.
Lemma~\ref{elp:lem:orientation} assigns all facets at one base the same
root, proving \eqref{elp:eq:old-label}.

For the next layer, the elementary identity
\[
\begin{split}
b^{-1}(m_1+w_1m_2+w_2m_3)
={}&m_1+m_2+m_3\\
&+w_1m_1+w_2m_2+bm_3
\end{split}
\]
shows that the horizontal facet over $m-\mathbf1_J$ has fourth coordinate
$h_J-\sum(m-\mathbf1_J)$. Its total height is in $[0,b)$; its parent has
orientation zero and base $a_J$. Applying $M$ makes its graph height
$h_J+|J|+r$.

For an outgoing horizontal direction $j$, a first unit vertical facet of
the next layer is always present. Its parent has orientation zero and base
$a_J$. A second such facet is present exactly when $h_{J+j}=h_J+1$; its
parent has orientation $j$ and the same base $a_J$. After $n$ further
parents, both labels are $\Gamma_J$ by
Lemma~\ref{elp:lem:orientation}. They fill the interval between the two
displayed graph heights, of length one or two. The facet star has no other
members. This proves \eqref{elp:eq:new-label} and explicitly excludes any
extra root.
\end{proof}

A proper incident horizontal face retains exactly a Boolean interval
\begin{equation}\label{elp:eq:boolean-face}
[U,V]=\{J:U\subseteq J\subseteq V\}\subseteq 2^F.
\end{equation}
It is realized by moving slightly to the negative side in coordinates of
$U$, slightly to the positive side in coordinates outside $V$, and keeping
the coordinates of $V\setminus U$ integral. The same cube bases $a_J$ and
the same roots $\Gamma_J$ remain. Formula~\eqref{elp:eq:old-intervals} is
restricted to outgoing edges inside $[U,V]$. Cubes outside $[U,V]$ are not
incident to this open face, so they contribute no further names.

\subsubsection{Complete-label occurrence by rank}
\label{subsec:elp-occurrence-calculation}

We prove equality of the exact label collections in
\eqref{elp:eq:old-label} and \eqref{elp:eq:new-label}, allowing movement to
a proper incident horizontal face. Define
\[
\delta_1=1-w_1=b^4,\qquad
\delta_2=1-w_2=b^3+b^4,\qquad
\delta_3=1-b=b^2+b^3+b^4.
\]
The increasing polynomial $x+x^2+x^3+x^4-1$ gives
$1/2<b<3/5$. Hence $b^3>b^4$ and $b^2>2b^4$. For one further bound, the
quartic gives
\[
w_1-\sum_{j=1}^3\delta_j
=b-b^3-3b^4
=4b+3b^2+2b^3-3>0;
\]
the final polynomial is zero at $1/2$ and strictly increasing for positive
$b$. Consequently
\begin{equation}\label{elp:eq:defect-order}
\delta_2>2\delta_1,\qquad
\delta_3-\delta_1-\delta_2>\delta_1,\qquad
\sum_{j=1}^3\delta_j<w_1<1.
\end{equation}

Write $\delta(J)=\sum_{j\in J}\delta_j$.
Put $f=\{t+c\}\in[0,1)$ and remove the common integer
$k=-\lfloor t+c\rfloor$ from all fibre heights. The normalized heights
satisfy
\begin{equation}\label{elp:eq:defect-height}
\boxed{h_J=|J|-\lfloor f+\delta(J)\rfloor.}
\end{equation}
Only the scalar coordinate is normalized here. An old height $u$ means the
actual coordinate $k+u$, and a new height $u'$ means $k+r+u'$ after applying
$M$. No cube base or root $\Gamma_J$ is translated or renamed.

In bit order $\varnothing,1,2,12,3,13,23,123$, the eight subset sums of
$\delta$ increase strictly. Their successive gaps are
\[
\delta_1,\quad \delta_2-\delta_1,\quad \delta_1,\quad
\delta_3-\delta_2-\delta_1,\quad
\delta_1,\quad \delta_2-\delta_1,\quad \delta_1.
\]
Every gap is at least $\delta_1$. A zero height jump is precisely an edge
crossing the single threshold $f+\delta(J)=1$.

The phase at cube $a_J$ is
$f_J=f+\delta(J)-\lfloor f+\delta(J)\rfloor$.
By \eqref{elp:eq:defect-order}, an exceptional source in
Lemma~\ref{elp:lem:zero-jump} must satisfy
\begin{equation}\label{elp:eq:exceptional-source}
w_1\le f+\delta(J)<1.
\end{equation}
There is at most one such vertex, because $1-w_1=\delta_1$ and the subset
sums are separated by at least $\delta_1$. Every other zero-jump edge
forces equality of its two labels. These facts give a uniform comparison by rank directly from the parent rule.

\paragraph{A rank comparison on each fibre.}
Write $d=|F|\le3$, $e_J=\mathbf1_{\{f+\delta(J)\ge1\}}$,
and call $J$ shifted if $e_J=1$. Shifted indices are upward closed.
By \eqref{elp:eq:defect-height} the two normalized starts at $J$ are
\[
 h_J=|J|-e_J,\qquad H_J=2h_J+e_J .
\]
The corresponding right endpoints are maxima over $J$ and its immediate
successors. Hence taking $v\mapsto\lfloor v/2\rfloor$ sends both
endpoints of each new interval to the respective old endpoints.
In particular every actual name present at new height $v$ is present
at old height $\lfloor v/2\rfloor$.
The old label on $(s,s+1)$ equals the new label on $(2s+1,2s+2)$
for every integer $s$, since the two interval tests there are equivalent.

For $0\le s<d$ write $U,M_s,V$ for the sets of names of indices of
ranks $s-1,s,s+1$, respectively, whose old interval contains $s$.
These are all participating ranks. Every rank-$s$ index participates,
since a shifted one has a shifted successor. The lower rank contributes
exactly the unshifted indices with some unshifted successor, and the
upper rank contributes exactly the shifted indices. Reading the same
endpoints gives the following complete labels.
\[
\begin{array}{c|ccc}
 \text{new height}&2s&(2s,2s+1)&2s+1\\ \hline
 \text{names}&U\cup M_s&M_s&M_s\cup V
\end{array}
\]
At $s=d$ the only possible old label is reproduced at $2d$,
since no index of rank $d+1$ exists and all new heights are at most $2d$.

Either $U\subseteq M_s$ or $V\subseteq M_s$. It suffices to consider
both sets nonempty. If each contributing lower index $J$ has a shifted
successor, its unshifted successor $J\cup\{j\}$ gives
$f+\delta(J)<1-\delta_j\le w_1$. Thus $J$ has the name of its shifted
successor by Lemma~\ref{elp:lem:zero-jump}. Otherwise choose a contributing
$J$ with all successors unshifted. Every contributing upper index $K$
contains $J$, since $1\le s<d\le3$ forces $J=\varnothing$ or $K=F$.
The two indices strictly between $J$ and $K$ are unshifted and at most
one is exceptional by \eqref{elp:eq:exceptional-source}. The other gives
$K$ its name along a zero jump. This proves the alternative. The full old
label at $s$ therefore occurs at $2s$ or $2s+1$ and the only possible
additional new label in this band is $M_s$.

\paragraph{Old witnesses for the middle rank.}
We give exact witnesses on the old fibre or on an incident face
\eqref{elp:eq:boolean-face}, always retaining the original height
normalization. For $s=0$ take $[\varnothing,\varnothing]$ at height
zero. If every rank-$s$ index is shifted, height $s-1/2$ gives precisely
$M_s$, since all lower ranks end at or below $s-1$.

Suppose $s=1$ and some singletons are shifted and others unshifted.
Let $A$ consist of the directions with unshifted singleton.
The empty index has an unshifted successor, so it is nonexceptional and
shares its name with every shifted singleton. On $[\varnothing,A]$
at height one the indices are the empty index, the unshifted singletons
and any shifted pairs within $A$. Each such pair shares its name
with a nonexceptional singleton predecessor. This gives exactly $M_1$.

If all singletons are unshifted and each has an unshifted successor,
height $3/2$ gives all the singletons and possibly shifted pairs, which
again add no name. Otherwise some singleton has all successors shifted.
Choose such a singleton $I$, choosing the exceptional singleton if one
exists, since all its successors are necessarily shifted.
On $[I,F]$ at height one the indices are $I$ and the pairs containing
it. Each pair has the name of its other singleton predecessor,
which is nonexceptional. This gives $M_1$.

Only $s=2$, $d=3$ remains. If $F$ is unshifted use height $5/2$.
Otherwise choose an unshifted pair $P$, choosing an exceptional one
if present. The case of all pairs shifted was already treated.
\begin{itemize}
\item If all pairs are unshifted, $[P,F]$ at height two gives $P,F$.
      Every other pair shares the name of $F$ along a zero jump.
\item If $P$ is the only unshifted pair, $[\varnothing,P]$ at height
      two gives $P$ and both singleton predecessors. Each predecessor
      is nonexceptional because it has the unshifted successor $P$,
      so it has the name of its other, shifted, successor.
\item If two pairs are unshifted, let $K$ be the shifted pair and
      put $I=P\cap K$. On $[I,F]$ at height two the indices are
      $I,P,K,F$. The singleton $I$ shares the name of $K$ because
      it has an unshifted successor $P$. The remaining unshifted
      pair is nonexceptional and shares the name of $F$.
\end{itemize}
Thus every new label is realized exactly on an old incident face.
Every comparison used sets of actual names, allowing all further
coincidences. The strict phase tests and the included carry threshold
also apply at all window endpoints.

\begin{theorem}[Exact fixed-root occurrence at stages three and four]
\label{elp:thm:occurrence}
For every root layer $T$, every $y\in\Sigma_{b^4T}$ has a point
$x\in\Sigma_{b^3T}$ with
\[
\Lambda_{4,T}(y)=\Lambda_{3,T}(x).
\]
Conversely every complete stage-three root label occurs at stage four.
In particular, at root layer zero,
\begin{equation}\label{elp:eq:LP}
\boxed{\forall\sigma\ \exists\tau:\quad L_4(\sigma)=L_3(\tau),}
\end{equation}
where both variables range over elementary relatively open cubical faces
of the stepped surface. Equality is of the fixed absolute integer root
labels.
\end{theorem}
\begin{proof}
Use the Boolean-roof model with $n=3$, $t=b^3T$, and the horizontal base of
$My$. The calculation above gives an old point with exactly the same
$\Gamma_J$ values. For a proper-face witness, move the horizontal point as
specified in \eqref{elp:eq:boolean-face} and restore the common integer
height $k$. The retained bases and their roots do not change. Conversely
every old full-fibre label appears on the new full fibre; apply the same
argument in the appropriate horizontal dimension.

The root layers agree because $(bt)/b^4=t/b^3=T$. Finally each point lies
in a unique elementary relatively open cubical face on which its unit
facet star, and therefore its complete root label, is constant. This gives
\eqref{elp:eq:LP}.
\end{proof}

\begin{proposition}[Exact occurrence at every later depth]
\label{elp:prop:occurrence-all-depth}
For every $T\in\mathbb R$ and every integer $n\ge3$,
\[
\{\Lambda_{n,T}(x):x\in\Sigma_{b^nT}\}
=
\{\Lambda_{n+1,T}(y):y\in\Sigma_{b^{n+1}T}\}.
\]
These are collections of complete labels with fixed integer root addresses.
\end{proposition}
\begin{proof}
Put $T'=b^{n-3}T$ and $t=b^nT=b^3T'$. The two physical surfaces are
$\Sigma_t$ and $\Sigma_{bt}=\Sigma_{b^4T'}$. Apply
Theorem~\ref{elp:thm:occurrence} at root layer $T'$. For each matched pair
$x,y$ it gives
$\Lambda_{3,T'}(x)=\Lambda_{4,T'}(y)$ as sets of actual intermediate
roots. Apply the same unique parent map $\Pi_{T'}^{n-3}$ to both sets.
The images are exactly $\Lambda_{n,T}(x)$ and
$\Lambda_{n+1,T}(y)$: every incident unit facet has one intermediate root
and its unique final root is that root's parent. Thus taking the image of
the entire intermediate label introduces no extra final root and omits
none. The final layer is $T'/b^{n-3}=T$. This proves both inclusions while
preserving the absolute integer root addresses.
\end{proof}

\begin{remark}[Occurrence is not compatibility]\label{elp:rem:scope}
Theorem~\ref{elp:thm:occurrence} constructs exact witnesses, sometimes on a
proper horizontal base face. It does not assert that those choices give a
continuous map. In particular it does not justify a cell-correspondence or
coning theorem before the whole labelled strata and their boundary
attachments have been constructed compatibly. The later-depth occurrence
statement has the same limitation: it supplies no compatible sequence of
maps and no assertion that accumulated boundary mismatches vanish.
\end{remark}

\subsubsection{The three-label test: a compatible map of the whole closed edge}
\label{subsec:elp-test}

For clarity, the small macro formulas used in this subsection can be
recovered immediately from the seven edges. Put
$F_k(a)=\bigcup_{j=0}^k[a,j]$ and
\[
a_1=(0,1,-1,0),\qquad a_2=(0,1,0,-1),\qquad a_3=(0,1,0,0).
\]
Three substitutions give
\begin{equation}\label{elp:eq:macro-prototypes}
\begin{aligned}
C_3(0,0)&=F_3(0)\cup F_2(e_3)\cup F_3(e_2-e_3)\cup F_1(e_2),\\
C_3(1,0)&=F_3(a_1)\cup F_2(a_1+e_3),\\
C_3(2,0)&=F_3(a_2),\qquad C_3(3,0)=F_0(a_3).
\end{aligned}
\end{equation}
For example, the second descendants of colour zero are all four colours at
zero and colours zero, one, two at $e_3$; the third step gives the first
line. The other colours follow their initial unique chains. One more step
gives
\begin{equation}\label{elp:eq:fourth-macros}
C_4(0,0)=\bigcup_{i=0}^3C_3(i,0),\qquad
C_4(i,0)=(1,-1,0,0)+C_3(i-1,0)\quad(i>0).
\end{equation}

Take
\[
L=\{(0,0),(1,0),(2,0)\}.
\]
Its simultaneous legal root-height window is $T\in[0,w_2)$.
Intersecting the displayed entire facet unions gives
\begin{equation}\label{elp:eq:test-edges}
\begin{split}
\bigcap_{i=0}^2 C_3(i,0)
&=\{(s,1,0,0):0\le s\le1\},\\
\bigcap_{i=0}^2 C_4(i,0)
&=\{(1,0,0,u):0\le u\le2\}.
\end{split}
\end{equation}
For the first equality, $C_3(0,0)\cap C_3(1,0)$ is the rectangle
$[0,1]\times\{1\}\times\{0\}\times[0,2]$, and the third macro cuts it
at fourth coordinate zero. For the second, the last two macros meet in
$[1,2]\times\{0\}\times\{0\}\times[0,2]$, and $C_4(0,0)$ cuts the
first coordinate to one.

\begin{proposition}[Whole-edge label preservation]\label{elp:prop:test}
For every $T\in[0,w_2)$, the PL map
\begin{equation}\label{elp:eq:test-map}
(s,1,0,0)\longmapsto(1,0,0,2s)
\end{equation}
preserves all complete labels on the entire closed edges
\eqref{elp:eq:test-edges}, including their endpoints. The exact $L$-strata
are their open interiors, throughout that half-open height window.
\end{proposition}
\begin{proof}
In the Boolean-roof model take $m=(1,0,0)$, $F=\{1,2,3\}$, and physical
layer $t=b^3T$. Here $0\le t<b^4+b^5$ and the quartic gives
$b^4+b^5=b-b^2-b^3$. The eight quantities whose negative floors are the
lifts in \eqref{elp:eq:roof-heights} are
\begin{center}
\begin{tabular}{c c c}
\hline
$J$&$t+w_1-\omega(J)$&Range containing it\\
\hline
$\varnothing$&$t+w_1$&$[w_1,1+b^5)$\\
$1$&$t$&$[0,b)$\\
$2$&$t+b^3$&$[0,b-b^2)$\\
$3$&$t+b^2+b^3$&$[0,b)$\\
$12$&$t-w_2$&$(-1,0)$\\
$13$&$t-b$&$(-1,0)$\\
$23$&$t+b^3-b$&$(-1,-b^2)$\\
$123$&$t-w_2-b$&$(-2,-1+b^4-b^2)$\\
\hline
\end{tabular}
\end{center}
All bounds follow directly from $0<b<1$, $w_2<1$, and the displayed
identity for $b^4+b^5$. The last upper bound is strictly below $-1$.
Thus the singleton lifts always have first coordinate zero, the pair
lifts one, and the triple lift two. Only the empty-index lift changes,
at $t=b^4$, equivalently $T=b$; equality belongs to the new floor value.
For $0\le T<b$, the heights by Boolean rank are therefore $0,0,1,2$;
for $b\le T<w_2$, they are $-1,0,1,2$.

Thus, for $0<s<1$, precisely the three singleton-index labels occur. Their
bases are
\[
0,\qquad(0,1,-1,0),\qquad(0,1,0,-1),
\]
whose three-step roots are $(0,0),(1,0),(2,0)$ throughout $[0,w_2)$,
as is also immediate from \eqref{elp:eq:macro-prototypes} and parent
uniqueness. At $s=0$ the empty-index label is added; at $s=1$ all three
pair-index labels are added.

After applying $M$ to the new edge, its first coordinate is $1+2s$ over
the same horizontal base. Formula~\eqref{elp:eq:new-intervals} gives
exactly the same singleton labels in the open interior, the same
empty-index label at the first endpoint, and the same three pair-index
labels at the last endpoint. This proves preservation of the entire
complete label, not just the three specified members.

The endpoint additions are genuine. At the first endpoint the added root
is $(3,0)$ for $T<b$ and $(0,-e_3)$ for $T\ge b$, by
\eqref{elp:eq:parent}. At the last endpoint the three pair-index cube
bases have first coordinate one. Every orientation-zero facet in each of
the three root-zero third macros has first coordinate zero, by
\eqref{elp:eq:macro-prototypes}. Consequently the synchronized roots of
those pair bases cannot belong to $L$. The interiors are therefore exactly
the $L$-strata.
\end{proof}

The new grid vertex $(1,0,0,1)$ corresponds to the inserted old subdivision
point $(1/2,1,0,0)$. Thus no equality of the original grid dimensions is
required.

\subsubsection{Stage-four macros are exactly maximal terrain plateaus}
\label{subsec:elp-plateaus}

For a fixed physical layer $t$, put
\[
h(m)=-\lfloor t+w_1m_1+w_2m_2+bm_3\rfloor,
\qquad a(m)=(h(m),m).
\]
Two face-adjacent horizontal unit cubes are connected by a
\emph{zero-jump edge} when their heights agree. A terrain plateau is a
maximal connected component under these edges.

\begin{theorem}[An intrinsic stage-four root partition]
\label{elp:thm:plateau}
Each terrain plateau consists exactly of the horizontal orientation-zero
facets carrying one fixed root label $\rho_{4,t}$. Its footprint is one
of four connected polycubes of eight, four, two or one unit cubes. The
entire corresponding fourth macro consists of the horizontal plateau
together with every legal lower-cube fan attached to its bases.
\end{theorem}
\begin{proof}
A zero-jump adjacency has bases $a,a-e_j$ as in
Lemma~\ref{elp:lem:zero-jump}. Equation~\eqref{elp:eq:four-synchronization}
makes their four-step roots equal. A plateau therefore cannot cross from
one fourth-stage root label to another.

Conversely take the orientation-zero facets in
\eqref{elp:eq:macro-prototypes}--\eqref{elp:eq:fourth-macros}. Write
\[
D_0=\{(0,0,0),(0,0,1),(0,1,-1),(0,1,0)\},
\]
where a set of integer triples denotes the union of the corresponding
translated horizontal unit cubes. Relative to the common placement
$N^4q$, the first coordinates and footprint bases are
\begin{center}
\begin{tabular}{c c l}
\hline
Root colour&First coordinate&Footprint bases\\
\hline
0&0&$D_0\cup((1,-1,0)+D_0)$\\
1&1&$(-1,0,0)+D_0$\\
2&1&$\{(0,-1,0),(0,-1,1)\}$\\
3&1&$\{(0,0,-1)\}$\\
\hline
\end{tabular}
\end{center}
For colour zero the eight bases can also be written uniformly as
\[
(i,j-i,k-j),\qquad i,j,k\in\{0,1\}.
\]
The four-cube strip $D_0$ consists of two vertical dominoes joined across
a unit face. Its translate in the first row joins the first strip across
the unit face between bases $(0,0,0)$ and $(1,0,0)$. Every displayed
footprint is therefore face-connected, and all its horizontal facets have
the same first-coordinate height. Each root's horizontal facets lie in
one plateau. Together with the no-crossing statement and the
unique-parent partition, this proves equality with the plateau.

Finally Lemma~\ref{elp:lem:orientation} assigns every legal facet at a
given base the same four-step root as its horizontal facet. Thus the root
macro contains the entire legal lower-cube fan at each plateau base and
contains no facet based at another plateau. This proves the whole-body
description.
\end{proof}

\begin{remark}
The plateau theorem identifies the entire fourth-stage partition from a
floor function and four small polycubes. It does not automatically prove
that every multiple-label stratum is a PL cell with the required boundary,
nor that a proposed deformation of the terraces respects complete labels.
The following example makes the latter point exact.
\end{remark}

\subsubsection{Why natural vertical tie collapse is insufficient}
\label{subsec:elp-counterexample}

The next example concerns a proposed map, not the occurrence theorem or
the original closed-ball conclusion. It uses actual integer root labels
at stages four and five, even though every zero-jump edge is already
monochromatic.

Take layer zero and horizontal base $m=(0,1,1)$. The quartic implies
$2b-1=b^5$, so
\[
c=w_2+b=1+b^2+b^5,\qquad -\lfloor c\rfloor=-1.
\]
Its phase is $b^2+b^5=1-\delta_2-\delta_3$, so the carry at
$J=23$ is included.
In bit order $\varnothing,1,2,12,3,13,23,123$, the normalized heights are
\[
h_J+1=(0,1,1,2,1,2,1,2).
\]
Set
\[
A=(0,e_3),\qquad B=(1,e_3),\qquad C=(0,0),\qquad D=(1,0).
\]
The actual four-step cube-root row is
\begin{equation}\label{elp:eq:counter-row}
(\Gamma_J)=(A,B,C,D,C,D,C,D).
\end{equation}
Four parent words certify the independent values:
\begin{center}
\begin{tabular}{c c c c}
\hline
Cube base&Parent digits&Initial height&Four-step root\\
\hline
$(-1,0,1,1)$&\texttt{0100}&$b^2+b^5$&$A$\\
$(0,-1,1,1)$&\texttt{0101}&$b^2+b^4+b^5$&$B$\\
$(0,0,0,1)$&\texttt{1000}&$b$&$C$\\
$(1,-1,0,1)$&\texttt{1001}&$b+b^4$&$D$\\
\hline
\end{tabular}
\end{center}
The digits are written in parent-step order. The first two terminal root
heights are $b$, the last two are zero. In each case
\[
\text{initial height}=B(d)+b^4\,\text{(terminal height)},
\]
exactly as in
Proposition~\ref{elp:prop:windows}. Direct application of $M$ gives the
listed root positions; the colour updates give $0,1,0,1$. These exact
legal-root calculations certify the words without numerical sign tests.
The remaining equalities in \eqref{elp:eq:counter-row} follow from
four-step zero-jump synchronization.

In the old sheet, the merged intervals in the actual first coordinate are
\[
A:[-1,0],\qquad B:[0,1],\qquad C:[0,1],\qquad D:\{1\}.
\]
Consequently
\begin{equation}\label{elp:eq:counter-old}
x=(0,0,1,1),\qquad
\Lambda_{4,0}(x)=\{A,B,C\}
=\{(0,e_3),(1,e_3),(0,0)\}.
\end{equation}
In the new sheet $M\Sigma_0$, the merged intervals are
\[
A:[-1,1],\qquad B:[1,3],\qquad
C:[1,4],\qquad D:[3,4].
\]
Thus
\begin{equation}\label{elp:eq:counter-new}
\begin{split}
x'&=(3/2,0,1,1)=My,\qquad y=(0,1,1,-1/2),\\
\Lambda_{5,0}(y)&=\{B,C\}=\{(1,e_3),(0,0)\}.
\end{split}
\end{equation}

The natural fixed-base tie-collapse sends each new graph height
$h_J+|J|$ to $h_J$ and interpolates between the ordered levels. In this
example it collapses the interval from first coordinate one to two to
coordinate zero. It sends $x'$ to $x$ and therefore changes
\eqref{elp:eq:counter-new} into \eqref{elp:eq:counter-old}, adding the
genuine root $(0,e_3)$.

\begin{proposition}[Failure of automatic complete-label preservation]
\label{elp:prop:collapse-fails}
Four-step zero-jump synchronization does not make the natural fixed-base
vertical tie-collapse preserve complete root labels.
\end{proposition}
\begin{proof}
Equations~\eqref{elp:eq:counter-old}--\eqref{elp:eq:counter-new} provide
the stated counterexample, and \eqref{elp:eq:counter-row} satisfies the
four-step synchronization rule.
\end{proof}

The exact occurrence theorem is therefore available for the global
argument, and the three-label test has a genuine whole-edge PL
correspondence. The next subsection supplies the additional compatible
construction: its restrictions agree on every shared face, edge, and
endpoint, and its local regions have explicitly proved boundary
attachments. In particular it replaces the natural collapse above by
relative PL extensions on a shared skeleton. The later all-depth reading
and protected-interior sequence cannot be inferred from occurrence alone.

\subsection{A compatible PL opening of the stage-four plateaus}
\label{pl:sec:opening}

Equality of complete-label collections does not produce a compatible
geometric map. In particular, a point of a fine grid can have its only
coarse witness in an open edge, and separate choices on neighboring faces
need not agree on their common edge. We construct the maps on one shared
lower-dimensional skeleton first. The extensions across three-dimensional
blocks are made only after their regions and all their attaching sets have
been proved to be balls, disks, and arcs.

We start at stage four. The zero-jump synchronization and plateau theorem
proved above make every zero-height horizontal adjacency monochromatic
in its \emph{full fixed-integer root label}. This permits a PL map from
stage four to stage five. The same map then advances every higher stage.
The construction does not require a stage-three grid vertex to match a
stage-four grid vertex.

\subsubsection{One global interpolation and eight Boolean models}
\label{pl:subsec:models}

Use the coordinates and matrices of Section~\ref{sec:elp}. Write
$z=(z_1,z_2,z_3)$ and, for $p\in\mathbb Z^3$, put
\[
 h(p)=-\lfloor w\cdot p\rfloor,\qquad
 w=(b+b^2+b^3,b+b^2,b).
\]
For $0\le u\le1$, define the completed interpolating roof over the
horizontal cube $p+[0,1]^3$ by
\begin{equation}\label{pl:eq:global-roof}
 x_0=h(p)+u\sum_{j=1}^3(z_j-p_j),
\end{equation}
together with its outgoing vertical curtains. At $u=0$ this is
$\Sigma_0$. At $u=1$ it is $M\Sigma_0$, by
Lemma~\ref{elp:lem:roof}. The same lemma assigns to every new roof and
curtain the literal stage-four root of its old cube base. We denote the
completed roof by $S_u$.

Apply the single global shear $r=x_0-u\sum_jz_j$. In a chart centered
at an integer horizontal vertex $m$, subtract the common height
$h(m)-u\sum_jm_j$. The eight incident cubes have bases $m-\epsilon$,
$\epsilon\in\{0,1\}^3$, and normalized heights
\begin{equation}\label{pl:eq:height}
 h_\epsilon=|\epsilon|-
   \mathbf1_{\{\nu(\epsilon)\ge k\}},\qquad
 H_\epsilon(u)=h_\epsilon+u|\epsilon|,
 \qquad \nu(\epsilon)=\epsilon_1+2\epsilon_2+4\epsilon_3,
\end{equation}
for one $k\in\{1,\ldots,8\}$. Indeed
\[
 h(m-\epsilon)-h(m)
 =|\epsilon|-\mathbf1_{\{f+\delta\cdot\epsilon\ge1\}},
 \quad f=\{w\cdot m\},
 \quad \delta=(1-w_1,1-w_2,1-w_3).
\]
The exact inequalities
\[
 0<\delta_1<\delta_2,\qquad
 \delta_3>\delta_1+\delta_2,\qquad
 \delta_1+\delta_2+\delta_3<1
\]
were proved from the quartic above. They order the subset sums in strictly
increasing binary order. The indicator is therefore a final binary
segment. Equality belongs to its indicated side, so no additional
endpoint pattern is omitted.

For the local proof rescale horizontal lengths so that
$I_+=[0,1]$, $I_-=[-1,0]$, and put
\[
 Q_\epsilon=\prod_{j=1}^3
 \begin{cases}I_+,&\epsilon_j=0,\\I_-,&\epsilon_j=1.\end{cases}
\]
Let $v_j$ denote the $j$th coordinate vector in $\mathbb R^3$.
The entire fine block is
\begin{equation}\label{pl:eq:fine}
\begin{split}
 P_\epsilon(u)={}&\{H_\epsilon(u)\}\times Q_\epsilon\\
 &{}\cup\bigcup_{j:\epsilon_j=0}
 [H_\epsilon(u),H_{\epsilon+v_j}(u)]
       \times(Q_\epsilon\cap\{z_j=0\}).
\end{split}
\end{equation}
Every curtain is assigned to its lower Boolean vertex. Zero-length
curtains add only an already included face. Give two vertices the same
\emph{local color} precisely when they are connected by edges satisfying
$h_\epsilon=h_{\epsilon+v_j}$. For such a component $A$ set
\[
 R_A(u)=\bigcup_{\epsilon\in A}P_\epsilon(u),\quad
 B_k(u)=\bigcup_\epsilon P_\epsilon(u),\quad
 O_k(u)=B_k(u)\cap\{\max_j|z_j|=1\}.
 \tag{PL1}
\]
The actual stage-four root is constant on each local color by
Theorem~\ref{elp:thm:plateau}. It may identify different local colors.
Preserving every $R_A$ therefore preserves the actual root carrier,
without any assumption that a global root appears connectedly in this
one local chart.

\begin{lemma}[Elementary fine-block attachment]\label{pl:lem:fine-ball}
Every $P_\epsilon(u)$ is a PL three-ball. A rectangle with one or two
adjacent side strips, of possibly unequal heights, is a PL disk.
\end{lemma}
\begin{proof}
For the second assertion, attach the first strip along a boundary edge
of the rectangle. The second strip attaches along its bottom edge
together with its overlap with the first strip. This is one boundary
arc even if the strip heights differ. Zero-height strips are omitted.
The union is consequently a disk.

Translate the horizontal cube of $P_\epsilon$ to height zero and add
its outgoing curtain prisms one at a time. A new prism meets the
preceding union in its bottom rectangle together with at most two
adjacent side strips, whose heights are the appropriate minima.
This is the disk just proved. It lies in both boundaries, and the
unglued faces remain boundary faces. The elementary PL ball-gluing
lemma used in Section~\ref{sec:continuous} proves the assertion by
successive disk attachments.
\end{proof}

We record the ambient manifold fact needed for the boundary attachments.
In the globally sheared coordinates put
$\widehat h_u(p)=h(p)-u\sum_jp_j$ and
\[
 \mathcal U_u=
 \bigcup_{p\in\mathbb Z^3}
 [\widehat h_u(p),\infty)\times(p+[0,1]^3).
\]
The roof values are nonincreasing when any base coordinate increases.
Consequently $\mathcal U_u$ is an upper set in all four coordinates,
and its boundary is exactly the completed orthogonal roof.
At a base grid face, the vertical boundary interval runs from the
minimum to the maximum incident roof height; the outgoing intervals
in \eqref{pl:eq:fine} cover it, for example along any monotone Boolean
path between those extreme vertices.

A line in direction $(1,1,1,1)$ meets this boundary exactly once.
There cannot be two such points: adding a vector with all four
coordinates strictly positive to a point of the closed upper set
puts it in its interior. Existence follows either locally from the
finite roof pieces, or globally from
$\widehat h_u(p)=-(w+u(1,1,1))\cdot p+O(1)$ along that line.
Projection along this positive direction therefore gives local PL
graph charts: on each horizontal or curtain facet its inverse is
affine, and the finitely many local pieces agree on their faces.
Thus $S_u$ is a PL three-manifold.

Furthermore the carrier over a closed dual cube
$m+[-1/2,1/2]^3$ has boundary exactly its part over the cube boundary.
At a half-integer base coordinate there is no roof jump in that
coordinate, so its neighborhood in the orthogonal roof is a product
with an open interval in that coordinate. Cutting at one or more
such half-integer coordinates gives the usual PL half-space or
corner chart. Points over the open cube are interior. This proves
the boundary assertion without presuming that the whole carrier
is a ball.

The fine blocks have disjoint dense relative three-dimensional
interiors in this manifold. All intersections below are computed from
\eqref{pl:eq:fine}. In particular they are entire closed intersections,
including the artificial outer boundary. The displayed attachments lie
in both intrinsic boundaries; the assertions are also visible from
their explicit square and strip descriptions.

\subsubsection{Cut one: five regions and two fourfold points}
\label{pl:subsec:k1}

Here put $a=u$, $b_*=1+2u$, $c_*=2+3u$, and use the colors
\[
 A=\{000,100,010,001\},\quad B=\{110\},\quad
 C=\{101\},\quad D=\{011\},\quad E=\{111\}.
\]
Bit strings list coordinates, not their numerical binary indices.

First consider the auxiliary set $U_a$ consisting of the positive roof
cube at height zero, the three curtains from zero to $a$ on its lower
faces, and the three single-negative roof cubes at height $a$.
It is a PL ball. Attach the three curtains first: their attaching sets
are respectively one, two, and three adjacent faces of a prism, hence
disks. Each single-negative roof cube then attaches along its entire
square on the corresponding coordinate-zero plane. Its intersections
with earlier single-negative cubes are already in that square.
At $a=0$ omit the degenerate curtains and make these three attachments
directly to the positive cube.

The six exposed inner squares at height $a$ form the disk
\[
 D_*=\bigcup_{\{i,j,\ell\}=\{1,2,3\}}
 \{z_i=0,\ -1\le z_j\le0,\ 0\le z_\ell\le1\}.
\]
Each ordered choice of negative and positive coordinate occurs once.
To see the disk structure explicitly, its six squares have radial link
\[
 -v_1,\ v_2,\ -v_3,\ v_1,\ -v_2,\ v_3,\ -v_1.
\]
Each square contributes a two-edge outer arc, so $D_*$ is the cone
on a twelve-edge polygonal circle. These squares are exposed boundary
faces of $U_a$. Now
\[
 R_A(u)=U_a\cup(D_*\times[a,b_*])
\]
with the height understood in the second term. This is a ball by one
disk-collar attachment. Regions $B,C,D$ are a square times a polygonal
interval, consisting of a roof followed by its one outgoing curtain;
$E$ is a cube. Hence all five regions are balls.

For $L^-_{12}=(I_-\times\{0\})\cup(\{0\}\times I_-)$, the whole pair
intersections, up to permutation of coordinates, are
\begin{equation}\label{pl:eq:k1-pairs}
\begin{aligned}
 F_{AB}&=\{b_*\}\times L^-_{12}\times I_+,\\
 F_{BC}&=[b_*,c_*]\times I_-\times\{0\}\times\{0\},\\
 F_{BE}&=\{c_*\}\times I_-^2\times\{0\}.
\end{aligned}
\end{equation}
Thus the nine nonempty pairs are
$AB,AC,AD,BC,BD,CD,BE,CE,DE$; all are disks.
There is no $AE$ contact because $R_A$ has height at most $b_*<c_*$.
The first formula follows because contact between a single-negative
and a two-negative part forces height $b_*$ and one of the latter
negative coordinates to be zero. Two two-negative regions meet on
their common negative axis, giving the second formula. Contact with
$E$ forces height $c_*$. These observations also exclude every
additional point in the intersections.

The seven triple arcs are
\[
\begin{array}{c|l}
 ABC,ABD,ACD&\text{the three negative-axis intervals at height }b_*,\\
 BCD&[b_*,c_*]\times\{(0,0,0)\},\\
 BCE,BDE,CDE&\text{the three negative-axis intervals at height }c_*.
\end{array}
\]
The two fourfold points are $ABCD=(b_*,0,0,0)$ and
$BCDE=(c_*,0,0,0)$. All other higher contacts contain the absent pair
$AE$. Each pair disk's boundary consists of the displayed triple arcs
and its outer-boundary arcs. For example $AB$ has the two consecutive
inner axis arcs at $b_*$, $BC$ has its two horizontal axis arcs and
the inner vertical arc, and $BE$ has its two inner cube edges.
All other sides have a coordinate equal to $1$ or $-1$.
This specifies their actual boundary circles, not merely their nerve.

\subsubsection{Cut two: five disks and two proper arcs}
\label{pl:subsec:k2}

Use
\[
 A=\{000,010,001\},\quad B=\{100,110,101\},\quad
 C=\{011\},\quad D=\{111\},
\]
and set $a=1+u$, $b_*=1+2u$, $d=2+3u$.
Let $L^-=(I_-\times\{0\})\cup(\{0\}\times I_-)$ in $(z_2,z_3)$.
The five whole pair contacts are
\begin{equation}\label{pl:eq:k2-pairs}
\begin{aligned}
F_{AB}={}&\{a\}\times\{0\}\times I_+^2\\
 &{}\cup[a,b_*]\times\{0\}\times
       ((\{0\}\times I_+)\cup(I_+\times\{0\}))\\
 &{}\cup\{b_*\}\times\{0\}\times
       ((I_-\times I_+)\cup(I_+\times I_-)),\\
F_{AC}={}&\{b_*\}\times I_+\times L^-,\\
F_{BC}={}&[b_*,d]\times\{0\}\times L^-,\\
F_{BD}={}&\{d\}\times I_-\times L^-,\\
F_{CD}={}&\{d\}\times\{0\}\times I_-^2.
\end{aligned}
\end{equation}
The first is a disk: attach two adjacent strips to its bottom square,
then its two upper squares along the resulting top edges. At $u=0$
it is a flat three-square L. The other four are products of intervals
or a square. The absent pair is $AD$, since its possible common
base has $A$-height at most $b_*<d$. The only triple arcs are
\begin{equation}\label{pl:eq:k2-triples}
 E_{ABC}=\{b_*\}\times\{0\}\times L^-,
 \qquad E_{BCD}=\{d\}\times\{0\}\times L^-.
\end{equation}
They are disjoint proper arcs. The inner boundaries of $AB,AC$
are $E_{ABC}$, those of $BD,CD$ are $E_{BCD}$, and that of $BC$
is the union of both. Every other boundary portion is outer.

For completeness, these are whole intersections because the signs
force $AB$ onto $z_1=0$ and its three displayed sign quadrants.
In each open quadrant the roof height is forced; on each axis the
curtain intervals in \eqref{pl:eq:fine} give precisely the displayed
closed interval. Reading the other four pairs in the same way gives
their product formulas. Intersecting these five exact formulas gives
\eqref{pl:eq:k2-triples}, with no fourfold point.

The regions are balls by the following explicit attachments.
Regions $C,D$ are fine blocks. For $A$ use the order
$000,010,001$. The second block attaches along
\[
 \{r=u,z_2=0,z_1,z_3\in I_+\}
 \ \cup\ \{z_1=z_2=0,\ u\le r\le1+u,\ z_3\in I_+\}.
\]
The third attaches along its square
$r=u,z_3=0,z_1,z_2\in I_+$ with the two adjacent strips
\[
\begin{split}
 &z_1=z_3=0,\quad u\le r\le1+u,\quad z_2\in I_+,\\
 &z_2=z_3=0,\quad u\le r\le1+2u,\quad z_1\in I_+.
\end{split}
\]
These are disks by Lemma~\ref{pl:lem:fine-ball}.
For $B$ use $100,110,101$. The first attaching set is the square
$r=b_*,z_2=0,z_1\in I_-,z_3\in I_+$.
The next is its square $r=b_*,z_3=0,z_1\in I_-,z_2\in I_+$ together
with $z_2=z_3=0,b_*\le r\le d,z_1\in I_-$, again a disk.
Substitution in \eqref{pl:eq:fine} gives these entire attaching sets.

\subsubsection{Cut three: two disjoint contact disks}
\label{pl:subsec:k3}

Here
\[
 A=\{000,001\},\quad
 B=\{100,010,110,101,011\},\quad C=\{111\}.
\]
Set $a=1+u$, $b_*=1+2u$, $d=2+3u$.
For later use define the step arc, in $(r,s)$ coordinates,
\begin{equation}\label{pl:eq:step-arc}
 J_{\alpha,\beta}=
 (\{\alpha\}\times I_+)\cup([\alpha,\beta]\times\{0\})
                         \cup(\{\beta\}\times I_-).
\end{equation}
Let $L^+=(I_+\times\{0\})\cup(\{0\}\times I_+)$ in $(z_1,z_2)$.
The entire interfaces are
\begin{equation}\label{pl:eq:k3-pairs}
\begin{split}
 F_{AB}&=\{(r,z):(z_1,z_2)\in L^+,\ (r,z_3)\in J_{a,b_*}\},\\
 F_{BC}&=\{d\}\times
 ((I_-^2\times\{0\})\cup(I_-\times\{0\}\times I_-)
                         \cup(\{0\}\times I_-^2)).
\end{split}
\end{equation}
The first is a product of two arcs; the second comprises three
adjacent cube faces. Both are disks, their boundaries are entirely
outer, and they are disjoint. The missing pair $AC$ is empty.
Indeed on the positive axes in $(z_1,z_2)$ the $AB$ contact has
height $a$ for $z_3>0$, height $b_*$ for $z_3<0$, and interval
$[a,b_*]$ for $z_3=0$. Contact with $C$ forces its three lower
faces at height $d$. These sign and height constraints prove
\eqref{pl:eq:k3-pairs} and exclude other contacts.

Region $A$ is obtained by attaching $P_{001}$ to $P_{000}$ along
its square at $r=u,z_3=0,z_1,z_2\in I_+$ with its two adjacent
strips up to height $a$. Region $C$ is a fine block.
For the middle region use the order
\begin{equation}\label{pl:eq:k3-shell}
 P_{110},\ P_{100},\ P_{101},\ P_{010},\ P_{011}.
\end{equation}
The successive attaching sets after the first block are:
\begin{enumerate}
\item the square $r=b_*,z_2=0,z_1\in I_-,z_3\in I_+$;
\item the square $r=b_*,z_3=0,z_1\in I_-,z_2\in I_+$ with the
 strip $z_2=z_3=0,b_*\le r\le d,z_1\in I_-$;
\item the square $r=b_*,z_1=0,z_2\in I_-,z_3\in I_+$ with the
 strip $z_1=z_2=0,a\le r\le b_*,z_3\in I_+$;
\item the square $r=b_*,z_3=0,z_1\in I_+,z_2\in I_-$, followed by
 the rectangle $z_1=z_3=0,b_*\le r\le d,z_2\in I_-$, followed by
 the rectangle $z_1=z_2=0,b_*\le r\le d,z_3\in I_-$.
\end{enumerate}
The last three rectangles form a chain: consecutive rectangles share
a complete edge, while the first and third share only the already
included corner. This is a disk. All other attaching sets are a square
with one strip. Formula~\eqref{pl:eq:fine} gives the entire intersections
with the preceding union. At $u=0$ the strip of height $b_*-a$ vanishes
and the disk assertions persist. Thus all three regions are balls.

\subsubsection{Cut four: two step arcs bounding a planar strip}
\label{pl:subsec:k4}

Use
\[
 A=\{000,001\},\ B=\{100,101\},\
 C=\{010,011\},\ D=\{110,111\},
\]
and $a=1+u$, $b_*=1+2u$, $c_*=2+2u$, $d=2+3u$.
The five whole pair contacts are
\begin{equation}\label{pl:eq:k4-pairs}
\begin{aligned}
 F_{AB}&=\{z_1=0,z_2\in I_+,(r,z_3)\in J_{a,b_*}\},\\
 F_{AC}&=\{z_2=0,z_1\in I_+,(r,z_3)\in J_{a,b_*}\},\\
 F_{BD}&=\{z_2=0,z_1\in I_-,(r,z_3)\in J_{c_*,d}\},\\
 F_{CD}&=\{z_1=0,z_2\in I_-,(r,z_3)\in J_{c_*,d}\},\\
 F_{BC}&=\{z_1=z_2=0,(r,z_3)\in V\},
\end{aligned}
\end{equation}
where
\[
 V=([a,b_*]\times I_+)\cup([b_*,c_*]\times[-1,1])
                           \cup([c_*,d]\times I_-).
\]
The first four are products of arcs and intervals. The last is a
planar polygonal disk between the disjoint arcs $J_{a,b_*}$ and
$J_{c_*,d}$. The only triple contacts are these two arcs at
$z_1=z_2=0$, with respective labels $ABC$ and $BCD$.
Their endpoints are outer. There is no $AD$ contact and no fourfold
point. The inner-boundary pattern is exactly that described after
\eqref{pl:eq:k2-triples}; the other sides of the strip have
$z_3=\pm1$. On the four sign quadrants of $(z_1,z_2)$,
\eqref{pl:eq:fine} gives the first four formulas directly. On their
axes its overlapping height intervals give all of $V$, including
the complete vertical interval at $z_3=0$. Thus no lower-dimensional
piece has been omitted.

Each region has two fine blocks. For $A$ their entire intersection
is the square at $r=u,z_3=0$ with two adjacent strips up to $a$.
For $B$ it is the square $r=b_*,z_3=0,z_1\in I_-,z_2\in I_+$ with
the strip $z_2=z_3=0,b_*\le r\le c_*,z_1\in I_-$.
The description for $C$ interchanges $z_1,z_2$.
For $D$ it is the square $r=d,z_3=0,z_1,z_2\in I_-$.
All are boundary disks, proving the four region-ball assertions.

\subsubsection{Cut five: a middle ball between two disks}
\label{pl:subsec:k5}

Write $(r,x,y,z)$ for the four coordinates in this subsection and the next,
and set
\[
 s=1+u,\quad v=1+2u,\quad q=2+3u=s+v.
 \qquad s\le v<2s,\quad 2s-v=1.
\]
Subsets of $\{1,2,3\}$ denote negative coordinate directions.
In cut five the heights are
\[
\begin{array}{c|rrrrrrrr}
 \epsilon&\varnothing&1&2&12&3&13&23&123\\ \hline
 H_\epsilon&0&s&s&2s&s&v&v&q
\end{array}
\]
and the colors are
\[
\begin{gathered}
 A=P_\varnothing,\qquad C=P_{12}\cup P_{123},\\
 B=P_1\cup P_2\cup P_3\cup P_{13}\cup P_{23}.
\end{gathered}
\]
This description follows directly from
$H_\epsilon=(1+u)|\epsilon|-\mathbf1_{\{\nu(\epsilon)\ge5\}}$.
Let $T$ be the polygonal arc in $(r,z)$ with successive vertices
\[
 (2s,1),\ (2s,0),\ (q,0),\ (q,-1).
\]
Its middle segment may vanish at $u=0$. Directly from the roofs and
curtains, $C=I_-^2\times T$, so it is a ball; $A$ is a fine block.

To prove that $B$ is a ball, put $U_1=P_1\cup P_{13}$ and
$U_2=P_2\cup P_{23}$. The entire $P_1\cap P_{13}$ is
$I_-$ in coordinate $x$ times the arc
\[
 \{r=v,0\le y\le1,z=0\}\ \cup\
 \{y=0,v\le r\le2s,z=0\}.
\]
It is a disk, so $U_1$ is a ball; the symmetric argument applies to
$U_2$. Define
\[
 J=\{r=v,-1\le z\le0\}\cup\{z=0,s\le r\le v\}.
\]
The entire intersections with $P_3$ are
\[
\begin{split}
 U_1\cap P_3&=\{x=0,\ y\in I_+,\ (r,z)\in J\},\\
 U_2\cap P_3&=\{y=0,\ x\in I_+,\ (r,z)\in J\}.
\end{split}
\]
Thus $U_1\cup P_3$ is a ball. At $x=y=0$, the whole
$U_1\cap U_2$ is the planar disk
\[
 F=([s,2s]\times[0,1])\cup([v,q]\times[-1,0])
 \quad\hbox{in coordinates }(r,z).
\]
The rectangles meet along the interval $[v,2s]$ at $z=0$,
whose length is exactly one. The arc $J$ is a boundary arc of $F$.
The entire last attaching set is therefore
\[
 U_2\cap(U_1\cup P_3)
 =(\{x=y=0\}\times F)
    \cup(\{y=0,0\le x\le1\}\times J).
\]
The two disks meet in the full boundary arc $J$ at $x=0$,
so their union is a disk. This proves that $B$ is a ball.
At $u=0$ the vertical segment of $J$ disappears, but the joining
interval of $F$ still has length one; the argument is unchanged.

Let $K_+$ be the three lower faces of $[0,1]^3$, and let
$L^-=(I_-\times\{0\})\cup(\{0\}\times I_-)$ in $(x,y)$.
The whole contacts are
\begin{equation}\label{pl:eq:k5-pairs}
 F_{AB}=\{s\}\times K_+,\qquad
 F_{BC}=L^-\times T,\qquad F_{AC}=\varnothing.
\end{equation}
The first consists of three adjacent cube faces and the second is
a product of two arcs. Both are disks with entirely outer boundaries.
For the first equality, the three outgoing curtains of $A$ end on
the three singleton roofs of $B$ at height $s$.
For the second, horizontal signs force $(x,y)\in L^-$.
For $z>0$ the contact height is $2s$; for $z<0$ it is $q$.
At $z=0$ the curtain intervals $[s,2s]$ and $[v,q]$ overlap
and cover the entire intervening interval $[2s,q]$.
Finally $A$ has height at most $s$ and $C$ at least $2s$,
proving the absence of $AC$ and of triple points.

\subsubsection{Cut six: the reverse four-region geometry}
\label{pl:subsec:k6}

Keep $s,v,q$ from the preceding subsection. The heights are now
\[
\begin{array}{c|rrrrrrrr}
 \epsilon&\varnothing&1&2&12&3&13&23&123\\ \hline
 H_\epsilon&0&s&s&2s&s&2s&v&q
\end{array}
\]
and the four colors are
\[
\begin{gathered}
 A=P_\varnothing,\qquad B=P_1,\\
 C=P_2\cup P_3\cup P_{23},\qquad
 D=P_{12}\cup P_{13}\cup P_{123}.
\end{gathered}
\]
Only indices $23,123$ lie in the final binary segment. This proves
the description directly without reversing curtain ownership.

In $(r,y,z)$ let $W$ be the two-dimensional roof with height $s$
on $I_-\times I_+$ and $I_+\times I_-$, height $v$ on $I_-^2$,
and curtains from $s$ to $v$ on their shared edges.
This is a disk. Attach one mixed square, its curtain, and the
negative-negative square to form a folded rectangle.
The other mixed square and curtain attach along the boundary arc
consisting of an edge of the negative-negative square and the common
vertical interval at the origin. Thus this last attachment is also
along one arc. When $v=s$, omit the zero-length vertical interval.
Now $D=I_-\times(s+W)$, proving its ball structure.
Regions $A,B$ are fine blocks.

For $C$, use the order $P_2,P_{23},P_3$.
The first attaching set is $I_-$ in $y$ times the arc
\[
 \{r=v,0\le x\le1,z=0\}\cup
 \{x=0,v\le r\le2s,z=0\}.
\]
The intersection of $P_3$ with $P_{23}$ is its $y,z$-interchanged
version, denoted $E$. For $v>s$, the closure of the remaining strip
in $P_3\cap P_2$ is
\[
 R=\{y=z=0,\ 0\le x\le1,\ s\le r\le v\}.
\]
The remaining overlap of their $x=0$ curtains, from $v$ to $2s$,
is already in $E$. In all cases the entire attaching set is $E\cup R$.
For $v>s$ the two disks meet in the full boundary edge
$y=z=0,r=v,0\le x\le1$; for $v=s$ the rectangle $R$ is just that
edge. This proves that $C$ is a ball in all cases.

Let $L^+=(I_+\times\{0\})\cup(\{0\}\times I_+)$ in $(y,z)$.
The five entire interfaces are
\begin{equation}\label{pl:eq:k6-pairs}
\begin{aligned}
 F_{AB}&=\{r=s,x=0,(y,z)\in I_+^2\},\\
 F_{AC}&=\{r=s,x\in I_+,(y,z)\in L^+\},\\
 F_{BC}&=\{x=0,s\le r\le2s,(y,z)\in L^+\},\\
 F_{BD}&=\{r=2s,x\in I_-,(y,z)\in L^+\},\\
 F_{CD}&=\{x=0\}\times(s+W).
\end{aligned}
\end{equation}
The absent pair is $AD$. All five sets are disks.
The only triple arcs are $ABC$ and $BCD$, namely $L^+$ at
$x=0,r=s$ and $x=0,r=2s$. There is no fourfold point.
Their boundary pattern is the same as in cut two.

For the last equality in \eqref{pl:eq:k6-pairs}, on either mixed
$(y,z)$ quadrant, the $x=0$ curtain of $C$ ends at the roof of $D$
at height $2s$; on the negative-negative quadrant it ends at $q$.
On a shared edge, $D$ has its curtain from $2s$ to $q$, and the
two incident $C$-curtains cover that entire interval since $v<2s$.
This proves the whole $s+W$, including every edge and endpoint.
The first four formulas are direct interval intersections; signs
exclude any other possible point. Region $A$ has height at most
$s<2s$, proving $AD=\varnothing$. The triple formulas then follow
by intersecting the pair formulas. The inner boundary of $CD$ is
exactly its $L^+$ arc at height $2s$; the rest is outer.

\subsubsection{Cuts seven and eight}
\label{pl:subsec:k78}

For cut seven put $a=1+u$, $b_*=2+2u$, $c_*=2+3u$ and use
\[
 A=\{000\},\quad B=\{100\},\quad C=\{010\},\quad
 D=\{001\},\quad E=\{110,101,011,111\}.
\]
Region $A$ is its positive cube and three adjacent curtains, so
Lemma~\ref{pl:lem:fine-ball} applies.
Each of $B,C,D$ is a negative-coordinate interval times the
three-face lower boundary of a three-dimensional rectangular box;
that boundary is a disk, so these regions are balls.
The reflection $(r,z)\mapsto(c_*-r,-z)$ sends the single region
$E$ exactly to the auxiliary ball $U_u$ of cut one.
It is used only to prove this one region is a ball; it is not
asserted to preserve the curtain ownership of the entire chart.

The nine pair contacts have the same names as in cut one.
Their whole formulas, up to permutations, are
\begin{equation}\label{pl:eq:k7-pairs}
\begin{aligned}
 F_{AB}&=\{a\}\times\{0\}\times I_+^2,\\
 F_{BC}&=[a,b_*]\times\{0\}\times\{0\}\times I_+,\\
 F_{BE}&=\{b_*\}\times I_-\times
          ((\{0\}\times I_+)\cup(I_+\times\{0\})).
\end{aligned}
\end{equation}
These are squares, rectangles, and two-rectangle disks.
There is no $AE$ contact. The seven triple arcs are the three
positive-axis intervals at $a$, the vertical interval from $a$ to
$b_*$, and the three positive-axis intervals at $b_*$.
The two fourfold points are $ABCD=(a,0,0,0)$ and
$BCDE=(b_*,0,0,0)$. Signs force each contact to the displayed
axis or coordinate plane, and the roof and curtain intervals force
the displayed heights; conversely every such point is in both
closed carriers. This proves entire intersections and excludes
extras. Their boundary circles consist of the indicated triple
arcs and the remaining outer arcs, exactly as in cut one.

In cut eight every vertex has its own local color and
$H_\epsilon(u)=(1+u)|\epsilon|$. The affine map
\begin{equation}\label{pl:eq:k8-affine}
 (r,z)\longmapsto((1+u)r,z)
\end{equation}
carries every fine block, with all its faces, onto its target.
We will arrange the lower-dimensional outer maps to be this affine
map wherever there is no zero-height edge. No arbitrary-relative
extension assertion for this case is required.

\subsubsection{Relative extension after the geometry has been proved}
\label{pl:subsec:relative}

\begin{lemma}[Relative local extension]\label{pl:lem:relative}
Fix $k\in\{1,\ldots,7\}$ and $0\le u\le1$.
Suppose a PL homeomorphism $\psi:O_k(0)\to O_k(u)$ is prescribed
and maps each fixed outer base face to its counterpart.
On each such face require preservation of the components of that
face's own zero-height-edge graph; if the face has no zero edges,
require its canonical affine height map. Require the corresponding
facewise agreement on outer edges.
Then $\psi$ extends to a PL homeomorphism
\[
 \Psi:B_k(0)\longrightarrow B_k(u),\qquad
 \Psi(R_A(0))=R_A(u)\quad\hbox{for every local color }A.
\]
\end{lemma}
\begin{proof}
The preceding coordinate calculations have proved all region-ball,
whole pair-disk, triple-arc, and fourfold-point assertions before
any extension is used. They have also identified each intrinsic
boundary: a pair disk meets the outer part only in its displayed
boundary arcs, and the rest of its boundary consists of its listed
triple arcs. A triple arc ends either on the outer part or at one
of the listed fourfold points.

The boundary hypotheses supply the precise markings needed here.
Restriction of a local color to an outer face is a union of that
face's zero-edge components, because its zero edges are also edges
of the three-dimensional graph. Thus its whole color trace is
preserved. In a two-dimensional face with zero edges there are
exactly two local components, separated by a single proper arc,
as proved in the next subsection. Such a face has no competing
component of a two-color interface. In a face with no zero edges
the affine map preserves each fine block and all its intersections.
In particular, an outer endpoint of a three-color arc must lie
in a two-face with at least three local components, hence in a
zero-free two-face. It is therefore sent to the correct endpoint
by its prescribed affine map. It cannot lie over an outer base
edge, where at most two incident horizontal cubes occur.
This verifies the marked endpoint and boundary-piece matching
directly, without choosing a new witness.

Map the internal fourfold points, if present. Next map each triple
arc by a PL interval homeomorphism with its prescribed endpoints.
The outer boundary arcs and these maps give a homeomorphism of
the entire boundary circle of each pair disk: the coordinate
formulas specify their cyclic order and common endpoints.
Extend over each disk, once for each whole disk. The extensions
agree on every common arc. Finally, for each region ball, the
outer-boundary part and all its pair disks give a homeomorphism
of its full boundary sphere. Extend across the ball.
Disk charts, ball charts, and coning are now legitimate because
their required ball structures have already been proved by the
explicit attachments. The maps and their inverses agree on all
overlaps; finite closed-cover pasting proves the lemma.
\end{proof}

\subsubsection{The shared lower-dimensional skeleton}
\label{pl:subsec:skeleton}

The one-dimensional restriction of \eqref{pl:eq:fine} is a polygonal
interval. A positive jump has two colors and one distinguished
junction; use the canonical affine height map. A zero jump has
one color, and its newly inserted vertical segment only subdivides
that one interval. Map it by any PL interval homeomorphism with
the prescribed endpoints.

For a two-dimensional dual face the exact height words, in binary
order, are
\begin{equation}\label{pl:eq:2d-patterns}
 (0,0,0,1),\quad (0,1,0,1),\quad
 (0,1,1,1),\quad (0,1,1,2).
\end{equation}
This follows from the same ordered two-subset sums of $\delta$.
The first three have two zero-edge components. Their entire
common boundary is respectively the negative L arc at height
$1+2u$, the step arc $J_{1+u,1+2u}$, and the positive L arc at
height $1+u$. In the first case the three-cube color is formed by
attaching its three fine squares in L order; in the third use the
reverse L order, starting with the negative-negative square.
Each attachment is along one boundary interval, possibly folded
at a curtain corner. In the middle case each color is a domino
of two fine blocks attached along one interval.
Thus both color regions are polygonal disks in every case.
The displayed common arc is proper, with its two endpoints on
the outer boundary; each remaining boundary arc is outer.
An already prescribed boundary map extends first across this
common interval and then across the two disks.

In the fourth case all jumps are positive. Choose the canonical
affine map, including its restrictions to every edge.
To check compatibility in actual coordinates, choose any incident
cube base $p$. The map is
\begin{equation}\label{pl:eq:canonical-global}
 (x_0,z)\longmapsto
 \left((1+u)x_0+u\sum_jz_j
           -u\bigl(h(p)+\sum_jp_j\bigr),\,z\right).
\end{equation}
Across a positive-jump edge $p\leftrightarrow p-v_j$, the
quantity $h(p)+\sum_jp_j$ is unchanged. Hence this formula
is independent of the chosen incident cube and restricts to
exactly the canonical formula of each face, with the same
constant. It is the normalized map
\eqref{pl:eq:k8-affine} after the prescribed common shear and
origin changes. Thus every cut-eight three-block has exactly
its required affine boundary map.

\subsubsection{The global map and all higher stages}
\label{pl:subsec:global}

\begin{theorem}[Compatible fixed-root advance]\label{pl:thm:advance}
There is a PL homeomorphism $g:\Sigma_0\to\Sigma_0$ such that
\begin{equation}\label{pl:eq:advance}
 g(C_n(s))=C_{n+1}(s)
 \qquad(n\ge4)
\end{equation}
for every legal fixed integer root $s$.
The restrictions on all common faces, edges, and vertices agree.
\end{theorem}
\begin{proof}
Partition horizontal space into the dual cubes
\[
 Q_m=m+[-1/2,1/2]^3,\qquad m\in\mathbb Z^3,
\]
and lift their closed faces to $S_0$ and $S_u$.
Their intersections are precisely the lifts of their common
faces, because the base coordinates remain present in
\eqref{pl:eq:fine}. On $z_j=\pm1/2$, the three-dimensional
formula restricts literally to the two-dimensional model with
the corresponding bit fixed: the curtain $z_j=0$ does not
meet that outer face. The same observation applies to edges
and vertices. The proof above is valid after the horizontal
rescaling from $1$ to $1/2$.

Construct the map first on the dual vertices, then once on each
dual edge, and then once on each dual two-face by the preceding
subsection. Its restrictions to the boundary are fixed before
an extension is made. Preserve each lower face's own zero-edge
component, using the canonical affine map on a zero-free face.
Such a component is contained in a component of every incident
higher-dimensional graph. Thus each higher color restricted
to the face is a union of preserved lower colors. Together with
the canonical matching of all three-color endpoints, this
proves the full hypotheses of Lemma~\ref{pl:lem:relative}.
Apply that lemma inside each cut-one through cut-seven lifted
three-cube, relative to this already fixed outer map. In cut
eight use \eqref{pl:eq:canonical-global}.

All neighboring blocks have received exactly the same map on
their shared face, and its restrictions to their shared edges
and vertices were fixed still earlier. The closed covers are
locally finite. The maps and their inverses therefore glue to
a global PL homeomorphism $\Phi_u:S_0\to S_u$. This construction
preserves every local component carrier, hence every actual
stage-four root carrier.

For $u=1$, Lemma~\ref{elp:lem:roof} identifies these target
carriers as $MC_5(s)$, with the identical integer root $s$.
Consequently
\[
 g=M^{-1}\Phi_1,\qquad g(C_4(s))=C_5(s).
\]
This is the original stepped surface and the original parent
map; no translated or alternative central tile has been
substituted. For $n\ge4$, the unique-parent recursion gives
\[
 C_n(s)=\bigcup_{\pi^{\,n-4}(t)=s}C_4(t).
\]
Applying $g$ and the same recursion yields
\[
 g(C_n(s))
 =\bigcup_{\pi^{\,n-4}(t)=s}C_5(t)=C_{n+1}(s).
\]
Thus the same global map advances every higher stage. All
boundary restrictions are restrictions of that one map and
its iterates, so no later depth introduces a new independent
matching choice.
\end{proof}

\begin{corollary}[Uniform displacement]\label{pl:cor:displacement}
The advancing map can be chosen as above so that, in the ambient
coordinate sup norm,
\[
 \|\Phi_1(x)-x\|_\infty\le8,\qquad
 \|g(x)-Nx\|_\infty\le32
 \quad (x\in\Sigma_0).
\]
\end{corollary}
\begin{proof}
Both points lie over the same closed dual cube
$m+[-1/2,1/2]^3$. Thus each horizontal displacement is at most one.
The source height belongs to $[h(m),h(m)+3]$.
The normalized target height $H_\epsilon(1)$ is between zero and
six, including the curtains. Undoing the shear gives target height
in $[h(m)-3/2,h(m)+15/2]$. The first inequality follows.
Since $g=N\Phi_1$ and the matrix $N$ has sup operator norm four,
the second follows.
\end{proof}

\begin{corollary}[All finite-depth macro bodies]\label{pl:cor:all-balls}
For every legal fixed root $s$ and every $n\ge0$, the body
$C_n(s)$ is a PL three-ball. Its projected body on the contracting
space is also a PL three-ball.
\end{corollary}
\begin{proof}
The four stage-four prototypes are PL three-balls by the
explicit disk attachments in Section~\ref{sec:continuous};
their fixed-root translates have the same property.
For $n\ge4$, Theorem~\ref{pl:thm:advance} gives
$C_n(s)=g^{\,n-4}(C_4(s))$.
For completeness, the shallower levels require no additional recognition:
$C_0(i,0)$ is a unit three-facet, $C_1(0,0)$ is the lower boundary of
a unit four-cube, and $C_2(0,0)$ is a translate of the already proved
ball $C_3(1,0)$. For positive colours the unique-child identity reduces
the depth by one and the colour by one, up to translation. Together with
the four third-macro proofs, these observations cover depths zero through
three.
The projection of the stepped surface to the contracting space
is a PL homeomorphism, so it preserves this conclusion.
\end{proof}

\paragraph{Projected notation.}
If $P:\Sigma_0\to E$ is the standard projection homeomorphism onto
the contracting space, the advancing map there is
$g_E=P\circ g\circ P^{-1}$.
In the subsequent all-depth arguments, the same letter $g$ may
denote this projected homeomorphism; its ambient stepped-surface
version is the one used in
Corollary~\ref{pl:cor:displacement}.

\begin{remark}[Scope of the advancing construction]\label{pl:rem:scope}
The construction proves a compatible whole-body advance and its
all-depth iteration. It replaces an assertion of compatible
charts by explicit eight-pattern geometry and a relative
construction on the shared skeleton. The relative finite operation and the permanent-fixing endpoint are
proved in Sections~\ref{fo:section} and
\ref{finish:localization-section}. Source three-cell mesh decay and interior
injectivity of the canonical advancing limit are not asserted. Bounded displacement
from the expanding linear map alone does not imply these
properties.
\end{remark}

\section{Whole contact geometry and compatible wall subdivisions}\label{app:walls}

\subsection{Whole contacts from product envelopes and integer vertices}
\label{env:section}

We retain the main text's coordinates, parent map, and legal root layers.
The reduction below concerns entire cubical intersections, not just their
nonemptiness. It also explains exactly why replacing a cubical body by the
continuous polytope having the same integer vertices would be incorrect.
This reduction will supply the component and Euler arguments below.
The compatible advance in Section~\ref{pl:sec:opening} was constructed
independently of these whole-contact arguments.

\subsubsection{The correct envelopes}

Put
\[
 A=[0,1]^2,\qquad
 D=([0,1]\times[0,2])\cup([1,2]\times[-1,1]).
\]
In the coordinate pairs $(x_0,x_1)$ and $(x_2,x_3)$, define
\begin{equation}\label{env:envelopes}
\begin{aligned}
 P_0&=A\times D,\\
 P_1&=([0,1]\times[1,2])\times([-1,0]\times[0,2]),\\
 P_2&=([0,1]\times[1,2])\times([0,1]\times[-1,0]),\\
 P_3&=(\{0\}\times[1,2])\times[0,1]^2.
\end{aligned}
\end{equation}
For a root $s=(i,q)$ set $P_s=N^3q+P_i$.

The degenerate first-coordinate interval of $P_3$ is necessary. A full
four-cube envelope for colour three would contain the interior of the
three-label edge $(r,1,0,0)$, $0<r<1$, which lies on the stepped surface
but does not belong to $C_3(3,0)$.

\begin{proposition}[Exact envelope identity]\label{env:identity}
For every root $(i,q)$ legal in layer $T$,
\[
 C_3(i,q)=P_{(i,q)}\cap\Sigma_{b^3T}.
\]
\end{proposition}
\begin{proof}
The orientation-zero bases of the first three origin macros are
\[
\begin{array}{c|l}
i&\text{bases}\\ \hline
0&0,\ e_3,\ e_2-e_3,\ e_2\\
1&a_1,\ a_1+e_3,\qquad a_1=(0,1,-1,0)\\
2&a_2,\qquad a_2=(0,1,0,-1).
\end{array}
\]
Their full unit four-cubes have unions exactly $P_0,P_1,P_2$.

Let $F=T+\eta(q)$ be the total root height. All the displayed cube-base
heights are nonnegative, and their respective maxima satisfy
\begin{equation}\label{env:base-height-bounds}
\begin{aligned}
 w_2+b^3F&<w_2+b^3=w_1,\\
 b+b^3+b^3F&<b+b^3+b^3w_1=w_2,\\
 b^2+b^3+b^3F&<b^2+b^3+b^3w_2=b.
\end{aligned}
\end{equation}
Here the root windows are respectively $F<1,w_1,w_2$, and the last two
identities follow from the quartic. Thus all these bases have total
height less than $w_1$.

At physical layer $t=b^3T$, consider one such legal cube
$a+[0,1]^4$ at total base height
$0\le f<w_1$, and let $x$ lie in both that cube and the stepped surface.
Write $J=\{j:x_j=a_j\}$. The lowest incident cube at $x$ has base
$a-\sum_{j\in J}e_j$. The boundary description of the stepped surface
therefore gives
\begin{equation}\label{env:lowest-incident}
 f<\sum_{j\in J}\omega_j.
\end{equation}
If $0\in J$, the horizontal legal facet at $a$ already contains $x$.
Otherwise choose directions from $J$ successively. While the current
height is at least the selected $\omega_j$, subtract $e_j$ from the base.
Both bases stay legal, and the three-step roots agree by
Lemma~\ref{elp:lem:zero-jump}, since the higher height remains below $w_1$.
Eventually \eqref{env:lowest-incident} forces a remaining direction $j$
whose weight exceeds the current height. The lower facet in direction
$j$ is then legal and contains $x$. All previously subtracted coordinates
are upper coordinates of that facet. Its root is the original cube's root.

This proves that the stepped surface inside each of the first three
envelopes belongs to the corresponding macro. Conversely every macro
facet lies in one of these cubes: its horizontal facet has the same root
by three-step orientation synchronization
(Lemma~\ref{elp:lem:orientation}). For colour three,
$C_3(3,0)=P_3$ is the single horizontal facet in
\eqref{env:envelopes}, legal throughout its root window. Translation
proves the general identity.
\end{proof}

\begin{corollary}[Two planar factors]\label{env:factor-reduction}
Write $P_s=A_s\times D_s$. For every finite legal root set $L$,
\begin{equation}\label{env:whole-product}
 \bigcap_{s\in L}C_3(s)
 =
 \Sigma_{b^3T}\cap
 \left(\bigcap_{s\in L}A_s\right)\times
 \left(\bigcap_{s\in L}D_s\right).
\end{equation}
The first factor is a rectangle, an interval, a point, or empty; every
nondegenerate coordinate interval has length one. The second factor is
an intersection of integer translates of $D$, $1$-by-$2$ rectangles,
and unit squares.
\end{corollary}
\begin{proof}
Intersect the exact identities of Proposition~\ref{env:identity}.
\end{proof}

\subsubsection{Integer vertices recover the whole cubical body}

For a set $K\subset\mathbb Z^4$, let $\operatorname{Cub}(K)$ denote the
union of all closed unit cubical faces whose vertices all belong to $K$.
This operation includes zero-dimensional faces.

\begin{lemma}[The intersections are vertex-induced]\label{env:induced}
Every third macro, and every finite intersection of third macros, is the
full cubical complex induced by its integer vertices.
\end{lemma}
\begin{proof}
Put $\mathcal W=1+w_1+w_2+b$. Consider a unit open face with lower
integer base $a$, active coordinate set $I$, and fixed-coordinate set
$F=I^c$. If $h=t+\eta(a)$, the entire legal-facet star contains that face
exactly when
\begin{equation}\label{env:face-height}
 0\le h<\omega(F).
\end{equation}
Indeed its star intervals are
$[\omega(J),\omega(J)+\omega_j)$, for $j\in F$ and
$J\subset F\setminus\{j\}$. They lie in $[0,\omega(F))$ and cover it:
order the elements of $F$ and take the successive partial-sum intervals.
In particular an integer vertex $v$ belongs to $\Sigma_t$ precisely when
$0\le t+\eta(v)<\mathcal W$.

Since all weights are positive, all vertices of the given face belong
to $\Sigma_t$ exactly when
\[
 0\le h,\qquad h+\omega(I)<\mathcal W.
\]
This is \eqref{env:face-height}. The strict upper endpoint is essential.
Thus the stepped surface is vertex-induced.

The rectangular envelopes in \eqref{env:envelopes}, including the
degenerate one, have the same property. The integer vertices of the
nonrectangular factor $D$ are exactly
\begin{equation}\label{env:diagonal-vertices}
 0\le x_2\le2,\qquad -1\le x_3\le2,\qquad
 0\le x_2+x_3\le3.
\end{equation}
The induced unit squares have lower bases
$(0,0),(0,1),(1,-1),(1,0)$, precisely its four squares.
No extra edge occurs. The three integer vertical columns have height
ranges $[0,2],[-1,2],[-1,1]$; every horizontal edge between adjacent
columns belongs to the corresponding displayed rectangle, and every
vertical edge belongs to their union. Hence $D$ and $P_0$ are
vertex-induced as well.

An intersection of vertex-induced cubical complexes is vertex-induced.
Apply Proposition~\ref{env:identity}, then take finite intersections.
\end{proof}

Thus a whole contact is exactly $\operatorname{Cub}(K_L)$, where $K_L$
is obtained by intersecting integer coordinate boxes, one pair of
parallel bounds on $x_2+x_3$ from the colour-zero envelopes, and
\begin{equation}\label{env:strict-slab}
 0\le b^3T+\eta(x)<\mathcal W.
\end{equation}
No separate test of individual unit faces is needed for this
reconstruction; regularity of an entire macro contact is a further
question. This is a cubical
interpretation of the integer set, not the continuous polytope defined
by the inequalities. A diagonal lattice segment can induce two isolated
vertices, as the next example demonstrates.

\subsubsection{The two-point obstruction is separated by extra legal roots}

Set
\[
 q_*=(-1,0,1,-1),\qquad
 r=N^3q_*=(-1,-1,1,2),
\]
and put
\[
 p=(0,0,1,2),\qquad p'=(0,0,2,1).
\]
The entire contact is
\begin{equation}\label{env:two-points}
 C_3(0,0)\cap C_3(0,q_*)=\{p,p'\}.
\end{equation}
Indeed the first envelope factor is
$A\cap((-1,-1)+A)=\{(0,0)\}$ and the second is
\[
 D\cap((1,2)+D)=\{(1,2),(2,1)\}.
\]
Both points lie on the displayed lower facets of both macros.
Since $\eta(q_*)=b^2-1$, the simultaneous legal root-height window is
\begin{equation}\label{env:two-point-window}
 T\in[1-b^2,1).
\end{equation}

\begin{lemma}[Uniform separation throughout the height window]
\label{env:separating-roots}
For every $T$ in \eqref{env:two-point-window}, the legal roots
\[
 s=(1,q_*),\qquad s'=(1,q'),\qquad q'=(-1,1,0,0)
\]
satisfy
\[
 p\in C_3(s),\quad p'\notin C_3(s),\qquad
 p'\in C_3(s'),\quad p\notin C_3(s').
\]
\end{lemma}
\begin{proof}
Their total heights are
\[
\begin{aligned}
 T+\eta(q_*)&=T+b^2-1\in[0,b^2)\subset[0,w_1),\\
 T+\eta(q')&=T-b^4\in[1-b^2-b^4,1-b^4)
                    =[b+b^3,w_1).
\end{aligned}
\]
These intervals retain every endpoint with its correct strictness.

For $s$, the base $r+a_1=(-1,0,0,2)$ has
$p-(r+a_1)=(1,0,1,0)$, so its orientation-one facet contains $p$.
Its entire colour-one macro has $x_2\in[0,1]$, excluding $p'$.
For $s'$,
\[
 N^3q'=(0,-2,3,-1),
\]
and the orientation-zero facet at
$N^3q'+a_1+e_3=(0,-1,2,0)$ contains $p'$, with offset $(0,1,0,1)$.
Its entire macro has $x_2\in[2,3]$, excluding $p$.
The stated facets are among the explicit third-macro prototypes.
\end{proof}

\begin{corollary}[The occurring complete contacts are singletons]
\label{env:complete-singletons}
If $L$ is the complete stage-three label of $p$ or of $p'$, then its
whole intersection is respectively $\{p\}$ or $\{p'\}$.
\end{corollary}
\begin{proof}
The complete label contains both roots in \eqref{env:two-points} and
the appropriate root of Lemma~\ref{env:separating-roots}. The latter
excludes the other point.
\end{proof}

The same assertion holds under the common change
$q\mapsto q+u$, $x\mapsto x+N^3u$, and
$T\mapsto T-\eta(u)$, which preserves every total root height.
No root is independently renamed. Moreover the first-coordinate placement of this planar
two-point pattern is forced by common height. If the last-coordinate
displacement is $(1,2)$, overlap of the first-coordinate squares requires
$(r_0,r_1)\in\{-1,0,1\}^2$, while common legal colour-zero height requires
\[
 |r_0+w_1r_1+w_2+2b|<b^3.
\]
The minimum occurs at $(-1,-1)$ and equals
\[
 -1-w_1+w_2+2b=b^5-b^3=-b^3(1-b^2).
\]
Increasing either coordinate adds at least $w_1$ and produces a value
larger than $b^3$, since
$w_1+b^5-2b^3=b+b^2-b^3+b^5>0$.
Thus $(-1,-1)$ is the only placement. Swapping the roots treats the
opposite displacement.

\subsubsection{A pinched planar pattern is excluded by height}

The planar intersection
\begin{equation}\label{env:pinched}
 D\cap((0,1)+D)
 =
 ([0,1]\times[1,2])\cup([1,2]\times[0,1])
\end{equation}
is two squares meeting at one point. Connectedness alone would not make
it a disk. However it cannot arise from two legal colour-zero macros
with overlapping first-coordinate squares.

\begin{lemma}[Height excludes the vertical pinch]\label{env:pinch-excluded}
No such colour-zero pair has last-coordinate displacement $(0,1)$ or
$(0,-1)$.
\end{lemma}
\begin{proof}
For displacement $(0,1)$, common height would require
\[
 |r_0+w_1r_1+b|<b^3,\qquad r_0,r_1\in\{-1,0,1\}.
\]
Write $S=r_0+r_1$. The expression is $S+b-b^4r_1$.
If $S=0$, it is at least $b-b^4>b^3$, using
$b-b^3-b^4=b^2+b^5>0$.
If $S=-1$, its two possible values are
\[
 b-1=-(b^2+b^3+b^4),\qquad
 b-1+b^4=-(b^2+b^3),
\]
both below $-b^3$.
If $S\ge1$, it exceeds $b^3$; if $S\le-2$, it is below $-1$ and
hence below $-b^3$, because $b+b^4<1$.
Every case contradicts common height. Exchange the roots for the
opposite displacement.
\end{proof}

Thus one noncell pattern is prohibited by height, while another is
geometrically possible but is separated by additional legal labels.
Neither argument treats an arbitrary contact subfamily as an occurring
complete label.

\subsection{Connected whole contacts and separation of trace components}
\label{wc:section}

The distinction between a whole contact and one of its components is
essential for the finite refinement operation.  We prove that every
\emph{occurring complete label} has a connected whole contact.  Arbitrary
root families do not have this property: a single two-point obstruction
survives, and its two points necessarily have different additional labels.
The proof first treats the product geometry at depth three and then uses
common projections with connected fibres to pass to depth four.  The
projection argument is separate from exact occurrence; it does not use a
pointwise vertical collapse.

Fix a root layer $T$.  For a finite nonempty family $L$ of legal roots set
\[
 \mathcal C_{n,T}(L)=\bigcap_{s\in L}C_n(s),\qquad
 \mathcal E_{n,T}(L)=
 \{x\in\Sigma_{b^nT}:\Lambda_{n,T}(x)=L\}.
\]
Thus $\mathcal C_{n,T}(L)$ is the entire intersection; no component is
selected.  Legality always means $0\le T+\eta(q)<\omega_i$ for a root
$s=(i,q)$.  Every root address below is its fixed integer address.

\subsubsection{A planar reduction of every third-macro contact}
\label{wc:subsec:planar}

Write the first and last coordinate pairs as $(x_0,x_1)$ and $(x_2,x_3)$.
Put
\[
 A=[0,1]^2,\qquad
 A^-=(\{0\}\times[0,1])\cup([0,1]\times\{0\}),
\]
and
\[
 D=([0,1]\times[0,2])\cup([1,2]\times[-1,1]).
\]
The lower boundary arc $D^-$ has successive vertices
\[
 (0,2),\ (0,0),\ (1,0),\ (1,-1),\ (2,-1).
\]
The seven rules give the marked-product formulas
\begin{equation}\label{wc:products}
 C_3(i,0)=(A_i^-\times D_i)\cup(A_i\times D_i^-)
 \qquad(0\le i\le2),
\end{equation}
where
\[
\begin{array}{c|c|c}
i&A_i&D_i\\ \hline
0&[0,1]^2&D\\
1&[0,1]\times[1,2]&[-1,0]\times[0,2]\\
2&[0,1]\times[1,2]&[0,1]\times[-1,0].
\end{array}
\]
For the rectangles, the minus sign denotes their two lower coordinate
sides.  The colour-three body is the entire degenerate product
\begin{equation}\label{wc:colour-three}
 C_3(3,0)=(\{0\}\times[1,2])\times[0,1]^2.
\end{equation}
These formulas are the four unions in
\eqref{elp:eq:macro-prototypes}, with their two coordinate pairs grouped.
For $s=(i,q)$ translate the factors and their marked sides by the
corresponding coordinate pairs of $N^3q$, and denote them by $A_s,D_s$.
The exact envelope identity, Proposition~\ref{env:identity}, is
\begin{equation}\label{wc:envelope}
 C_3(s)=(A_s\times D_s)\cap\Sigma_{b^3T}.
\end{equation}
In colour three the whole degenerate envelope already belongs to the
surface.  No four-dimensional box is substituted for it.

\begin{lemma}[The planar component reduction]\label{wc:planar-reduction}
Suppose $\mathcal C_{3,T}(L)$ is nonempty and put
$A_L=\bigcap_{s\in L}A_s$ and $D_L=\bigcap_{s\in L}D_s$.
Its connected components correspond precisely to the connected components
of $D_L$.
\end{lemma}
\begin{proof}
If a colour-three root occurs in $L$, its full envelope lies on the
surface, so \eqref{wc:envelope} gives
$\mathcal C_{3,T}(L)=A_L\times D_L$.

Otherwise every $A_s$ is an integer unit square.  If $A_L$ has dimension
less than two, one of its coordinate intervals is a singleton $p$.
That value is the maximum of the lower endpoints and is therefore a lower
side of some $A_s$.  The full product $A_L\times D_L$ consequently lies
in $A_s^-\times D_s\subset C_3(s)\subset\Sigma_{b^3T}$.
Equation~\eqref{wc:envelope} again gives
$\mathcal C_{3,T}(L)=A_L\times D_L$.  The first factor is nonempty and
connected.

If $A_L$ has dimension two, all the integer unit squares coincide.
Call the common square $A$ and its lower pair of sides $A^-$.
Distributing \eqref{wc:products} gives the exact identity
\begin{equation}\label{wc:equal-squares}
 \mathcal C_{3,T}(L)
 =(A^-\times D_L)
  \cup\left(A\times\bigcap_{s\in L}D_s^-\right).
\end{equation}
In unit coordinates on $A$, use the homotopy
\begin{equation}\label{wc:retraction}
 (u,v)\longmapsto
 (u-\lambda\min(u,v),v-\lambda\min(u,v)),\qquad 0\le\lambda\le1.
\end{equation}
It fixes $A^-$ and retracts $A$ onto $A^-$.  Apply it only to the first
coordinate pair.  A point of \eqref{wc:equal-squares} outside
$A^-\times D_L$ has its last pair in every $D_s^-$, so the homotopy
stays in the whole contact.  It retracts that contact onto
$A^-\times D_L$ while preserving the last pair.  Each point is joined
within the contact to this product, and no such path changes its planar
component.  This gives exactly the asserted component correspondence.
\end{proof}

Each planar envelope is the cubical complex induced by its lattice
vertices.  For $D$ these vertices satisfy
\begin{equation}\label{wc:diagonal-bounds}
 0\le y\le2,\qquad -1\le z\le2,\qquad 0\le y+z\le3.
\end{equation}
Their induced unit squares have lower corners
$(0,0),(0,1),(1,-1),(1,0)$, and their induced edges are exactly the edges
of those squares.  Thus $D_L$ is induced on a set
\begin{equation}\label{wc:strip-set}
 K=\{(y,z)\in\mathbb Z^2:
 u\le y\le v,\ a\le z\le c,\ \ell\le y+z\le r\},
\end{equation}
with integer bounds.  If there is no colour-zero root, the diagonal
constraints are absent and $D_L$ is a rectangle.

\begin{lemma}[An integer strip of positive width]\label{wc:strip-connected}
If $r-\ell\ge1$, the unit-edge graph on a nonempty set
\eqref{wc:strip-set} is connected.  Hence its induced cubical complex is
connected.
\end{lemma}
\begin{proof}
The integer heights in column $y=j$ form the interval
\[
 I_j=[\max(a,\ell-j),\min(c,r-j)]\cap\mathbb Z.
\]
The nonempty column indices are consecutive, namely the integers in
$[u,v]\cap[\ell-c,r-a]$.  If $I_j,I_{j+1}$ are nonempty, their overlap is
nonempty because
\[
 \max(a,\ell-j)\le\min(c,r-j-1).
\]
Here $a\le r-j-1$ follows from nonemptiness of $I_{j+1}$;
$\ell-j\le c$ from nonemptiness of $I_j$; and
$\ell-j\le r-j-1$ from $\ell+1\le r$.
Vertical edges connect each column and a horizontal edge at any common
integer height connects adjacent columns.  Every cell meets the resulting
connected vertex graph.
\end{proof}

\begin{lemma}[The only disconnected planar intersection]
\label{wc:planar-exception}
Every nonempty disconnected $D_L$ is a translate of
$\{(1,2),(2,1)\}$.
\end{lemma}
\begin{proof}
Lemma~\ref{wc:strip-connected} leaves only $r=\ell$.  There is then no
unit edge, since a coordinate step changes $y+z$.  At least two lattice
points remain.  The extreme equal diagonal bounds must be furnished by
two colour-zero envelopes.  Translate one to $D$ and write the other as
$(p,q)+D$, with $p+q=3$.  Overlap of their bounding rectangles requires
$-2\le p\le2$ and $-3\le q\le3$.  Hence
\[
 (p,q)=(0,3),(1,2),(2,1).
\]
Intersecting their two defining rectangles gives
\begin{equation}\label{wc:three-planar-cases}
\begin{array}{c|c}
(p,q)&D\cap((p,q)+D)\\ \hline
(0,3)&\{(1,2)\}\\
(1,2)&\{(1,2),(2,1)\}\\
(2,1)&\{(2,1)\}.
\end{array}
\end{equation}
Only the middle case can be disconnected; further envelopes can only
remove its points.  These three possibilities follow from the displayed
extremal inequalities, not from a list of contact configurations.
\end{proof}

\subsubsection{Legality and the extra roots remove the two-point obstruction}
\label{wc:subsec:extra-roots}

\begin{proposition}[All disconnected third-stage contacts]
\label{wc:disconnected-classification}
Every nonempty disconnected $\mathcal C_{3,T}(L)$ has the form
\begin{equation}\label{wc:two-points}
 N^3q_0+\{p,p'\},\qquad
 p=(0,0,1,2),\quad p'=(0,0,2,1).
\end{equation}
The family $L$ then contains the two colour-zero roots at
$q_0$ and $q_0+q_*$, where $q_*=(-1,0,1,-1)$, and its common phase
$F=T+\eta(q_0)$ lies in $[1-b^2,1)$.
\end{proposition}
\begin{proof}
By Lemmas~\ref{wc:planar-reduction} and \ref{wc:planar-exception}, choose
the two colour-zero roots $q_0,q_1$ that furnish the middle case of
\eqref{wc:three-planar-cases}.  Write
\[
 N^3(q_1-q_0)=(r_0,r_1,1,2).
\]
Their first squares overlap, so $r_0,r_1\in\{-1,0,1\}$.  Their legal
root heights differ by a number strictly between $-1$ and $1$.
Since $\eta(N^3q)=b^3\eta(q)$, this says
\begin{equation}\label{wc:height-force}
 |r_0+w_1r_1+w_2+2b|<b^3.
\end{equation}
The expression inside the absolute value is smallest at $(-1,-1)$,
where it is $b^5-b^3$.  Increasing either coordinate adds at least $w_1$
and gives a value greater than $b^3$, since
\[
 w_1+b^5-2b^3=b+b^2-b^3+b^5>0.
\]
Thus $r_0=r_1=-1$, and multiplication by $M^3$ gives
$q_1-q_0=q_*$.  The first-square intersection is exactly $(0,0)$.
The entire contact is therefore \eqref{wc:two-points}; any additional
envelope retaining disconnectedness must retain both points.
Finally $\eta(q_*)=b^2-1$, so simultaneous legality of the two
colour-zero roots is exactly $1-b^2\le F<1$.
\end{proof}

\begin{theorem}[Connected whole third-stage contacts for complete labels]
\label{wc:third-connected}
For every root layer $T$, if $\mathcal E_{3,T}(L)$ is nonempty, then
$\mathcal C_{3,T}(L)$ is connected.
\end{theorem}
\begin{proof}
Suppose the whole contact is disconnected and use
Proposition~\ref{wc:disconnected-classification}.  Put
$q'=(-1,1,0,0)$.  The two additional roots
\begin{equation}\label{wc:separators}
 s=(1,q_0+q_*),\qquad s'=(1,q_0+q')
\end{equation}
are legal throughout the full half-open window $1-b^2\le F<1$:
\[
 F+\eta(q_*)=F+b^2-1\in[0,b^2),\qquad
 F+\eta(q')=F-b^4\in[b+b^3,w_1).
\]
The first root contains $N^3q_0+p$ and excludes $N^3q_0+p'$; the second
does the reverse.  Here is a direct entire-macro check.  With
$a_1=(0,1,-1,0)$, the first point lies in the orientation-one facet at
\[
 N^3q_*+a_1=(-1,0,0,2)
\]
with offset $(1,0,1,0)$.  Its macro has its full $x_2$ range in $[0,1]$,
which excludes $p'$.  The second point lies in the orientation-zero facet
at
\[
 N^3q'+a_1+e_3=(0,-1,2,0)
\]
with offset $(0,1,0,1)$.  Its full $x_2$ range is $[2,3]$, which excludes
$p$.  Restore the common translation $N^3q_0$ in both statements.

Neither root in \eqref{wc:separators} can belong to $L$, because the
whole contact of $L$ contains both points.  Each point nevertheless has
one of them as an additional legal label.  Neither point realizes $L$
as its complete label.  Thus $\mathcal E_{3,T}(L)$ is empty, proving
the contrapositive.  Both left endpoints of the legality windows are
included, so this argument loses no critical phase.
\end{proof}

\subsubsection{Equal horizontal projections at stages three and four}
\label{wc:subsec:projection}

Let $\operatorname{pr}(x_0,x_1,x_2,x_3)=(x_1,x_2,x_3)$.
The two objects compared are $C_3(s)\subset\Sigma_t$ and
$M C_4(s)\subset M\Sigma_{bt}$, with $t=b^3T$.
The root layer on each side is precisely $T$, since
$t/b^3=(bt)/b^4$.  We keep the common horizontal point $z$ fixed.

For clarity, recall the entire-fibre formulas of
Lemma~\ref{elp:lem:roof}.  Put $m=\lfloor z\rfloor$ and let
$F_z\subset\{1,2,3\}$ be its integer coordinates.  For $J\subset F_z$
write
\[
 h_J=-\lfloor t+w_1m_1+w_2m_2+bm_3-\omega(J)\rfloor,
 \qquad a_J=(h_J,m-\mathbf1_J),
\]
and let $\Gamma_J$ be the literal third parent root of the horizontal
facet at $a_J$.  Set $H_J=h_J+|J|$ and
\begin{equation}\label{wc:fibre-intervals}
\begin{split}
 I_J&=\left[h_J,
 \max\bigl(\{h_J\}\cup\{h_{J\cup\{j\}}:j\in F_z\setminus J\}\bigr)
 \right],\\
 I'_J&=\left[H_J,
 \max\bigl(\{H_J\}\cup\{H_{J\cup\{j\}}:j\in F_z\setminus J\}\bigr)
 \right].
\end{split}
\end{equation}
The old fibre has label $\{\Gamma_J:x_0\in I_J\}$ and the transformed
new fibre has label $\{\Gamma_J:x'_0-r(z)\in I'_J\}$, where
$r(z)=\sum_j(z_j-m_j)$.  This is a common scalar shear, not a change of
horizontal variables or integer roots.  The possible common integer
normalization of the $h_J$ also changes only the scalar coordinate.

\begin{lemma}[Equal whole-contact projections]\label{wc:equal-projections}
For every finite family $L$ of roots legal in layer $T$,
\begin{equation}\label{wc:projection-equality}
 \operatorname{pr}\mathcal C_{3,T}(L)
 =\operatorname{pr}\bigl(M\mathcal C_{4,T}(L)\bigr).
\end{equation}
More precisely, fix the horizontal point $z$ and put
$k=-\lfloor t+w\cdot m\rfloor$.  Normalize the old scalar coordinate
by subtracting $k$, and the transformed new scalar coordinate by
subtracting $k+r(z)$.  Every nonempty complete old label at an integer
level $s$ is exactly the new complete label at $2s$ or $2s+1$.
These comparisons retain the same literal integer root names.
\end{lemma}
\begin{proof}
Use the rank comparison in Section~\ref{subsec:elp-occurrence-calculation}
at the fixed horizontal point $z$. It gives inclusion of the new
label at $v$ in the old label at $\lfloor v/2\rfloor$ and equality of
the old label at an integer $s$ with the new label at $2s$ or $2s+1$.
Every old label at a real height is contained in the old label at its
floor, since all normalized old endpoints are integers. Hence a given
family $L$ is contained in an old label over $z$ exactly when it is
contained in a new one over the same $z$. This proves
\eqref{wc:projection-equality} without moving to a proper face.
\end{proof}

\begin{lemma}[Connected fibres on both sides]\label{wc:interval-fibres}
Every vertical section of $C_3(s)$ and every vertical section of
$M C_4(s)$ is empty or a closed interval.  The same is true of their
finite whole contacts.
\end{lemma}
\begin{proof}
All orientation-zero facets of one third macro have the same
first-coordinate height.  Hence all intervals $I_J$ carrying its root
have the same left endpoint and their union is an interval.

For the new intervals, the horizontal cube bases of a root, up to its
common integer translation, are
\begin{equation}\label{wc:roof-bases}
\begin{array}{c|l}
\text{root colour}&\text{horizontal bases}\\ \hline
0&(0,0,0),(0,0,1),(0,1,-1),(0,1,0)\\
1&(1,-1,0),(1,-1,1)\\
2&(1,0,-1)\\
3&(1,0,0).
\end{array}
\end{equation}
This is the orientation-zero part of the four explicit third-macro
formulas.  The cubes incident to $z$ have an index box with each coordinate
range either a singleton or two consecutive integers.  The nonempty
intersection of such a box with a row of \eqref{wc:roof-bases} is
face-connected.  Only the first row requires explanation.  In its last
two coordinates its adjacency graph is the path
\[
 (0,1)\;--\;(0,0)\;--\;(1,0)\;--\;(1,-1).
\]
The coordinate box spanned by any pair other than the two endpoints
contains their full path.  The two endpoints differ by two in their last
coordinate and cannot both lie in an incident index box.  Thus every
nonempty incident part of this path is connected.  The other rows are a
domino or a singleton.

For adjacent bases with the same root, the old heights agree.  If their
Boolean indices are $J,J\cup\{j\}$, the interval $I'_J$ reaches
$H_{J\cup\{j\}}$, which is the left endpoint of $I'_{J\cup\{j\}}$.
Their new intervals therefore overlap.  The connected index graph proves
that all new intervals carrying the root have a connected union.
Lemma~\ref{elp:lem:roof} proves that this union is the entire vertical
section, with the one common translation $r(z)$ restored.  Finally a
finite intersection of closed intervals is a closed interval or empty.
\end{proof}

\begin{lemma}[Compact connected-fibre projection]\label{wc:monotone}
A continuous surjection from a compact space to a connected Hausdorff
space, with connected fibres, has connected domain.  Such a map induces a
bijection of connected components whenever its domain is a finite
polyhedron.
\end{lemma}
\begin{proof}
A separation of the compact domain gives two disjoint nonempty compact
sets.  No connected fibre meets both, so their images would be disjoint
nonempty closed sets covering the target, a contradiction.  For the
second statement apply this argument to the inverse image of each target
component, which is compact and connected.  Conversely the image of a
connected component is connected.  Thus the components correspond.
\end{proof}

\begin{theorem}[Connected whole contacts at every required depth]
\label{wc:all-depth}
For every layer $T$, an occurring complete fourth-stage label has a
connected whole contact.  In the original zero-layer hierarchy the same
holds at every depth $n\ge3$.

Moreover the whole contacts $\mathcal C_{3,T}(L)$ and
$\mathcal C_{4,T}(L)$ of any finite legal family have corresponding
connected components, through their common horizontal projection.
\end{theorem}
\begin{proof}
If $L$ occurs at stage four, Theorem~\ref{elp:thm:occurrence} supplies
the same complete label with the same integer roots at stage three.
Theorem~\ref{wc:third-connected} makes the third contact connected.
Its projection is connected; Lemma~\ref{wc:equal-projections} identifies
this projection with that of the transformed fourth contact.
Lemmas~\ref{wc:interval-fibres} and \ref{wc:monotone} make the latter
contact connected.  Multiplication by $M^{-1}$ preserves connectedness.
Applying the component statement of Lemma~\ref{wc:monotone} to both
projections gives the last assertion, without any occurrence hypothesis.

At layer zero the fixed-root advancing homeomorphism of
Theorem~\ref{pl:thm:advance} carries every entire fourth-stage contact
onto the same-root contact at every later depth.  It also carries exact
complete-label loci onto exact complete-label loci, since membership in
every individual root carrier is preserved in both directions.
Occurrence and connectedness therefore transport.  Stage three was
proved directly.  No later-layer statement about that homeomorphism is
needed here.
\end{proof}

\subsection{Euler characteristic and connectedness from pair subfamilies}
\label{et:section}

The planar reduction controls arbitrary whole intersections, not only
occurring complete labels.  Its stronger consequences remove the need
for a separate global test that triples of disk neighbours have connected
intersection.

\begin{lemma}[A disconnected contact contains a disconnected pair]
\label{et:pair-obstruction}
At depth three, every nonempty disconnected finite whole contact contains
two named roots whose whole pair intersection is exactly that same
two-point set.  At depth four, and at every later depth in the zero-layer
hierarchy, a finite family with all its pair intersections connected has
connected or empty whole intersection.
\end{lemma}
\begin{proof}
The proof of Proposition~\ref{wc:disconnected-classification} selects the
two colour-zero roots attaining the equal extreme strip bounds.  Their
planar intersection consists of the two points in the middle row of
\eqref{wc:three-planar-cases}.  Legal height forces their first-square
intersection to be a point.  Their whole pair intersection is therefore
exactly \eqref{wc:two-points}, as is the original disconnected contact.
This proves the first assertion for the literal roots in the family.

Suppose a fourth-stage whole contact is nonempty and disconnected.
The component correspondence of Theorem~\ref{wc:all-depth} makes the
same-root third-stage contact disconnected.  Select the pair just
described.  Apply that component correspondence to the pair itself: its
fourth-stage intersection is disconnected as well.  This proves the
contrapositive of the second assertion at depth four.  The exact
fixed-root advancing homeomorphism transports the assertion to every
later zero-layer depth.
\end{proof}

\begin{lemma}[Planar components are contractible]\label{et:planar-collapse}
Every connected component of a nonempty planar envelope intersection
$D_L$ is contractible.  Consequently every connected component of
$\mathcal C_{3,T}(L)$ is contractible.
\end{lemma}
\begin{proof}
A zero-width strip gives isolated vertices, and a rectangle is
contractible.  It remains to consider the positive-width integer
box-strip complex of \eqref{wc:strip-set}.
At an integer column $j$, write its full vertical segment as
\[
 C_j=\{j\}\times[L_j,U_j],\qquad
 L_j=\max(a,\ell-j),\quad U_j=\min(c,r-j).
\]
The nonempty columns are consecutive.  Between columns $j,j+1$, the
entire induced complex is the rectangle, possibly an edge,
\[
 R_j=[j,j+1]\times
 [\max(L_j,L_{j+1}),\min(U_j,U_{j+1})].
\]
Its height interval is nonempty by Lemma~\ref{wc:strip-connected}.
These columns and intervening rectangles give the whole complex, because
an induced unit cell between two integer columns uses exactly their
common integer height interval.

Remove the last column by a strong deformation retraction.  First clamp
the portions of $C_{j+1}$ above and below its intersection with $R_j$
to the corresponding endpoints, fixing $R_j$ and all earlier columns.
Then retract $R_j$ horizontally onto its left-side interval in $C_j$.
The same construction applies when $R_j$ is one horizontal edge.
It removes the last column and the intervening strip while fixing the
preceding union pointwise.  Repeating leaves one vertical interval, which
contracts to a point.

For the third-stage contact use Lemma~\ref{wc:planar-reduction}.
In the degenerate first-factor cases it is a product with a contractible
interval or point.  In the full-square case the explicit strong
retraction \eqref{wc:retraction} reduces it to $A^-\times D_L$, with
$A^-$ an arc.  The retraction preserves each planar component.  Thus
each component of the entire contact is contractible.
\end{proof}

\begin{lemma}[Euler characteristic of an interval-fibre projection]
\label{et:interval-euler}
Let $X$ be a compact polyhedron in $\mathbb R\times\mathbb R^d$ and
$Y$ its projection on the second factor.  If every nonempty fibre is a
closed interval, including a singleton, then $\chi(X)=\chi(Y)$.
The assertion holds separately over each connected component of $Y$.
\end{lemma}
\begin{proof}
Take a finite polyhedral subdivision of $Y$ refining the projections of
all faces of $X$ and all loci where their affine endpoint functions
change order.  On each relatively open base cell $\sigma$, the lower
and upper fibre endpoints are affine functions $l_\sigma,u_\sigma$.
Refine once more so that either they coincide throughout $\sigma$ or
$l_\sigma<u_\sigma$ throughout it.  Such a finite subdivision exists
because $X$ is a finite union of polytopes and all functions involved are
piecewise affine.

If $\dim\sigma=d_\sigma$ and the fibre is a singleton, its inverse
image is one relatively open polyhedral cell of dimension $d_\sigma$.
Its contribution to the alternating cell count is
$(-1)^{d_\sigma}$.  Otherwise the inverse image splits into the two
endpoint graphs of dimension $d_\sigma$ and the open interval between
them, of dimension $d_\sigma+1$.  Their total contribution is
\[
 2(-1)^{d_\sigma}+(-1)^{d_\sigma+1}=(-1)^{d_\sigma}.
\]
This count is unchanged by a common triangulation of the finitely many
polyhedral pieces: the alternating count of the relative interior of a
polytope of dimension $r$ is $(-1)^r$.  Thus summing over all base cells
gives exactly the Euler characteristic of $Y$.  The total spaces $X,Y$
are compact, so these finite alternating counts are their usual Euler
characteristics.  A component of $Y$ is a compact subpolyhedron; applying
the same argument to its inverse image proves the final assertion.
\end{proof}

\begin{theorem}[Every contact component has Euler characteristic one]
\label{et:euler-one}
At every root layer $T$, every connected component of a nonempty whole
fourth-stage contact has Euler characteristic one.  The same holds for
all zero-layer depths $n\ge3$.  More precisely,
\begin{equation}\label{et:euler-components}
 \chi\bigl(\mathcal C_{4,T}(L)\bigr)
 =\chi\bigl(\mathcal C_{3,T}(L)\bigr)
 =\#\pi_0\bigl(\mathcal C_{3,T}(L)\bigr)
 =\#\pi_0\bigl(\mathcal C_{4,T}(L)\bigr).
\end{equation}
\end{theorem}
\begin{proof}
The common horizontal projection in
Lemma~\ref{wc:equal-projections} has interval fibres on each side by
Lemma~\ref{wc:interval-fibres}.  Apply Lemma~\ref{et:interval-euler}
to both projections, with the linear map $M$ restored on the fourth
contact.  Their Euler characteristics agree.  The third-stage component
is contractible by Lemma~\ref{et:planar-collapse}, so its Euler
characteristic is one.  The component correspondence in
Theorem~\ref{wc:all-depth} applies the same argument separately to each
component, proving \eqref{et:euler-components}.  The advancing
homeomorphism gives the later zero-layer assertions.
\end{proof}

\begin{corollary}[Triple connectedness without an escape test]
\label{et:triple-connected}
If three fourth macros have connected pair intersections, their
nonempty whole triple intersection is connected and has Euler
characteristic one.  In particular, if that intersection is contained
in a pair boundary circle, it is an arc or a singleton, and cannot be
the entire circle.  The same holds in later exact copies.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{et:pair-obstruction} and Theorem~\ref{et:euler-one}.
A connected nonempty subpolyhedron of a circle is a closed arc, a point,
or the circle.  The last option has Euler characteristic zero and is
excluded.
\end{proof}

\begin{remark}\label{et:no-escape-needed}
The preceding arguments use neither a catalogue of neighbour addresses
nor a connectivity assertion about the complement of three macros.
They control the actual entire named intersections directly.  The local
pair-germ calculation remains necessary to prove that a two-dimensional
whole pair is a manifold; Euler characteristic alone does not remove
pinches or attached arcs.
\end{remark}

\subsection{Local pair geometry without a pair catalogue}
\label{germ:section}

The Boolean charts distinguish local zero-edge components. A fixed
integer root can identify two such components, so their pair-disk
statements cannot be transferred to actual roots without checking those
identifications. The following argument supplies that check for every
legal root layer.

\subsubsection{The only extra identifications}

\begin{lemma}[Exceptional local plateau pieces]\label{germ:merges}
In a Boolean three-dimensional chart of the stage-four partition, the
actual integer-root colors are the local zero-edge colors, with at most
one additional identification. The possible identifications are
\[
\begin{array}{c|c}
\text{cut}&\text{identified Boolean indices}\\ \hline
1&13,23\\
7&1,2\\
8&13,23\ \text{or}\ 1,2.
\end{array}
\]
There is no extra identification in cuts two through six, and the two
listed identifications cannot occur simultaneously in cut eight.
\end{lemma}
\begin{proof}
The plateau theorem gives the horizontal cube bases of a normalized
color-zero macro as
\[
E_3=\{(i,j-i,k-j):i,j,k\in\{0,1\}\}.
\]
The other three footprints, up to translation and a fixed coordinate,
are the four-point path
\[
E_2=\{(j,k-j):j,k\in\{0,1\}\},
\]
a two-point interval, and a singleton. A Boolean chart restricts these
sets to a product of three two-element integer intervals.

Every such restriction of $E_2$, a two-point interval, or a singleton
is face connected when nonempty. For $E_2$, the two possible columns
have last-coordinate sets $\{0,1\}$ and $\{-1,0\}$. If both columns
remain and have a point at a common last coordinate, that coordinate
is zero and gives the connecting edge. If the restricting interval
does not contain zero, only one column remains.

For $E_3$, each fixed-$i$ restriction is an $E_2$ restriction and is
connected. If both $i$ values remain, the second-coordinate interval
can be reduced to $\{-1,0\}$ or $\{0,1\}$; any other interval retains
only one $i$ value. For $\{-1,0\}$, the two $i$ slices have a connecting
edge at second and third coordinates $(0,0)$ whenever the third
interval contains zero. If it does not contain zero and both slices
remain, the restriction is exactly
\[
\{(0,0,1),(1,-1,1)\}.
\]
For second interval $\{0,1\}$ the same argument gives the sole
disconnected possibility
\[
\{(0,1,-1),(1,0,-1)\}.
\]
Thus these two diagonal pairs are all the extra identifications.
Their integer chart centers are respectively
$m_+=(1,0,2)$ and $m_-=(1,1,-1)$, giving Boolean indices
$13,23$ and $1,2$.

Let $F\in[0,1)$ be the total height of this color-zero root, and put
$f=\{b^4F+w\cdot m_\pm\}$ in its normalized chart. The defect weights
are $\delta=(1-w_1,1-w_2,1-b)$ and the cut is determined by
$f+\delta\cdot\epsilon\ge1$.
For the upper diagonal,
\[
w\cdot m_+=1+2b-b^4.
\]
Before the fractional part wraps, $f\ge2b-b^4>1-b^4=1-\delta_1$,
so the cut is one. After wrapping,
$0\le f<2b-1=b^5<1-(\delta_1+\delta_2+\delta_3)$, so the cut is eight.
The last strict inequality is equivalent to $b^2>b^4$.

For the lower diagonal,
\[
w\cdot m_-=1+b^2-b^4,
\qquad b^2-b^4\le f<b^2.
\]
The only defect threshold in this interval is
$1-(\delta_1+\delta_2+\delta_3)$: it exceeds the lower endpoint by
$2b-1=b^5>0$, lies below the upper endpoint by $b^4-b^5>0$, and
the next threshold $1-\delta_2-\delta_3=b^2+b^5$ is above the interval.
Thus the cut is eight or seven, including the prescribed half-open
threshold convention.

For the exclusion of simultaneous identifications, fix the physical
chart center $m$. Its fractional phase is the single number
$f_m=\{b^4T+w\cdot m\}$. If $r=N^4q$ is a plateau placement and
$m=r_h+m_\pm$, then, since $r_0$ is integral,
\[
 f_m=\{b^4(T+\eta(q))+w\cdot m_\pm\}.
\]
The upper cut-eight phase window is $[0,b^5)$. The lower phase crosses
its cut-eight endpoint at root height $F=b$, so its cut-eight phase
window is $[b^2-b^4,b^2-b^4+b^5)$. These windows are disjoint:
$b^4+b^5<2b^4<b^2$, since $b^2<1/2$. They cannot describe the same
$f_m$. Finally two identifications of the same type at the same chart
center have the same horizontal placement. The condition
$0\le b^4T+\eta(r)<b^4<1$ then determines at most one integral
first coordinate $r_0$, so they are the same plateau. This proves that
at most one extra identification occurs.
\end{proof}

\subsubsection{All pair germs}

\begin{proposition}[Pair germs are surface germs or isolated points]
\label{germ:all-pairs}
For every two distinct legal fourth macros, every point of their
whole intersection has either a PL two-manifold neighborhood, possibly
with boundary, in that intersection, or an isolated-point neighborhood.
There are no one-dimensional-only germs and no pinched surface germs.
\end{proposition}
\begin{proof}
Use the explicit fine blocks $P_\epsilon(0)$ from
\eqref{pl:eq:fine}. At root layer $T$ the physical surface has layer
$t=b^4T$ and roof $h_t(p)=-\lfloor t+w\cdot p\rfloor$.
Over $m+(-1,1)^3$, the incident bases are exactly $m-\epsilon$ with
$\epsilon\in\{0,1\}^3$. An outgoing curtain in direction $j$ is on
$z_j=m_j-\epsilon_j$, which meets this open domain only if
$\epsilon_j=0$. Thus the eight-block formula, with unit lengths and
the common height $h_t(m)$ subtracted, includes every incident roof
and curtain on the open chart. Such charts cover the horizontal space,
including its integer coordinate planes and edges. Restrict the
displayed entire pair sets to these open domains before taking germs;
artificial chart boundaries cause no additional gluing issue.

Without extra root identifications, cuts one through seven have exactly
the pair disks proved in
\eqref{pl:eq:k1-pairs}, \eqref{pl:eq:k2-pairs},
\eqref{pl:eq:k3-pairs}, \eqref{pl:eq:k4-pairs},
\eqref{pl:eq:k5-pairs}, \eqref{pl:eq:k6-pairs}, and
\eqref{pl:eq:k7-pairs}. These formulas describe the entire intersections,
including their lower-dimensional parts.

In cut one an extra identification merges
$C=P_{13}$ and $D=P_{23}$ of that chart. The new contacts with
$A,B,E$ are respectively
\[
F_{AC}\cup F_{AD},\qquad F_{BC}\cup F_{BD},\qquad
F_{CE}\cup F_{DE}.
\]
In each case the two disks meet along exactly the entire proper boundary
arc $ACD$, $BCD$, or $CDE$ printed in the cut-one calculation.
Each union is therefore a disk. All other pairs are unchanged.
In cut seven, merging $B=P_1$ and $C=P_2$ gives
\[
F_{AB}\cup F_{AC},\qquad F_{BD}\cup F_{CD},\qquad
F_{BE}\cup F_{CE},
\]
glued along the entire proper boundary arcs $ABC$, $BCD$, and $BCE$.
Again these are disks. These statements use the actual triple arcs,
not a reversal of curtain ownership.

It remains to examine cut eight. Its roofs have heights
$H_\epsilon=|\epsilon|$, and each outgoing curtain has unit length.
Write $P_J$ for the fine block indexed by the subset $J\subset\{1,2,3\}$.
If $||J|-|K||\ge2$, the blocks do not meet. If the ranks differ by one
and the smaller subset is contained in the larger, their intersection
is the square at the upper height on the one differing coordinate
plane. If their equal ranks are one or two, their intersection is the
rectangle formed by the common signed coordinate interval times the
unit height interval. The only remaining distinct pairs are
\[
P_i\cap P_{\{j,k\}}=\{(2,0,0,0)\},
\qquad \{i,j,k\}=\{1,2,3\}.
\]
The signs force all three horizontal coordinates to zero, and the
closed height intervals $[1,2]$ and $[2,3]$ force height two.
This proves completeness of the disk-or-point list in the unmerged
cut-eight chart.

For the upper identification put $X=P_{13}\cup P_{23}$.
Its contact with $P_1$ is the nested square $P_1\cap P_{13}$ plus
the opposite-pair point $P_1\cap P_{23}$, which is already its corner.
The statement for $P_2$ is identical with indices exchanged.
Its contacts with $P_3,P_{12},P_{123}$ are, respectively, two squares,
two rectangles, and two squares glued along a full boundary edge.
For $P_3$ and $P_{123}$ the edge is the negative third-coordinate
interval at heights two and three; for $P_{12}$ it is the central
vertical interval from two to three. All are disks.
Its contact with $P_\varnothing$ is empty. All other pairs are unchanged.

For the lower identification put $Y=P_1\cup P_2$.
Its contacts with $P_\varnothing,P_3,P_{12}$ are, respectively,
two squares, two rectangles, and two squares glued along a full
boundary edge. The first and third common edges are the positive
third-coordinate interval at heights one and two; the middle one is
the central vertical interval from one to two.
Its contacts with $P_{13}$ and $P_{23}$ are each a nested square with
an already included opposite-pair corner. The contact with $P_{123}$
is empty. All other pairs are unchanged.
Lemma~\ref{germ:merges} excludes the simultaneous upper and lower
identification, which would otherwise join two squares only at a point.

We have exhausted every legal actual-root identification. Restricting
these entire disk or point sets to an open chart gives the claimed
local two-manifold or isolated-point neighborhoods.
\end{proof}

\begin{lemma}[A two-dimensional contact is a complete-pair contact]
\label{germ:complete-pair}
A whole pair contact contains a two-dimensional patch if and only if
that pair occurs as a complete label. Every such whole pair is connected
and is a compact PL two-manifold with boundary, with no isolated points.
Any remaining whole pair contact is a finite set of points.
\end{lemma}
\begin{proof}
Suppose the complete label at $x$ is exactly $\{s,t\}$.
Local finiteness gives a neighborhood meeting only these two macros.
The point lies on both boundaries: if it lay in the interior of one,
regular closedness of the other would contradict disjoint interiors.
In that neighborhood the boundary of the first macro is contained in
the second, because their union fills the neighborhood. Its PL sphere
boundary therefore supplies a two-dimensional contact patch.

Conversely, take a relative interior point of any two-dimensional
piece in a common triangulation of the two macros. It may be chosen
away from all lower-dimensional strata of the locally finite family.
The two balls occupy the two sides of their common open disk; equivalently
their glued local ball maps injectively into the ambient three-manifold
and has open image by invariance of domain~\cite[Theorem~2B.3]{Hatcher}. Thus no third macro can
contain the point without violating disjoint interiors and regular
closedness. The pair occurs as its complete label.

The whole contact is then connected by the already proved
complete-label connectivity theorem. By
Proposition~\ref{germ:all-pairs}, an isolated point would be a separate
component, while a two-dimensional patch is present. Hence there are
no isolated points. All remaining germs are two-manifold germs, proving
the compact PL surface assertion.
If there is no two-dimensional patch, all points are isolated by that
proposition. A finite cubical complex with this property is a finite
set of vertices.
\end{proof}

\paragraph{Consequences for the wall-recognition argument.}
Once the product-projection argument proves Euler characteristic one
for an occurring pair, Lemma~\ref{germ:complete-pair} makes that pair
a disk: it is a connected orientable compact PL surface with
$2-2g-\#\partial=1$, so $g=0$ and it has one boundary component.
Orientability follows since it is a surface in the boundary sphere
of either macro.

The point-only pairs need no separate displacement catalogue.
If an occurring complete label contains one, its whole intersection
is a connected subset of a finite point set, hence a singleton.
This is exactly the point-only alternative needed by the regular
wall-cell argument. It does not assert that a nonoccurring pair
must itself be connected or must itself define a cell.

\subsection{Whole disk faces, whole triple arcs, and the actual wall cells}
\label{wall:section}

We now combine the local pair calculation with the whole-contact
component and Euler arguments.  No list of pair displacements and no
escape-neighbour table is needed.  Work on the stepped surface, or in
its projected three-space; the projection is a fixed PL homeomorphism.

\begin{lemma}[A planar subsurface of Euler characteristic one]
\label{wall:planar-surface}
A connected compact PL two-manifold contained in a PL two-sphere and
having Euler characteristic one is a PL closed disk.
\end{lemma}
\begin{proof}
If it has no boundary, its inclusion is locally open in the sphere and
its image is also closed, so it is the entire sphere, of Euler
characteristic two.  Otherwise its boundary consists of finitely many
disjoint polygonal circles.  Each circle bounds, on the side opposite
the surface, an open disk by the planar PL Jordan--Schoenflies theorem
already used above; see \cite[\S2, Theorem 2.1]{Cairns}.
Connectedness puts the whole surface on its other side: a path to that
opposite side would have to cross the circle, whereas near each boundary
point the surface lies on only its prescribed side.
The opposite open disks are disjoint, since one containing another
boundary circle would contain a point of the surface.  They are precisely
the complementary components.  Hence a surface with $r$ boundary circles
is a sphere with $r$ disjoint open disks removed.  Additivity of Euler
characteristic along the boundary circles gives $\chi=2-r$.
Thus $r=1$, and the other side of that single polygonal circle is the
required closed PL disk.
\end{proof}

\begin{theorem}[All whole pair contacts]\label{wall:pair-disks}
Every nonempty whole intersection of two distinct legal fourth macros
is either a PL closed two-disk or a set of one or two isolated points.
It is a disk exactly when that pair occurs as a complete label.
An occurring complete label containing a point-only pair has a singleton
whole contact.  These conclusions hold at every legal root layer and
in every later zero-layer copy.
\end{theorem}
\begin{proof}
Lemma~\ref{germ:complete-pair} makes every occurring pair a connected
compact PL two-manifold, with no isolated points.  Its Euler
characteristic is one by Theorem~\ref{et:euler-one}.  It lies in the
boundary sphere of either macro, since macro interiors are disjoint.
Lemma~\ref{wall:planar-surface} therefore makes the entire contact a disk.

Every other pair is a finite point set by
Proposition~\ref{germ:all-pairs}.  The component correspondence of
Theorem~\ref{wc:all-depth}, together with the two-point classification
at depth three, bounds its number of components by two.  Hence it has
at most two points.  An occurring complete label has connected whole
contact by Theorem~\ref{wc:all-depth}; if it contains such a pair, this
is a nonempty connected subset of a finite point set and is a singleton.
The advancing homeomorphism transports all statements to later depths.
\end{proof}

\begin{lemma}[The exact interior of a whole pair disk]
\label{wall:pair-boundary}
The relative interior of a whole pair disk $B_s\cap B_t$ has exactly
the complete label $\{s,t\}$.  Its boundary consists exactly of the
points of that disk with additional names.
\end{lemma}
\begin{proof}
At a relative interior point, the pair disk is an open patch in the
boundary sphere of each of the two PL three-balls.  Their interiors lie
on opposite sides, since those interiors are disjoint.  Their union
therefore contains a neighbourhood of the point.  A third macro cannot
contain the point: regular closedness would place some of its interior
arbitrarily close to it, contradicting disjoint interiors.

Conversely suppose a boundary point of the pair disk had no additional
name.  Local finiteness would give a neighbourhood meeting only the two
macros, which must fill it.  Every nearby point of $\partial B_s$ is
then in $B_t$: approach it from the exterior of $B_s$ and use closedness
of $B_t$.  The pair disk would contain a neighbourhood of the given
point in $\partial B_s$, making that point a relative interior point,
a contradiction.
\end{proof}

\begin{lemma}[Local incidence of three or more names]
\label{wall:local-incidence}
At a point of a one-dimensional contact stratum there are exactly three
names.  Fourfold contacts are zero-dimensional.
At an arbitrary point with at least three names, three particular names
continue together in two local directions if and only if those are
exactly the complete names of the point.  With additional names they
continue in at most one direction.
\end{lemma}
\begin{proof}
Choose a common locally finite PL triangulation of the macros.  At an
interior point of a triangulation edge with three or more names, the
transverse circle is partitioned into one proper closed interval for
each incident macro.  There is one interval per macro because each is a
PL three-manifold with boundary along that edge.  The intervals have
disjoint interiors and cover the circle.  If four or more occurred,
two nonconsecutive macros would share the edge but no two-dimensional
sector there.  This would give a one-dimensional-only pair germ,
contrary to Proposition~\ref{germ:all-pairs}.  Thus there are exactly
three.  In particular no fourfold contact contains an open edge or a
higher-dimensional simplex, so every fourfold contact is zero-dimensional.

Now take any point with at least three names and its sufficiently small
spherical link.  Each incident macro gives a closed PL two-disk in the
link.  They have disjoint interiors and cover the link sphere.  A disk
pair has a single closed arc as its link intersection, because the point
is on the boundary of that pair disk by
Lemma~\ref{wall:pair-boundary}.  A point-only pair has empty link
intersection.  The endpoints of a link pair arc are three-sector
meetings, by the transverse-circle argument just given.  Triple link
intersections are therefore finite sets of such endpoints.

If there are exactly three names, all three link pairs must be arcs.
Otherwise the boundary circle of one link disk would have to be covered
by a single proper arc from the only other disk it meets, which is
impossible.  On the boundary circle of each disk, the two pair arcs
have disjoint relative interiors and cover the circle.  They are
complementary arcs with the same two endpoints.  Thus the triple
continues in exactly the two corresponding directions.

Conversely, if three names continue in two directions, their three pair
arcs have those same two endpoints.  The pair arcs on each link disk
have disjoint relative interiors, so together they form its entire
boundary circle.  Glue two of the link disks along their common arc;
their union is a disk whose boundary is the union of the two arcs to
the third disk.  The third disk occupies the other side of this boundary
circle and closes the link sphere.  No further macro disk can occur
in the link.  Hence those three names are the complete label.
\end{proof}

\begin{theorem}[Regular PL wall decomposition by whole named contacts]
\label{wall:regular}
The fourth-macro partition has a locally finite regular PL cell
decomposition whose relatively open cells are precisely the nonempty
complete-label loci.  The closure of each such cell is the entire
intersection of its names.  More explicitly:
\begin{enumerate}
\item A one-name locus is the interior of its macro three-ball.
\item A two-name locus is the relative interior of its whole pair disk.
\item A three-name locus is the open interior of its nondegenerate whole
      triple arc.
\item Every occurring label with at least four names has a singleton
      whole contact and is a vertex.
\end{enumerate}
The boundary of each closed cell is a finite union of the lower-dimensional
cells just described.  All restrictions are the actual inclusions in the
same ambient space.  The assertions transport under the fixed-root
advance and under the homeomorphisms already present in a refinement state.
\end{theorem}
\begin{proof}
The one-name assertion follows from disjoint interiors, regular
closedness, and local finiteness of the macro cover.  The two-name
assertion is Theorem~\ref{wall:pair-disks} and
Lemma~\ref{wall:pair-boundary}.

Consider a whole triple contact with a one-dimensional piece.  Each of
its pairs has a nonisolated point and must be a disk by
Theorem~\ref{wall:pair-disks}.  Lemma~\ref{et:pair-obstruction} makes
the whole triple connected.  It is contained in the boundary circle of
each pair disk, by Lemma~\ref{wall:pair-boundary}.  Its Euler
characteristic is one by Theorem~\ref{et:euler-one}; therefore it is a
closed arc, not a circle.  Lemma~\ref{wall:local-incidence} shows that
its interior points have exactly the three names and its endpoints have
additional names.  Conversely a point with precisely three names has
two local triple directions by that lemma, so belongs to such a
nondegenerate whole triple arc.  This proves the three-name assertion,
including the whole-contact closure statement.

For a complete label $L$ of at least four names, its entire intersection
lies in a fourfold contact and is therefore a finite set of points.
It is connected by Theorem~\ref{wc:all-depth}, so it is a singleton.
Because $L$ occurs, that unique point has exactly the label $L$.
This proves the vertex assertion without any classification of
nonoccurring point-only families.

It remains to verify that these strata give the claimed cell
decomposition, rather than just individual balls.  The boundary of a
macro is its finite PL two-sphere.  Every boundary point is a limit of
generic two-dimensional boundary points.  Such generic points are
incident to exactly two unit three-facets carrying different macro
names, and hence lie in pair disks containing that macro.  Local
finiteness and closedness show that these whole pair disks cover the
entire macro boundary.  Their boundary circles have additional names
exactly at the points stated in Lemma~\ref{wall:pair-boundary}.
The nonvertex points of those circles are the interiors of the whole
triple arcs just proved; the remaining points are vertices.  There are
only finitely many incident macros on a compact macro boundary, so these
are finite subdivisions.  The triple-arc endpoints are precisely the
vertices that occur on them, by Lemma~\ref{wall:local-incidence}.

Distinct complete-label loci are disjoint by definition.  The preceding
boundary descriptions show that each closed cell is attached by its
actual boundary inclusion, a homeomorphism onto a union of the lower
cells.  Intersections of closed cells are unions of those same lower
cells, since their points have the unique complete labels already
classified.  Thus the decomposition is regular and PL.  No independently
chosen point, no independent face parametrization, and no unproved
cell-correspondence extension is involved.  The exact advancing and state
homeomorphisms preserve membership in all whole macros and therefore
transport the entire labelled decomposition with its boundary restrictions.
\end{proof}

\begin{corollary}[Exact complete-parent refinement]
\label{wall:refinement}
Let the old whole cells in a refinement state be
$B_s=\rho^{-1}D_4(s)$.  Choose $\ell>0$ and an ambient homeomorphism
$e$ preserving every $B_s$ setwise.  Put
\[
 B'_u=e\rho^{-1}g^{-\ell}D_4(u),\qquad P(u)=\Pi_0^\ell(u).
\]
The complete old and new labels at every point satisfy the literal
fixed-root identity
\begin{equation}\label{wall:parent-labels}
 \Lambda_{\rm old}(x)=P\bigl(\Lambda_{\rm new}(x)\bigr).
\end{equation}
Consequently the entire new regular cell decomposition refines the old
one.  Every new relatively open cell lies in the single old relatively
open cell labelled by the image of its full label.  Its closure, the
whole named intersection, lies in that old cell's closure.  Restricting
this refinement to any shared old face, edge, or vertex gives the same
subdivision from either incident side.
\end{corollary}
\begin{proof}
The exact union and advancement identities give
\[
 g^\ell D_4(s)=D_{4+\ell}(s)
   =\bigcup_{P(u)=s}D_4(u).
\]
Thus each new whole macro is contained in its actual old parent.
For the stronger complete-label assertion, $x\in B_s$ is equivalent,
since $e$ preserves $B_s$ setwise, to
$g^\ell\rho e^{-1}(x)\in D_{4+\ell}(s)$.  The union identity makes
this equivalent to the existence of a new label $u$ at $x$ with
$P(u)=s$.  This proves \eqref{wall:parent-labels} in both directions;
no additional parent is introduced and no incident parent is omitted.

On a new complete-label locus the full set on the right is constant,
so that locus lies in the asserted old open cell. Taking closures and
using Theorem~\ref{wall:regular} proves the whole-contact containment.
Explicitly, for occurring labels put $Z_L=\bigcap_{s\in L}B_s$ and
$Z'_J=\bigcap_{u\in J}B'_u$. Then
\[
 Z_L=\bigcup_{L\subseteq P(J)}Z'_J,\qquad
 \partial_{\rm cell}Z_L=\bigcup_{L\subsetneq P(J)}Z'_J,
\]
where the unions range over occurring new labels. At a point with new
complete label $J$, membership in the old cell and its intrinsic
boundary is tested by containment and strict containment of $L$ in
$P(J)$, respectively. Passing to a new cell's closure preserves these
tests because names can only be added. Local finiteness on the compact
old cell makes both unions finite. Thus it is an actual subdivision by
the specified new cells, not the family of all new cells merely touching
that old closure.
All restrictions are intersections with the same ambient cells, so the
subdivision on a common boundary is identical from each incident side.
An inserted fine vertex may lie in the interior of an old edge or face;
no equality of original grid dimensions is required.
In an arbitrary state the regular cell structure is transported by its
homeomorphism. All Euclidean PL constructions are performed in the
canonical chart; no arbitrary state chart is assumed piecewise linear.
\end{proof}

\begin{remark}[Scope of the wall theorem]\label{wall:scope}
Theorem~\ref{wall:regular} supplies actual whole disk faces and their
compatible whole arc and point boundaries.  Every closed cell is identified with its entire actual-root intersection.  It does not itself perform the finite operation
\eqref{depth:finite-operation}: its mesh and interior-protection
requirements must still be obtained by the stated ambient refinement and
compression construction.
\end{remark}

\section{Descendant traces and bounded waiting}\label{app:waiting}

\subsection{A uniform nonseparation argument for descendant traces}
\label{depth:nonseparation-section}

We identify the stepped surface with the stable space through its proved
projection homeomorphism.  In integer-coordinate formulas we continue to
write $C_n(i,q)$; the advancing homeomorphism is understood to be
conjugated back to the stepped surface.  Thus it takes every whole
$C_n(i,q)$ onto $C_{n+1}(i,q)$ for $n\ge4$, with the same root name.

\subsubsection{The four children have disk sibling walls}

Put $I=[0,1]$ and define the planar disk and arc
\[
 D=(I\times[0,2])\cup([1,2]\times[-1,1]),\qquad
 L=(I\times\{0\})\cup(\{1\}\times[-1,0]).
\]
Let $B_i=C_4(i,0)$ and $P=C_5(0,0)=\bigcup_{i=0}^3B_i$.
The seven rules give
\[
 B_0=\bigcup_{i=0}^3C_3(i,0),\qquad
 B_i=(1,-1,0,0)+C_3(i-1,0)\quad(i>0).
\]
The individual balls were proved by the earlier product and disk-attachment
constructions.  Let $U$ denote the three upper faces of the cube
$I_{x_1}\times I_{x_2}\times[-1,0]_{x_3}$, namely the faces
$x_1=1$, $x_2=1$, and $x_3=0$.

\begin{lemma}[Entire sibling interfaces]
\label{depth:sibling-interfaces}
The six entire pair intersections $F_{ij}=B_i\cap B_j$ are
\begin{equation}
\begin{aligned}
F_{01}&=\{x_0=1,x_1=0\}\times D,\\
F_{02}&=\{x_0=1\}\times L_{x_1,x_2}\times[0,2]_{x_3},\\
F_{03}&=\{x_0=1\}\times U,\\
F_{12}&=[1,2]\times\{0\}\times\{0\}\times[0,2],\\
F_{13}&=[1,2]\times\{0\}\times L_{x_2,x_3},\\
F_{23}&=[1,2]\times I\times\{0\}^2.
\end{aligned}
\label{depth:sibling-pairs}
\end{equation}
Each is a PL two-disk.  The four entire triple intersections are
\begin{equation}
\begin{aligned}
T_{012}&=\{(1,0,0,t):0\le t\le2\},\\
T_{013}&=\{(1,0,y,z):(y,z)\in L\},\\
T_{023}&=\{(1,t,0,0):0\le t\le1\},\\
T_{123}&=\{(t,0,0,0):1\le t\le2\}.
\end{aligned}
\label{depth:sibling-triples}
\end{equation}
They are arcs with distinct outer endpoints, and each pair of these arcs
meets precisely at the fourfold point $(1,0,0,0)$.
\end{lemma}

\begin{proof}
For pairs with positive colours, translate the corresponding third-macro
product intersections by $(1,-1,0,0)$, obtaining the last three lines of
\eqref{depth:sibling-pairs}.

For the other three pairs, $B_0$ has roofs at $x_0=0$ and first-coordinate
range $[0,1]$, whereas the positive-colour balls have roofs at $x_0=1$
and range $[1,2]$.  A common point therefore has $x_0=1$.  The horizontal
footprint of $B_0$ is
\[
 E=(I\times D)\cup
       ([1,2]\times((-1,0)+D))
\]
in coordinates $(x_1,x_2,x_3)$, and its upper curtain rim is the union of
the negative boundary faces of $E$.  The three positive-colour footprints
are respectively
\[
       [-1,0]\times D,\qquad
       I\times[-1,0]\times[0,2],\qquad
       I^2\times[-1,0].
\]
Intersecting the negative boundary of $E$ with these sets gives,
respectively, $\{x_1=0\}\times D$, $L\times[0,2]$, and the three upper
faces $U$.  The coordinate intervals show both inclusions, including all
edges and corners; no additional component is omitted.  These are the
first three lines of \eqref{depth:sibling-pairs}.  Intersecting these
whole formulas gives \eqref{depth:sibling-triples} and the fourfold point.
\end{proof}

\begin{lemma}[Sibling wall and outer trace disks]
\label{depth:sibling-disks}
For every $i$, both
\[
 W_i=B_i\cap\bigcup_{k\ne i}B_k,
       \qquad D_i=B_i\cap\partial P
\]
are PL two-disks in $\partial B_i$.  Moreover
\[
 D_i=\overline{\partial B_i\setminus W_i},\qquad
 \operatorname{Int}_{\partial B_i}W_i\subset\operatorname{Int}P.
\]
At every later colour-zero branch the four children have this same
whole-interface pattern.  A positive-colour step has a single child
equal to its parent and makes no geometric subdivision.
\end{lemma}

\begin{proof}
The three disks $F_{ik}$ forming $W_i$ meet pairwise in three of the arcs
\eqref{depth:sibling-triples}.  These are boundary arcs of the respective
disks, share only their common endpoint $(1,0,0,0)$, and have distinct
other endpoints.  Glue two disks along their common arc.  The third
meets their union in its two boundary arcs joined at that common
endpoint, again one boundary arc.  Thus both attachments produce disks.
The boundary-arc assertions are visible directly in
\eqref{depth:sibling-pairs}: the arcs are rectangle sides, consecutive
sides of the displayed planar disk, or consecutive portions of the
boundary of the cubical corner disk $U$.

The other three balls also form a three-ball: attach a second along its
pair disk and the third along its two pair disks joined along their
common triple arc.  Consequently $P$ is the union of that ball and $B_i$
along the entire boundary disk $W_i$.  Their interiors are disjoint by
the legal-facet partition.  The boundary of this union meets $B_i$ in
the closure of the complement of $W_i$ in its boundary sphere.  This
complement is a PL disk by the planar polygonal Schoenflies theorem.
The interior of the gluing disk lies in the interior of the union.

At depth five and an arbitrary root placement, all four children are a
common translate of the displayed family, because
$C_n(k,q)=N^nq+C_n(k,0)$.  Apply the same advancing homeomorphism to the
entire family to obtain every later depth, retaining all boundaries
and whole intersections.  The single-child identity for a positive
colour is exactly the corresponding one of the seven rules.
\end{proof}

\subsubsection{The topological no-capture lemma}

\begin{lemma}[A disk child cannot disconnect an uncaptured interior wall]
\label{depth:no-capture-topology}
Let $V\subset P\subset R$ be regular closed PL three-balls.  Suppose
$D=V\cap\partial P$ is a PL two-disk in both boundary spheres, and
\[
       U=\partial P\setminus\partial R
\]
is nonempty and connected.  If $U\not\subset D$, then
$\partial V\setminus\partial R$ is nonempty and path connected.
\end{lemma}

\begin{proof}
Put $A=P\cap\partial R\subset\partial P$.  Since
$\operatorname{Int}P\subset\operatorname{Int}R$, the root trace on the
child is $V\cap\partial R=A\cap D$.  Therefore
\[
 \partial V\setminus\partial R
       =(\partial V\setminus D)\cup(D\cap U).
\]
The first set is an open disk.  The set $U$, being an open connected
subset of a PL two-sphere, is path connected.  For any $x\in D\cap U$,
choose a path in $U$ from $x$ to a point outside $D$.  Its initial
portion reaches $\partial D$ while staying in $D\cap U$.  At that exit
point a small collar of $\partial D$ in $\partial V$ joins the path
to $\partial V\setminus D$ without meeting $A$, because $A$ is closed
and the exit point is not in $A$.  Hence every such $x$ joins the open
disk, proving path connectedness and nonemptiness.
\end{proof}

The condition concerns the \emph{whole inherited interior wall}.  An
individual parent face may lie in one child; no per-face splitting claim
is used below.

\subsubsection{Two witnesses protect every inherited sibling wall}

Set
\[
 a_0=0,\quad a_1=e_3,\quad a_2=e_2,\quad a_3=e_1,
       \qquad \delta_i=N^5a_i,
\]
and put $X=(0,0,0,2)$, $Y=(1,-1,0,2)$.  Write
\[
 W_i'=C_{5+i}(i,0)\cap\bigcup_{k\ne i}C_{5+i}(k,0).
\]
\begin{lemma}[Four exact carry words supply both wall witnesses]
\label{depth:wall-witnesses}
For every $i\in\{0,1,2,3\}$,
\begin{equation}
       \delta_i+X\in W_i',\qquad
       \delta_i+Y\in W_i'\qquad(0\le i\le3).
       \label{depth:two-core-points}
\end{equation}
\end{lemma}

\begin{proof}
Put $A_i=\delta_i+X-e_1$.  The four required integer bases, exact
heights, and carry words are
\[
\begin{array}{c|c|c|c|c}
i&A_i&\eta(A_i)&\text{carry word of length }5+i
       &\text{terminal root}\\\hline
0&(0,-1,0,2)&b^4+b^5&00011&(2,0)\\
1&(0,-1,2,-1)&b^4+b^5+b^6&000111&(3,0)\\
2&(0,1,-1,0)&b^3&0010000&(0,0)\\
3&(2,-2,0,0)&b^3+b^8&00100001&(1,0)
\end{array}
\tag{NW}
\]
These are exact identities: the first two heights are respectively
$b-b^2-b^3$ and $b^2-b^3$, while the last is
$2(1-\omega_1)=2b^4=b^3+b^8$.  They follow from
$b+b^2+b^3+b^4=1$ and the displayed coordinates.

Here is a direct verification of the carry decisions, including their
strict endpoints.  Every suffix of each finite word in (NW) has value
less than one.  Indeed it has no four consecutive ones, and grouping
digits into blocks of four bounds each block by
$b+b^2+b^3=1-b^4$; the finite geometric sum is strictly below one.
If a current height is $u=b(d+u')$ with such a suffix value
$0\le u'<1$, then $d=0$ holds exactly when $u<b$.
Thus all four displayed words are the exact successive parent digits.
They start with zero, so $0\le\eta(A_i)<b$, and both facets
$[A_i,0]$ and $[A_i,1]$ are legal.  Iterating the integer parent rule
$q\mapsto Mq-de_0$ gives terminal base zero in all four rows.
A zero digit resets the colour to zero, and the final strings of ones
have lengths $2,3,0,1$.  Consequently both facets in each row have
the displayed terminal root, of colour $k_i=i+2\pmod4$.

The corner $\delta_i+X=A_i+e_1$ lies in $[A_i,0]$, and
$\delta_i+Y=A_i+e_0$ lies in $[A_i,1]$.  Both therefore belong to the
outside sibling $C_{5+i}(k_i,0)$, where $k_i\ne i$.
They also belong to the own parent: the forced colour-$i$ chain gives
\[
 C_{5+i}(i,0)=C_5(0,a_i)=\delta_i+C_5(0,0),
\]
and $X\in C_4(0,0)$, $Y\in C_4(1,0)$, both children of
$C_5(0,0)$.  The respective horizontal roof facets have bases $e_3$
and $(1,-1,0,1)$.  This proves both memberships in the whole sibling
wall and completes the four-row verification.
\end{proof}

\begin{lemma}[No child captures a whole inherited sibling wall]
\label{depth:no-capture-core}
For all $i,j\in\{0,1,2,3\}$,
\[
       W_i'\not\subset C_4(j,Na_i).
\]
\end{lemma}

\begin{proof}
After the $i$ forced steps from colour $i$, the parent is colour zero
with placement $a_i$, so its next children are $C_4(j,Na_i)$.
Each is $\delta_i+C_4(j,0)$.

The point $X$ is in $C_4(0,0)$ and is in no positive-colour fourth
macro: their first-coordinate range is $[1,2]$, whereas $X_0=0$.
The point $Y$ is in $C_4(1,0)$ and is not in $C_4(0,0)$, whose
second-coordinate range is $[0,2]$, whereas $Y_1=-1$.
These memberships follow, for example, from the respective horizontal
roof facets with bases $e_3$ and $(1,-1,0,1)$.
Together with \eqref{depth:two-core-points}, $Y$ excludes child zero
and $X$ excludes each positive-colour child.  This proves all sixteen
exclusions with the same two relative points.
\end{proof}

\begin{theorem}[Connected complement for every proper descendant trace]
\label{depth:uniform-nonseparation}
In the compatible base-four hierarchy, let $V$ be any proper descendant
of a root ball $R$.  Then
\[
       \partial V\setminus\partial R
\]
is nonempty and path connected.  Equivalently, the actual root trace
$V\cap\partial R$ has connected complement in the descendant sphere.
This assertion does not require the root trace itself to be connected.
\end{theorem}

\begin{proof}
Contract the forced single-child steps; they leave the physical body
unchanged.  The first genuine branch has the disk pattern of
Lemma~\ref{depth:sibling-disks}.  For each child, the complement of its
root trace is the intrinsic interior of its sibling-wall disk, so the
assertion holds there.

Suppose it holds for a current proper descendant $P$.  Its most recent
genuine branch supplied a sibling-wall disk $W\subset\partial P$.
The intrinsic interior of $W$ lies in the interior of that earlier
parent and therefore in $\operatorname{Int}R$.  Hence
\[
       \operatorname{Int}_{\partial P}W
             \subset U_P:=\partial P\setminus\partial R.
\]
If $P$ had colour $i$ at that last split, there are exactly $i$ forced
steps before the next colour-zero parent and then one branching step.
In the common chart obtained by $i+1$ advances, the old sibling wall is
the displayed $W_i'$ and a new child is $C_4(j,Na_i)$, up to a common
integer translation.  The equality of these charts is the exact
whole-body iteration identity; every translated prototype satisfies
the same exclusions because
$C_n(k,q)=N^nq+C_n(k,0)$.  More explicitly, if the last sibling
placement was $q$, the common translation is $N^{5+i}q$ and the next
child is
\[
 C_4(j,N^{i+1}q+Na_i)
     =N^{5+i}q+C_4(j,Na_i).
\]

Lemma~\ref{depth:no-capture-core} says that the whole $W$ is not
contained in the new closed child.  Since the disk $W$ is the closure
of its intrinsic interior, that interior is not contained in the child
either.  Thus $U_P$ is not contained in the child's trace disk on
$\partial P$.  Lemma~\ref{depth:no-capture-topology} proves connected
complement for that child.  Induction over genuine branches completes
the proof.  Nonemptiness persists because each new sibling-wall disk
has nonempty intrinsic interior inside its parent and hence inside $R$.
\end{proof}

The theorem supplies nonseparation for the marked-trace
analysis.  It does not prove bounded waiting for a \emph{connected}
trace.  The isolated-point example of Lemma~\ref{depth:bad-trace} shows
that connectedness cannot be inserted automatically, even at base four.

\subsubsection{A base-four trace which is not connected}
\label{depth:bad-trace-section}

The existence of a base-four advancing map cannot be used to declare all
later marked root traces good.  The following small example uses only the
seven rules and the exact parent map.

\begin{lemma}[An isolated point in an actual descendant trace]
\label{depth:bad-trace}
On the original stepped surface, the trace
\[
       C_4(0,0)\cap\partial_{\Sigma}C_6(0,0)
\]
is disconnected.  In particular, the point $p=(1,0,0,2)$ is isolated in
this trace.  The point $z=(0,0,2,-1)$ is another point of the trace.
\end{lemma}

\begin{proof}
At an integer vertex $p$, an incident facet base has the form
$p-\mathbf1_V$, where $V$ is a subset of the four coordinate directions
not including that facet's fixed direction.  It is legal precisely when
the corresponding Boolean edge crosses the threshold
$\eta(p)=1+2b$.  Every two-weight sum is below this threshold: the largest
is $1+\omega_1<1+2b$, because $\omega_1<1<2b$.  Every three-weight sum is
above it: the smallest is $\omega_1+\omega_2+b$, and
\[
       (\omega_1+\omega_2+b)-(1+2b)=b^2-b^4>0.
\]
Here $b>1/2$ follows by evaluating $X+X^2+X^3+X^4$ at $1/2$.
Consequently exactly the six two-element subsets $V$ occur, each giving
the two complementary facet directions.  Their exact parent data are
as follows; a root is written as $(\text{colour},\text{base})$.
\[
\begin{array}{c|c|c|c|c}
\text{facet base}&\text{directions}&\text{first six carry bits}
 &\pi^4&\pi^6\\\hline
(1,-1,-1,2)&0,3&010010&(0,(1,0,-1,1))&(0,e_2)\\
(1,-1,0,1)&0,2&100100&(1,0)&(0,0)\\
(1,0,-1,1)&0,1&101100&(2,0)&(0,0)\\
(0,0,-1,2)&1,3&001110&(2,e_3)&(0,0)\\
e_3&1,2&100000&(0,0)&(0,0)\\
(0,-1,0,2)&2,3&000110&(1,e_3)&(0,0)
\end{array}
\tag{BT}
\]
This is a six-row hand computation, not a completeness appeal to an
external catalogue.  To verify every carry decision, the six heights in
the displayed order have the exact finite expansions
\[
\begin{split}
 &b^2+b^5+b^7+b^8,\quad b+b^4,\quad b+b^3+b^4,\\
 &b^3+b^4+b^5,\quad b,\quad b^4+b^5.
\end{split}
\]
Their finite digit strings have no four consecutive ones.  Each suffix
therefore has value less than one: split it into blocks of four digits
and bound each block by $b+b^2+b^3=1-b^4$.  In the recurrence
$u'=u/b-d$, this proves that the displayed digit is zero exactly when
$u<b$.  Applying $q\mapsto Mq-de_0$, with a zero digit resetting the
parent colour to zero and a one digit increasing it by one, gives every
root in (BT).

The complete star of $C_4(0,0)$ at $p$ thus consists of just
$[e_3,1]$ and $[e_3,2]$.  The only incident legal facets outside
$C_6(0,0)$ are $[a,0]$ and $[a,3]$, where $a=(1,-1,-1,2)$.
Direct coordinate intersection gives
\[
       [a,i]\cap[e_3,j]=\{p\}
       \qquad (i\in\{0,3\},\ j\in\{1,2\}).
\]
In a sufficiently small neighbourhood of the integer vertex, no unit
facet not incident with $p$ occurs.  A boundary point of the finite
facet union $C_6(0,0)$ must also meet an outside legal facet.  Hence its
intersection with $C_4(0,0)$ in this neighbourhood is precisely $\{p\}$.
Both an inside and an outside facet contain $p$, so $p$ really lies on
the root boundary.

Finally the seven-edge path with colours
$0\to0\to1\to0\to0$ gives the facet
$[(0,0,1,-1),0]$ in $C_4(0,0)$; it contains $z$.
This facet is also in $C_6(0,0)$, since the origin root has a two-step
colour-zero descendant at the origin.  The facet
$[(0,-1,2,-1),0]$ also contains $z$ and is legal, because its height is
$b^2-b^3=b^4+b^5+b^6$.  Its six carry bits are $000111$, giving root
$(3,0)$ under $\pi^6$, so it is outside $C_6(0,0)$.
Thus $z\in C_4(0,0)\cap\partial_\Sigma C_6(0,0)$ and $z\ne p$.
The isolated point $p$ proves that this trace is disconnected.
\end{proof}

This actual disconnected trace is compatible with the bounded
waiting rule proved below: the rule selects a later good descendant,
rather than declaring every trace connected.

\subsubsection{No-capture alone does not imply connected-trace waiting}
\label{depth:waiting-countermodel-section}

The following is an abstract PL countermodel to a proposed inference,
\emph{not} a counterexample in the four-letter Rauzy hierarchy.  It shows
that disk traces at individual branches, connected complements, and
noncapture of the inherited wall do not by themselves produce a bounded
wait for a connected root trace.

\begin{proposition}[A persistent two-cap descendant path]
\label{depth:waiting-countermodel}
There is a nested path of PL three-balls in a root ball such that every
one-step parent-boundary trace is a disk and every noninitial inherited
interior wall is not wholly captured, while all but the first root
traces are disconnected.  The repeated subdivisions can have the same
four-child pair-disk/triple-arc incidence pattern as a genuine branch.
\end{proposition}

\begin{proof}
Use ordinary three-dimensional coordinates $(x,y,z)$ and put
\[
\begin{aligned}
 R&=[-2,2]^2\times[-1,1],\\
 Q&=[-1,1]\times[-2,1]\times[-1,1],\\
 P_n&=[-1,b_n]\times[-1,1]^2,
       \qquad b_n=-1+2^{1-n}\quad(n\ge0).
\end{aligned}
\]
Thus $P_0=[-1,1]^3$ and
$P_{n+1}\subsetneq P_n\subset Q\subset R$.

The trace $Q\cap\partial R$ consists of its two $z$-end faces joined
by its $y=-2$ side face.  It is a disk: two rectangles attached to the
two opposite edges of a third rectangle give a disk.
The trace $P_0\cap\partial Q$ consists of the five faces of $P_0$
other than its $y=-1$ face.  Likewise
$P_{n+1}\cap\partial P_n$ consists of the five faces of $P_{n+1}$
other than its new right-hand face $x=b_{n+1}$.  The complement of one
face interior in a cube sphere is a closed disk, so all these one-step
traces are disks.

The inherited wall $\partial Q\setminus\partial R$ is connected:
its faces $x=-1$, $y=1$, $x=1$, with the root-boundary edges removed,
form one open disk.  Its portions on $x=\pm1$ with $y<-1$ are not
contained in $P_0$. The immediate sibling wall of $P_0$ in $Q$ is its
$y=-1$ face; $P_1$ omits the part of that face with $x>0$.
For $n\ge1$, the immediate sibling wall of $P_n$ in $P_{n-1}$ is its
right face $x=b_n$, which $P_{n+1}$ omits entirely. Thus the inherited
whole-wall no-capture condition holds at every applicable step.
The complement of the root trace in each $\partial P_n$ is its connected
open side annulus.

Nevertheless the complete root trace is exactly
\[
       P_n\cap\partial R
       =([-1,b_n]\times[-1,1])\times\{-1,1\}.
\]
It has two disjoint nonempty rectangular components for every $n$.
The same descendant, if designated colour zero, can therefore remain
bad indefinitely despite all the preceding topological properties.

Here is an explicit four-child realization of every repeated step.
Set $a=b_{n+1}$, $b=b_n$, and $S=[-1,1]^2$ in the $(y,z)$-plane.
Choose the three boundary points
\[
       p_1=(-1,-1),\qquad p_2=(1,-1),\qquad p_3=(0,1).
\]
Partition $S$ into the three polygonal sectors obtained by coning its
three intervening boundary arcs from $o=(0,0)$; denote them by
$S_1,S_2,S_3$.  They are explicitly a triangle and two convex
quadrilaterals.  Each pair meets in the radial interval to its shared
boundary point, and the threefold intersection is $\{o\}$.
Take the four children
\[
       C_0=P_{n+1},\qquad
       C_j=[a,b]\times S_j\quad(1\le j\le3).
\]
They cover $P_n$ with disjoint interiors.  The entire pair contacts are
$\{a\}\times S_j$ and the rectangles
$[a,b]\times(S_j\cap S_k)$.  The entire triple contacts are the
intervals $\{a\}\times(S_j\cap S_k)$ and the interval
$[a,b]\times\{o\}$.  The fourfold contact is the single point
$(a,o)$.  All children are balls, and their outer parent traces are
disks: for $j>0$ that trace is the end polygon
$\{b\}\times S_j$ with the collar
$[a,b]\times(S_j\cap\partial S)$ attached along one boundary arc.
This verifies the incidence pattern directly.

The step $Q\to P_0$ has the identical realization after exchanging
the normal coordinate with $y$ and reversing its direction.  If a
four-child realization is also desired for $R\to Q$, its complementary
closed region $\overline{R\setminus Q}$ is $W\times[-1,1]$, where
\[
 W=([-2,-1]\times[-2,2])\cup([-1,1]\times[1,2])
                       \cup([1,2]\times[-2,2]).
\]
The three rectangles glue along two boundary intervals, so $W$ is a PL
disk.  Its common boundary arc with the cross-section of $Q$ runs
\[
 (-1,-2),\ (-1,1),\ (1,1),\ (1,-2).
\]
A PL marked-disk chart sends this arc to one edge of a square: prescribe
the boundary-circle homeomorphism and extend across the disk by the
usual planar disk chart.  Its product with the $z$-interval identifies
the complement with a cube and the whole interface with one cube
face.  Pulling back the same three-sector product subdivision gives
the six pair disks, four triple arcs, and one fourfold point just
verified above.  Thus the initial steps introduce no different
four-child incidence phenomenon.
\end{proof}

The actual seven-edge height recurrence excludes this persistent
two-ended geometry by Theorem~\ref{cw:thm}. Its bounded wait is an
arithmetic conclusion, separate from the nonseparation theorem; the
abstract local incidence pattern above does not imply that conclusion.

\subsubsection{A boundary-supported isotopy cannot create interior protection}
\label{pl:subsec:safe-fixed}

\begin{lemma}[Safe is invariant under fixing the protected set]
\label{pl:lem:safe-fixed}
Let $B$ be a closed ball in the ambient space, let
$K\subset\operatorname{Int}B$, and let $\{V_s\}$ be a family of cells.
If an ambient homeomorphism $e$ satisfies $e(B)=B$ and
$e|_K=\mathrm{id}$, then, for every $x\in K$ and every $s$,
\[
 x\in e(V_s)\ \Longleftrightarrow\ x\in V_s,\qquad
 e(V_s)\subset\operatorname{Int}B
 \Longleftrightarrow\ V_s\subset\operatorname{Int}B.
\]
Consequently
\[
 \forall x\in K\ \exists s:\ x\in e(V_s)\subset\operatorname{Int}B
 \quad\Longleftrightarrow\quad
 \forall x\in K\ \exists s:\ x\in V_s\subset\operatorname{Int}B.
\]
\end{lemma}
\begin{proof}
The first equivalence follows from $e^{-1}(x)=x$.
An ambient homeomorphism carries interiors to interiors, so
$e(\operatorname{Int}B)=\operatorname{Int}B$; applying $e^{-1}$
proves the second equivalence. The quantified assertion follows.
\end{proof}

Thus a correction supported near the root boundary and disjoint from
$K$ can preserve protection already obtained, but cannot create Safe
where it previously failed. The same statement applies to the endpoint
of any such supported isotopy. It does not preclude a protection
construction whose correction moves points of $K$ before the later
permanent-fixing stage.

\subsection{Connected traces after bounded waiting}
\label{cw:section}

Use the seven edges, $M,N,b,\omega,\eta,C_n$ and
$\pi_t$.  We work at base four. A selection means the choice of a child
at a colour-zero parent. An intervening positive-colour step makes no
selection. Call a node good for a fixed root $R$ if its intersection
with $\partial R$ is empty or path connected.

\begin{theorem}[Bounded waiting]\label{cw:thm}
On every branch below every legal root, for each integer $m\geq0$ there
is a good node at a relative depth in $[m+4,m+20]$.
Its trace has nonempty path-connected complement in the node sphere.
The conclusion holds for every legal layer and after any common
homeomorphic change of coordinates.
\end{theorem}

Here are the two facts behind the bound.
\begin{enumerate}
\item Seven consecutive selections of colour zero give an interior node.
\item Suppose a positive colour $i$ is selected at depth at least four.
The very next selection is good if it is $0,2$ or $3$.  If $i=1$ the
next selection is good also when it is $1$.
\end{enumerate}
Thus in a consecutive run of bad selections the initial zeros have
bounded length. After a positive selection the only possible bad
transition is from $2$ or $3$ to $1$, and from $1$ there are none.
No assumption is made about the connectivity of an arbitrary trace.

\subsubsection{Marks and two short lists of possible offsets}

At relative depth $n$, use the chart in which the node is a fourth
macro and the root is an $(n+4)$-macro. In this chart every other
fourth macro is exterior precisely when its $n$-step parent differs
from the root. The trace is the union of the node's intersections
with all these exterior macros. Indeed the inside macros cover the
root, the outside macros cover its closed exterior, and both assertions
on the boundary follow from local finiteness, disjoint interiors and
regular closedness. We can equally well use exterior macros at a
coarser depth by replacing each of them with its exact union of
descendants in the current chart. This is the seven-edge finite-union
identity with the actual parent marks retained.

These facts apply at any layer. At root layer $T$, a depth-$r$
descendant of $(i,a)$ has address $(j,N^ra+p)$, where $p$ is its address
for the same edge word starting at $(i,0)$. In a chart at depth $n\ge r$
its entire body is
\[
 C_{n+4-r}(j,N^ra+p)
       =N^{n+4}a+C_{n+4-r}(j,p).
\]
Thus subtracting $N^{n+4}a$ identifies the root and all specified
descendants with their zero-root copies at layer zero. Their intrinsic
ball boundaries are preserved. The zero-layer advance compares these
finite nested patches at different depths. In each single chart,
the exterior is read using the actual legal ancestor marks and total
heights in that chart, with the original half-open windows.

Write $t$ for the total height at the centre base, and $q$ for the
displacement of another base, so its total height is $t+\eta(q)$.
At depth $n\geq4$ the mark is independent of the legal colour over a
base. Moreover two legal bases at unit distance have the same mark.
The first assertion is cube-base synchronization after three steps.
For the second, the only possible difference is $\pm e_j$ with
$j>0$, since two heights in $[0,1)$ cannot differ by $1$.
Apply the four-step zero-jump synchronization lemma to the higher
base. In using these identities, an intermediate base only needs to
be legal in colour zero. It need not meet the centre.

We give the arithmetic for the small offset lists used below. A contact
of fourth macros in any common legal root layer implies a third-macro
corner contact with the identical integer root names. Indeed, take the
complete label at a fourth-macro common point and apply the all-layer
complete-label occurrence theorem (Theorem~\ref{elp:thm:occurrence}).
The identical complete label occurs at stage three. The resulting
intersection is a nonempty cubical complex and therefore contains an
integer corner. The same implication from any macro depth $r\ge3$
follows from Proposition~\ref{elp:prop:occurrence-all-depth} by successive
reductions. These implications use neither a real-tile contact nor a
density or limiting argument, and are valid at the original root layer.

Let $c$ denote the centre colour, $k$ the other colour and $d=N^3q$.
The third-macro boxes $[\ell^i,u^i]$ give the
necessary inequalities
\begin{equation}\label{cw:bounds}
 \ell^c-u^k\le d\le u^c-\ell^k,\qquad
 -b^3s<d_0+\omega_1d_1+\omega_2d_2+bd_3<b^3\omega_k
 \qquad(0\le t<s).
\end{equation}
No diagonal or corner-cap test is needed here. For reproducibility, the
entire rounding calculation is below. A string is a vector in coordinate
order, with letters $\mathtt a,\mathtt b,\mathtt c,\ldots$ denoting
$-1,-2,-3,\ldots$ respectively. A string of colour indices in a separate
column denotes a set. For each of the first three coordinates take the
indicated integer interval. With
$z=d_0+\omega_1d_1+\omega_2d_2$, the only possible last coordinate is
\[
       h=1+\left\lfloor(-b^3s-z)/b\right\rfloor.
\]
Keep it if it is in the fourth interval and $z+bh<b^3\omega_k$.
The width is $b^2(s+\omega_k)<1$. Here are all eight substitutions in
this one-integer test. In the two right columns an entry lists all
surviving $d$'s, split for space only.
{\scriptsize\setlength{\arraycolsep}{2.5pt}
\[
\begin{array}{c|c|cccc|l|l}
c& k&d_0&d_1&d_2&d_3&\multicolumn{2}{c}{d}\\ \hline
0&0&[-1,1]&[-1,1]&[-2,2]&[-3,3]&
\mathtt{a002\ a02a\ 0a02\ 0a2a\ 0000}&\mathtt{002c\ 1ab3\ 1a00\ 1a2c\ 11ab}\\
0&1&[-1,1]&[-2,0]&[0,3]&[-3,2]&
\mathtt{ab31\ a002\ a02a\ 0a02}&\mathtt{0000\ 002c\ 1a00\ 1a2c}\\
0&2&[-1,1]&[-2,0]&[-1,2]&[-1,3]&
\mathtt{a002\ a02a\ 0000\ 1a00}&\\
0&3&[0,1]&[-2,0]&[-1,2]&[-2,2]&\mathtt{0000}&\\ \hline
1&0&[-1,1]&[0,2]&[-3,0]&[-2,3]&
\mathtt{a002\ a1b3\ a100\ a2c3\ a2a0\ 00b3\ 0000\ 01c3}&
\mathtt{010b\ 02c1\ 02ab\ 10b1\ 100b\ 11c1\ 11ab\ 12ca}\\
1&1&[-1,1]&[-1,1]&[-1,1]&[-2,2]&
\mathtt{aa12\ a002\ a100\ 0a02\ 0000}&\mathtt{010b\ 1a00\ 100b\ 11ab}\\
1&2&[-1,1]&[-1,1]&[-2,0]&[0,3]&
\mathtt{a002\ a1b3\ a100\ 00b3}&\mathtt{0000\ 1ab3\ 1a00\ 10b1}\\
1&3&[0,1]&[-1,1]&[-2,0]&[-1,2]&\mathtt{0000\ 10b1}&
\end{array}
\tag{W1}
\]
}
Here $s=b^7$ for $c=0$ and $s=\omega_1$ for $c=1$.
For example in the $c=1,k=0$ row, fixing $(d_0,d_1)=(1,1)$
and taking $d_2=-3,-2,-1,0$ gives the surviving pairs
$(-3,1),(-1,-2)$. All comparisons in (W1) may be done by reducing
powers with $b^4=1-b-b^2-b^3$ and using
$51879006367/10^{11}<b<51879006368/10^{11}$, obtained by substitution
in the increasing quartic. A zero reduced polynomial is an equality
and is excluded at either strict endpoint.

\subsubsection{Seven zero choices}

With seven consecutive zero choices the last node has colour zero and
height $t=b^7 u$, where $0\le u<1$ was the height before the choices.
The centre takes seven zero parent digits. For the first four rows of
(W1), applying $M^3$ and discarding repetition gives exactly the
following expansions, including the centre. An index set $J$ means
$\eta(q)=\sum_{j\in J}b^j$.
\[
\begin{array}{c|cccccc}
q&\mathtt{0000}&\mathtt{0001}&\mathtt{0010}&\mathtt{0100}&
\mathtt{001a}&\mathtt{01a0}\\
J&\varnothing&\{1\}&\{1,2\}&\{1,2,3\}&\{2\}&\{3\}\\ \hline
q&\mathtt{010a}&\mathtt{01a1}&\mathtt{10a1}&\mathtt{0a11}&\mathtt{a11a}&\\
J&\{2,3\}&\{1,3\}&\{1,3,4\}&\{2,4,5\}&\{3,5,6\}&
\end{array}
\tag{W2}
\]
These are direct sums of the four weights. Each displayed word ends
with a seventh digit zero and contains no $1111$. Appending the
remainder $u$ after digit seven gives the actual total height.
Every suffix is below one. To see this, start at the final zero and
work backwards in blocks of $r\le3$ ones followed by a zero.
For a remaining value $v<1$ the block has value
$\sum_{j=1}^r b^j+b^{r+1}v<1$. Thus every digit is the exact greedy
parent digit, including the case of zero remainder.
All terminal heights are $u$, and equality of heights in a fixed
layer implies equality of bases since $1,\omega_1,\omega_2,b$ are
rationally independent. Indeed the defining quartic has degree four
over $\mathbb Q$ by reduction modulo two
($X^4+X^3+X^2+X+1$ has no linear or irreducible quadratic factor).
The last zero resets the colour. All touching macros therefore have
the same seven-step parent. The node misses the boundary even of its
seven-step ancestor, which proves the first fact.

\subsubsection{The two steps from colour one}

After a positive selection, let $P$ be the colour-one node on the
forced chain, at depth $n\ge4$ and total height $0\le t<\omega_1$.
The next selection $j$ is two steps from $P$. If the previous
selection itself was $1$, then $t<b$. For $j=1$ we will use only this
smaller interval. For $j=0,2,3$ use the full interval $[0,\omega_1)$.

Take the base of $P$ to be zero by a simultaneous change of placement
and layer. Its children after those two steps have common base $Ne_3$.
In their fourth-macro chart subtract $Z=N^5e_3=(0,0,2,-3)$.
Then the selected child is $B_j=C_4(j,0)$, and the other depth-$n$
macros have the form $C_6(k,q)-Z$. For each fixed $q$ all legal
colours have the same mark. Put
\[
 G_j(q)= B_j\cap
  \bigcup_{k:\ 0\le t+\eta(q)<\omega_k}
           \big(C_6(k,q)-Z\big).
\]
The required trace is exactly the union of the $G_j(q)$ with
exterior mark. Any term meeting $B_j$ also meets
$P=C_6(1,0)-Z$ in this chart. Apply the preceding all-layer occurrence
reduction directly to the two sixth macros $C_6(1,0)$ and $C_6(k,q)$.
Their same-root third macros meet, so their offset occurs in the last
four rows of (W1). No ambient map of the exterior family at a different
layer is required.
Discard the centre and unit offsets by synchronization.

Here is the resulting arithmetic, including the shift $v=N^6q$
used for the cubical calculation. The column $K$ gives the possible
colours from (W1). The lower endpoint is $\max(0,-\eta(q))$,
and the upper endpoint for colour $k$ is
$\min(\omega_1,\omega_k-\eta(q))$, in the order of $K$ when they
differ. Put $A=\omega_1-b=b^2+b^3$, $J=1-b^2$,
$U=\omega_1-b^2$, $D=b^2-b^4$.
\[
\begin{array}{cc|c|c|c|c}
d&q&K&v&\text{lower}&\text{upper}\\ \hline
\mathtt{aa12}&\mathtt{a01a}&1&\mathtt{2ca3}&J&\omega_1\\
\mathtt{10b1}&\mathtt{0a01}&023&\mathtt{12ad}&A&\omega_1\\
\mathtt{a1b3}&\mathtt{0a1a}&02&\mathtt{3c3e}&U&\omega_1\\
\mathtt{00b3}&\mathtt{0a10}&02&\mathtt{3a0d}&b^3&\omega_1\\
\mathtt{1ab3}&\mathtt{0a11}&2&\mathtt{31cc}&0&A\\
\mathtt{100b}&\mathtt{00a1}&01&\mathtt{b3a0}&b^2&\omega_1\\
\mathtt{a002}&\mathtt{001a}&012&\mathtt{2c10}&0&J,U,b\\
\mathtt{12ca}&\mathtt{1aa1}&0&\mathtt{a33h}&D&\omega_1\\
\mathtt{02c1}&\mathtt{1a00}&0&\mathtt{104h}&0&\omega_1\\
\mathtt{11c1}&\mathtt{1a01}&0&\mathtt{121g}&0&A\\
\mathtt{a2c3}&\mathtt{1a1a}&0&\mathtt{3c5h}&0&U\\
\mathtt{01c3}&\mathtt{1a10}&0&\mathtt{3a2g}&0&b^3\\
\mathtt{02ab}&\mathtt{10a0}&0&\mathtt{b14d}&0&\omega_2\\
\mathtt{11ab}&\mathtt{10a1}&01&\mathtt{b31c}&0&b^2,D\\
\mathtt{a2a0}&\mathtt{100a}&0&\mathtt{0b5d}&0&b
\end{array}
\tag{W3}
\]
Here and below the letters in vector strings are printed in typewriter
font. In particular $\mathtt d=-4$, $\mathtt e=-5$,
$\mathtt g=-7$ and $\mathtt h=-8$.

\paragraph{The cubical calculation.}
We give the interval calculation for all the fragments. It uses two
coordinates at a time. In the last two coordinates $(y,z)=(x_2,x_3)$
write
\[
\begin{split}
 I&=[0,1],\qquad
 T=(I\times[0,2])\cup([1,2]\times[-1,1]),\\
 L&=(\{0\}\times[0,2])\cup(I\times\{0\})
      \cup(\{1\}\times[-1,0])\cup([1,2]\times\{-1\}),\\
 R&=[-1,0]\times[0,2],\qquad S=I\times[-1,0].
\end{split}
\]
A prime means translation by $(-1,0)$ in this plane.
Write $R^-,S^-$ for the union of the left and bottom sides.
At an integer row $a=(x_0,x_1)$ the following are the slices
$B_j[a]$ obtained from the four third-macro prototypes by one step.
An omitted row is empty.
\[
\begin{array}{c|rrrrrrrr}
 &\mathtt{00}&\mathtt{01}&\mathtt{02}&\mathtt{1a}&\mathtt{10}&
 \mathtt{11}&\mathtt{12}&\mathtt{2a}\\ \hline
 B_0&T&T\cup T'&T'& &T&L\cup R\cup S&L'&\\
 B_1&&&&T&T&&&T\\
 B_2&&&&&R&R&&\\
 B_3&&&&&S&S&&
\end{array}
\qquad
\begin{array}{c|cc}
 &\mathtt{20}&\mathtt{21}\\ \hline
 B_0&&\\
 B_1&L&\\
 B_2&R&R^-\\
 B_3&S&S^-
\end{array}
\tag{W4}
\]
For a unit step between adjacent rows the slice on the open step
is the intersection of the endpoint slices, separately for each
$B_j$. For $B_1,B_2,B_3$ this follows from the product descriptions.
For $B_0$ the three steps in the $x_0$ direction have slices
$T,L\cup R\cup S,L'$ in increasing $x_1$ order. The two $x_1$ steps at
$x_0=0$ have slices $T,T'$, and those at $x_0=1$ have slices $L,L'$.
These follow directly from $B_0=\bigcup_{k=0}^3C_3(k,0)$.
In particular the full slice at $\mathtt{11}$ is $L\cup R\cup S$:
the colour-one and colour-two third macros contribute their entire
lower rectangular faces there. The smaller set $L\cup L'$ has the
same integer vertices but omits actual edges and is not that slice.
The endpoint intersection rule follows, in particular, from
$T\cap(L\cup R\cup S)=L$ and
$(L\cup R\cup S)\cap L'=L'$.

Set $A_r=\bigcup_{i=0}^r B_i$. At the shift $v$ of (W3) the four
terms to use for $C_6(k,q)-Z$ are exactly
\begin{equation}\label{cw:four}
\begin{array}{c|l}
 k& C_6(k,q)-Z\\ \hline
0&(v-Z+A_3)\ \cup\ (v-Z+(-1,0,0,2)+A_2)\\
1&v+A_3\\
2&v+(-1,0,0,2)+B_0\\
3&v+(-1,0,0,2)+B_1 .
\end{array}
\end{equation}
Indeed the two-step descendants of colour zero are all four colours
at zero and $0,1,2$ at $e_3$. Those of colour one are all four at
$Ne_3$, and those of colours two and three are respectively zero and
one at $e_2$. Here $N^4e_3=(-1,0,0,2)$ and $N^4 e_2-Z=(-1,0,0,2)$.

For precision, the following row multiplication gives both the vertices
and the connecting unit edges in the answer. For a shift $p=(p',p'')$
split into two pairs, and a summand $p+B_i$ of \eqref{cw:four}, put
\[
 Y_a=B_j[a]\cap\bigl(p''+B_i[a-p']\bigr).
\]
Take the union of these planar sets over the indicated summands to
get the row at $a$. For an edge between rows $a,a'$ take the union
of $Y_a\cap Y_{a'}$ over the \emph{same individual summands}, by
(W4). Thus the test is just interval intersection and translation in
two coordinates. For the within-row edges use the unit intervals of
$Y_a$. All entries below report the integer vertices, and all unit
edges between adjacent reported vertices occur. To make the edge
check explicit the final column gives the four counts from the same
multiplication in coordinate order.

Put
\[
\begin{gathered}
 L_0=L\cap\{z\le0\},\qquad
 T^+=\{\mathtt{02},\mathtt{11},\mathtt{12},\mathtt{21}\},\\
 V_r=\{r\}\times[-1,1],\qquad
 Q=[1,2]\times\{-1\},\qquad
 H=[-1,0]\times\{0\}.
\end{gathered}
\]
Only integer points of the indicated planar sets are used in the
vertex column. A list of rows to the left of a slash gets the same
planar set on the right. A single vector there denotes a singleton.
Rows with the same answer are combined. Empty answers are omitted.
For $j=1$ the use of $t<b$ is in force. For each $q$ a line applies
only when a contributing colour is legal in (W3).
{\scriptsize
\[
\begin{array}{c|c|l|c}
j&q&\multicolumn{1}{c|}{\text{rows and vertices of }G_j(q)}
 &\text{edges}\\ \hline
0&\mathtt{0a01}&\mathtt{02,11,12}/L' &(6,6,6,9)\\
 &\mathtt{00a1},\mathtt{10a1}&\mathtt{02}/T' &(0,0,6,7)\\
 &\mathtt{1aa1}&\mathtt{02}/\mathtt{1a}&(0,0,0,0)\\
 &\mathtt{1a00}&\mathtt{00}/\mathtt{2a},\quad
    \mathtt{01,10,11}/Q,\quad\mathtt{02,12}/\mathtt{1a}&(4,5,3,0)\\
 &\mathtt{1a01}&\mathtt{02,11,12}/L_0'&(4,4,6,3)\\
 &\mathtt{10a0}&\mathtt{00}/V_2,\quad\mathtt{01}/(V_1\cup V_2),\quad
       \mathtt{02}/V_1 &(0,6,3,8)\\
 &\mathtt{100a}&\mathtt{00,10}/V_2 &(3,0,0,4)\\ \hline
1&\mathtt{0a10}&\mathtt{2a,20}/L &(0,6,4,6)\\
 &\mathtt{001a}&\mathtt{1a}/T^+,\quad\mathtt{2a}/T &(4,0,8,8)\\
 &\mathtt{1a00}&\mathtt{1a,2a}/\mathtt{2a},\quad\mathtt{10,20}/Q &(3,2,2,0)\\
 &\mathtt{1a1a}&\mathtt{2a}/\mathtt{2a}&(0,0,0,0)\\
 &\mathtt{1a10}&\mathtt{2a,20}/L_0 &(0,4,4,2)\\
 &\mathtt{100a}&\mathtt{1a,10,2a}/V_2 &(3,3,0,6)\\ \hline
2&\mathtt{0a01}&\mathtt{11,21}/R^- &(4,0,2,4)\\
 &\mathtt{0a10}&\mathtt{20}/R,\quad\mathtt{21}/R^- &(0,4,4,6)\\
 &\mathtt{0a11}&\mathtt{21}/\mathtt{a0}&(0,0,0,0)\\
 &\mathtt{1a01}&\mathtt{11,21}/H &(2,0,2,0)\\
 &\mathtt{1a10}&\mathtt{20,21}/H &(0,2,2,0)\\ \hline
3&\mathtt{0a01},\mathtt{1a01}&\mathtt{11,21}/S^- &(3,0,2,2)\\
 &\mathtt{0a10},\mathtt{1a10}&\mathtt{20}/S,\quad\mathtt{21}/S^- &(0,3,3,3)\\
 &\mathtt{1a00}&\mathtt{10,11,20,21}/\mathtt{1a}&(2,2,0,0)
\end{array}
\tag{W5}
\]
}

For example, take $q=\mathtt{0a01}$ and $j=0$. In (W3) the
shift is $\mathtt{12ad}$. The two translates for $k=0$ have shifts
$\mathtt{12ca},\mathtt{02c1}$, and the terms for $k=2,3$ both
have shift $\mathtt{02ab}$. From (W4) the $k=0$ part on rows
$\mathtt{02,11,12}$ is $\{-1\}\times[0,2]$ on each. The $k=2$
part adds $L_0'$ on rows $\mathtt{02,12}$, and the $k=3$ part
adds $L_0'$ on $\mathtt{11,12}$. This gives $L'$ throughout.
There are six edges across each of the two row steps, and two
$y$-edges and three $z$-edges in each row.
The only varying colour sets in a nonempty row of (W5) that require
attention are those of $\mathtt{001a}$ and $\mathtt{10a1}$.
The former contributes only to child one, where $t<b$ keeps all
three colours. In the latter the colour-one term adds just
$\mathtt{021a}$, already present in the colour-zero part.
The offsets $\mathtt{a01a}$ and $\mathtt{0a1a}$ can meet only
child one and have lower endpoints above $b$.

Every nonempty entry in (W5) is path connected. In fact the row
graphs are connected, and the indicated adjacent rows are joined
at their common planar vertices. For example the two rows for
$G_1(\mathtt{001a})$ are joined at all four points of $T^+$.
In the row $V_1\cup V_2$ the three unit edges in the $y$ direction
are included. Since all bodies are cubical complexes on the same
integer grid, every point of their intersection joins a vertex
within a common cube face. Thus the vertex and edge calculation
proves connectivity of the whole contact, including any contacts
of dimension less than two.

\paragraph{Four corners and one exceptional offset.}
In child order the four corners are
\[
 p_0=\mathtt{021a},\qquad p_1=\mathtt{2a2a},\qquad
 p_2=\mathtt{21a0},\qquad p_3=\mathtt{211a}.
\]
Every nonempty $G_j(q)$ in (W5) contains $p_j$, with the sole
exception $j=0$, $q=\mathtt{100a}$. This exceptional fragment
contains $r=\mathtt{002a}$. Both $G_0(\mathtt{1a00})$ and
$G_0(\mathtt{10a0})$ contain $r$ and $p_0$.

Assume the exceptional fragment is exterior, so $0\le t<b$.
If $t\ge A$, its base $\mathtt{100a}$ and $\mathtt{10a0}$ are
connected by unit steps through $\mathtt{10aa}$. Indeed this
intermediate height is $t+1-\omega_2-b$, nonnegative since
$A-(\omega_2+b-1)=1-2b+b^3>0$, and below one. The base
$\mathtt{10a0}$ is legal since $t<b<\omega_2$. Therefore it is
exterior as well and the required two-corner connection is present.

If $t<A$, the offset $\mathtt{0a01}$ is absent. The offset
$\mathtt{00a1}$, when present, is inside by the unit step to
$e_3$ and then to zero, since $t+b<A+b=\omega_1<1$.
The only remaining possibilities besides the exceptional offset
are the two connecting offsets themselves and
$\mathtt{1aa1},\mathtt{1a01},\mathtt{10a1}$.
The first two are connected to $\mathtt{1a00}$ by the unit chain
\[
 \mathtt{1aa1},\quad\mathtt{1a01},\quad\mathtt{1a00}.
\]
Its middle base is legal throughout $t<A$, by (W3).
The last possibility $\mathtt{10a1}$ is a unit neighbour of
$\mathtt{10a0}$, also legal. Thus if any second exterior fragment
is present, at least one connecting offset is exterior. If there
is no second fragment the exceptional one is connected by itself.
This proves the second fact for every allowed height. The argument
uses actual equalities of parent marks, including intermediate
bases which need not contribute a contact.

\begin{proof}[Proof of Theorem~\ref{cw:thm}]
Start at relative depth $m+4$. The next selection is at depth at
most $m+8$. If the first seven selections are zero, the seventh
is good and occurs by depth $m+14$. Otherwise the first positive
selection occurs by depth $m+14$, since its predecessors in this
list are zero. Within at most four further steps there is another
selection. The second fact proves it good unless the earlier colour
was $2$ or $3$ and the new one is $1$. In that case the following
selection is two steps later and is good by the $t<b$ part of
the second fact. This gives $m+20$ in every case. All these nodes
are proper descendants by the full-sphere lemma. Theorem~\ref{depth:uniform-nonseparation} gives the asserted complement.
\end{proof}

\paragraph{The first stopping family.}
Use earliest good nodes in the interval $[m+4,m+20]$.
Lemma~\ref{depth:stopping-cover} applies with the actual ancestor labels.
At a current depth $d$, the selected balls have ages
$a_i\in[d+4,d+20]$. Their connected nonseparating root traces admit
the disk windows used in Section~\ref{fo:section}. After these windows
and the compatible wall drawing are fixed, Theorem~\ref{tf:two-face}
controls every sufficiently late whole trace, including disconnected
ones. No further connected-trace stop is required.

\section{An admissible advance with a collapsing canonical limit}\label{app:collapse}

\subsection{An admissible interior extension can collapse an open set}
\label{mesh:actual-regression}

The advancing theorem prescribes the maps on a shared relative skeleton
and then extends them through the remaining three-dimensional pieces.
We record why these exact prescriptions do not force the canonical limit
to be injective in the interior. This obstruction concerns the same
four-letter hierarchy and the actual colour-three source.

Let $g_0$ be one of the proved PL advances, so
$g_0(D_4(s))=D_5(s)$ for every legal fixed integer root, and put
\[
 B_*=H^4D_4(3,0),\qquad
 C_a^g(s)=H^4g^{-a}D_4(s),\qquad
 f_a^g=H^{a+4}g^aH^{-4}.
\]
For every advance with these exact root equalities,
Lemma~\ref{depth:advance} gives a global continuous limit $F_g$ and
\begin{equation}\label{mesh:regression-images}
 F_g(C_a^g(s))=T_a(s),\qquad F_g(B_*)=K_3.
\end{equation}
The target diameters tend to zero uniformly in the root name.

Choose a locally finite triangulation $\mathcal T$ on which $g_0$ is
affine and which subdivides all the prescribed PL carriers of its
relative construction. This is a common refinement of its affine
pieces and the locally finite carrier complexes. Its image subdivides
the corresponding target carriers. Here ``prescribed carriers'' means
the source and target pieces of this single base-four advancing step,
including the shared skeleton and the finer local graph-colour pieces;
it does not mean all future-depth pullback cells. The skeleton is
contained in $\mathcal T^{(2)}$. A change strictly inside an image
three-simplex, preserving it as a set, fixes every prescribed boundary
map and preserves every carrier image.

\begin{lemma}[A local PL compression]\label{mesh:regression-compression}
Let $Q$ be a nondegenerate parallelotope centred at the origin and
$0<\lambda<1$. There is a PL homeomorphism which equals homothety
of ratio $\lambda$ on $Q$ and is the identity outside $2Q$.
\end{lemma}
\begin{proof}
Reduce affinely to the unit cube. Triangulate its boundary, with an
ordering of all vertices inherited by each triangle. Over an ordered
boundary triangle $v_0,v_1,v_2$, the three tetrahedra
\[
 [v_0,v_1,v_2,2v_2],\qquad
 [v_0,v_1,2v_1,2v_2],\qquad
 [v_0,2v_0,2v_1,2v_2]
\]
triangulate the truncated cone between that triangle and its double.
They agree along common side faces because the vertex order is common.
Send each inner vertex $v_i$ to $\lambda v_i$ and keep each outer
vertex $2v_i$ fixed. The same tetrahedral pattern triangulates the new
truncated cone, with all tetrahedra nondegenerate. The affine vertex
maps give a PL homeomorphism of the annulus, agreeing with homothety
on the inner boundary and with the identity on the outer boundary.
Extend on the inner cube and outside the doubled cube as prescribed.
\end{proof}

\begin{proposition}[Interior collapse with all prescribed carriers retained]
\label{mesh:bad-choice}
For every $\varepsilon>0$ there is an admissible PL advance $g$ such
that $g(D_4(s))=D_5(s)$ for every legal fixed root, $g=g_0$ on
$\mathcal T^{(2)}$, and every prescribed carrier has the same image
under $g$ and $g_0$. Moreover
\[
 \sup_x\|g(x)-g_0(x)\|<\varepsilon,
\]
and a nondegenerate closed parallelotope $U\subset\operatorname{Int}B_*$
is contained in an inside whole cell $C_a^g(s_a)$ at every age $a$.
The map $F_g$ is constant on $U$, and hence on a nonempty open subset
of the distinguished source.
\end{proposition}
\begin{proof}
We first choose an escaping orbit avoiding all triangulation walls.
The two points
\[
 w=v+Hv+H^2v,\qquad w+H^4v
\]
belong to $K_3$ and are distinct, since $0,v\in K$ and $H^4v\ne0$.
By \eqref{mesh:regression-images}, continuity, and density of the
source interior, the open set
\[
 \mathcal O=\{x\in\operatorname{Int}D_4(3,0):
                   F_{g_0}(H^4x)\ne0\}
\]
is nonempty. Each closed set $g_0^{-a}(\mathcal T^{(2)})$ is nowhere
dense. To choose a point outside their countable union, start with a
closed ball in $\mathcal O$ and choose successive nonempty closed
balls of radii tending to zero, each strictly inside the preceding
ball and avoiding the next closed nowhere dense set. Their common
point $x_0$ lies in $\mathcal O$ and avoids every such set.

Set $x_a=g_0^a(x_0)$. Then
\[
 H^{a+4}x_a=f_a^{g_0}(H^4x_0)
       \longrightarrow F_{g_0}(H^4x_0)\ne0.
\]
Since $\|H^{a+4}\|\to0$, we have $\|x_a\|\to\infty$.
The points are distinct, since repetition would give a bounded periodic
orbit, and they form a locally finite set. Let $\tau_a$ be the open
three-simplex containing $x_a$, and let $s_a$ be its unique fourth-macro
root. Then $s_0=(3,0)$. The point $x_{a+1}$ is in both
$\operatorname{Int}D_5(s_a)$ and $\operatorname{Int}D_4(s_{a+1})$;
the exact child union and disjoint macro interiors imply
\begin{equation}\label{mesh:regression-lineage}
                         \pi(s_{a+1})=s_a.
\end{equation}

Choose pairwise disjoint open neighbourhoods $W_{a+1}$ of $x_{a+1}$,
each of diameter less than $\varepsilon/2$, with closure in
$g_0(\tau_a)$. Their centres escape and their diameters are uniformly
bounded, so the neighbourhoods may be chosen locally finite.
Choose a nondegenerate parallelotope $U_0$ centred at $x_0$, contained
in $\tau_0$, so small that the double of $g_0(U_0)$ about $x_1$ is
contained in $W_1$.

Inductively choose $0<\lambda_a<1$ so that
\[
 U_{a+1}=x_{a+1}+\lambda_a\bigl(g_0(U_a)-x_{a+1}\bigr)
\]
is contained in $\tau_{a+1}$ and the double of $g_0(U_{a+1})$
about $x_{a+2}$ is contained in $W_{a+2}$. These choices are possible
by affine linearity on the respective open simplices. All $U_a$ are
nondegenerate centred parallelotopes.

Lemma~\ref{mesh:regression-compression}, translated to $x_{a+1}$,
gives a PL homeomorphism $h_a$ supported in the doubled
$g_0(U_a)$, taking $g_0(U_a)$ onto $U_{a+1}$ and fixing $x_{a+1}$.
The supports are pairwise disjoint and locally finite. Pasting the
$h_a$ and the identity gives a global PL homeomorphism $h$, with
continuous PL inverse. It preserves every image three-simplex and
fixes the image two-skeleton. Put $g=hg_0$.

Every prescribed carrier is a union of closed simplices. Thus all its
image equalities and every prescribed shared-skeleton map remain
exactly as for $g_0$, including all the fixed integer-root equalities.
Every moved point and its image lie in the same $W_{a+1}$, so the
global supremum of the displacement of $h$ is at most
$\varepsilon/2<\varepsilon$.

We have $g(U_a)=U_{a+1}$ and $g(x_a)=x_{a+1}$. Hence
$g^a(U_0)=U_a\subset D_4(s_a)$. With $U=H^4U_0$,
\eqref{mesh:regression-lineage} and the exact descendant identity give
\[
                  U\subset C_a^g(s_a)\subset B_*\qquad(a\ge0).
\]
These whole inside cells have diameters at least $\operatorname{diam}U>0$.
Equation~\eqref{mesh:regression-images} puts $F_g(U)$ in $T_a(s_a)$
for every $a$. Their diameters tend to zero, so $F_g(U)$ is a singleton.
The orbit centres are unchanged, so its value is
$F_{g_0}(H^4x_0)\ne0$.
\end{proof}

All exact advance and contact-reflection inputs remain valid for this
$g$. The two-face principle can therefore control entire inherited-wall
traces while a source three-cell still contains a fixed open set.
The final proof must distinguish this potentially noninjective canonical
limit from the later map obtained by interior localization and permanent
fixing. Section~\ref{finish:localization-section} gives the localization construction.

\section*{Acknowledgements}
We thank the researchers whose work on substitutions, Rauzy fractals,
and their topology provides the setting for this proof. ChatGPT assisted
with mathematical exploration, drafting, and independent proof review.
The written argument above, including its finite local calculations,
is the mathematical basis of the result.

\end{document}